\documentclass[11pt]{amsart}
\usepackage{amsaddr}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{stmaryrd}
\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks,pdftitle={Kolmogorov-Loveland randomness and the base of a real}]{hyperref}

\DeclareUrlCommand\lean{\urlstyle{tt}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2223}{\ensuremath{\mid}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{208A}{\ensuremath{{}_+}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\words}[1]{[#1]^{<\omega}}
\newcommand{\seqs}[1]{[#1]^{\omega}}
\newcommand{\cyl}[1]{\llbracket #1\rrbracket}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\PKL}{\mathrm{PKL}}
\newcommand{\ML}{\mathrm{ML}}
\newcommand{\BR}{\mathrm{BR}}
\newcommand{\sel}{\mathrm{sel}}
\newcommand{\val}{\mathrm{val}}
\newcommand{\Ev}{\mathcal{E}}
\newcommand{\Od}{\mathcal{O}}
\newcommand{\restr}{\mathbin{\upharpoonright}}
\newcommand{\eps}{\varepsilon}
\newcommand{\frc}[1]{\{#1\}}

\begin{document}

\title[KL randomness and the base of a real]{Kolmogorov--Loveland randomness\\
and the base of a real}

\author{Jaden Torres}
\address{Harvard University, Cambridge, MA 02138}
\email{jadentorres@college.harvard.edu}

\begin{abstract}
Kjos-Hanssen used AI tools from Anthropic and OpenAI to obtain a formal proof that Kolmogorov--Loveland (KL) randomness of a real depends on
the base in which the real is written, and he asked whether KL randomness in
base~$b$ implies KL randomness in base~$q$ exactly when $q$ is a power of~$b$. We
answer this question positively for all bases: for $b,q\ge2$, every real in
$[0,1)$ that is KL random in base~$b$ is KL random in base~$q$ if and only if
$q=b^k$ for some $k\ge1$. In particular, KL randomness in two multiplicatively
independent bases, such as $2$ and~$3$, is incomparable, and for $r\ge2$ and
$a,c\ge1$, KL randomness in base $r^a$ implies KL randomness in base $r^c$ if and
only if $a$ divides~$c$. The results hold for partial and for total computable
nonmonotonic strategies, and we show that the two kinds of strategies define the
same KL randomness over every finite alphabet. For multiplicatively dependent
bases, the separating reals come from an $r$-ary version of the Liu--Meng
construction together with an even/odd splitting theorem over every finite
alphabet. For multiplicatively independent bases, the separating reals come from
Liu--Meng measures whose blocks are placed on positions chosen by number-theoretic
towers, and they are defeated in the other base by an explicit \emph{blind-spot}
strategy. This strategy leaves some digits unread, recognizes the block systems
through their short descriptions, and then predicts the unread digits. All results
are formalized in Lean~4 with Mathlib, and the formal proofs depend only on the
standard axioms.
\end{abstract}

\maketitle

%======================================================================
\section{Introduction}\label{sec:intro}

\subsection{Background}

A sequence of digits is \emph{Kolmogorov--Loveland random} (KL random) if no
computable nonmonotonic betting strategy succeeds on it. Such a strategy decides
which digit to read next on the basis of the digits it has already read, bets
fairly on that digit before reading it, and succeeds if its capital is
unbounded~\cite{MSU1998}. Every Martin-L\"of (ML) random
sequence~\cite{MartinLof1966} is KL random~\cite{MSU1998}, and whether the
converse holds was a central open question of algorithmic
randomness~\cite{MillerNies2006,MMNRS2006,DowneyHirschfeldt2010}. Liu and
Meng~\cite{LiuMeng2026} have recently shown that the converse fails: some KL
random binary sequence is not ML random. Their proof has been formalized in
Lean~\cite{klr}.

ML randomness of a real does not depend on the base in which the real is written,
and neither do computable randomness~\cite{BMN2016} and Schnorr randomness
(see~\cite[Section~1]{KjosHanssen2026} and the references there). Whether KL
randomness is base invariant was recorded as an open question
in~\cite[Section~9]{Rute2016}. Kjos-Hanssen showed that it is not: some real is
KL random in base~$4$ but not in base~$2$~\cite[Theorem~1.1]{KjosHanssen2026},
while KL randomness in base~$b$ implies KL randomness in
base~$b^k$~\cite[Proposition~1.2]{KjosHanssen2026}. He asked whether KL randomness
in base~$b$ implies KL randomness in base~$b'$ if and only if $b'$ is a power
of~$b$~\cite[Question~11.9]{KjosHanssen2026}, and he observed that his method
gives no information for multiplicatively independent bases such as $2$
and~$3$~\cite[Remark~11.10]{KjosHanssen2026}. We answer the question.

\subsection{Results}

For $b\ge2$ and a real~$x$, the \emph{base-$b$ expansion} of $x$ is the sequence
$e_b(x)$ with $e_b(x)(n)=\lfloor b^{n+1}x\rfloor\bmod b$
(Definition~\ref{def:expansion}). For $x\in[0,1)$ it is the expansion that does
not end in an infinite run of the digit $b-1$. A real $x$ is \emph{KL random in
base~$b$} if $e_b(x)$ is KL random over the alphabet $\{0,\dots,b-1\}$, and we
write $\KL_b$ for the set of reals in $[0,1)$ that are KL random in base~$b$.

\begin{theorem}[Characterization]\label{thm:char}
Let $b,q\ge2$. Then $\KL_b\subseteq\KL_q$ if and only if $q=b^k$ for some
$k\ge1$. The same holds for KL randomness with respect to partial computable
strategies.
\end{theorem}

Bases $b,q\ge2$ are \emph{multiplicatively dependent} if $b^m=q^n$ for some
$m,n\ge1$, and \emph{multiplicatively independent} otherwise. If they are
dependent, then $b=r^a$ and $q=r^c$ for some $r\ge2$ and $a,c\ge1$
(Lemma~\ref{lem:dependent}), and in that case $q$ is a power of $b$ if and only if
$a$ divides~$c$. Theorem~\ref{thm:char} therefore consists of the following two
theorems.

\begin{theorem}[Dependent bases]\label{thm:dep-reals}
Let $r\ge2$ and $a,c\ge1$. Then $\KL_{r^a}\subseteq\KL_{r^c}$ if and only if $a$
divides~$c$. For instance, $\KL_9$ and $\KL_{27}$ are incomparable, and so are
$\KL_4$ and $\KL_8$.
\end{theorem}

\begin{theorem}[Independent bases]\label{thm:indep}
Let $b,q\ge2$ be multiplicatively independent. Then some real in $[0,1)$ is KL
random in base $b$ and not KL random in base~$q$. Consequently $\KL_b$ and $\KL_q$
are incomparable.
\end{theorem}

Theorem~\ref{thm:indep} is the analogue for KL randomness of Schmidt's theorem on
normal numbers~\cite{Schmidt1960}, which says that for multiplicatively
independent bases $r$ and~$s$ there are continuum many reals that are normal to
base~$r$ but not to base~$s$. For dependent bases the two notions behave
differently: normality to base $r$ is equivalent to normality to every
base~$r^k$~\cite{Schmidt1960}, whereas KL randomness in base~$r^a$ implies KL
randomness in base~$r^c$ only when $a$ divides~$c$.

Every real that witnesses a failure of base invariance is KL random but not ML
random (Corollary~\ref{cor:null}), because ML randomness implies KL randomness in
every base and does not depend on the base. Since almost every real is ML random,
the base dependence of KL randomness is confined to a null set of reals.

KL randomness can be defined with partial or with total computable strategies.
For binary sequences the two definitions agree. Merkle and his
coauthors~\cite{MMNRS2006} attribute this fact to Merkle~\cite{Merkle2003jsl};
Bienvenu sketches the argument and attributes it to
Merkle~\cite[Remark~1.7.7]{Bienvenu2008}; and Miller and Nies, citing
Merkle~\cite{Merkle2003ccc}, note that the two total strategies in the proof can
be taken to be primitive recursive~\cite[Section~6]{MillerNies2006}
(see also~\cite[Section~9.1]{Rute2016}). We extend Merkle's theorem to every
finite alphabet. We write $\KL_q(Y)$ and $\PKL_q(Y)$ for KL randomness of a
sequence $Y$ over $[q]=\{0,\dots,q-1\}$ with respect to total and to partial
strategies (Definitions~\ref{def:strategy} and~\ref{def:partial}).

\begin{theorem}[Partial and total strategies]\label{thm:partial}
For every $q\ge2$ and every $Y\in\seqs q$, $\PKL_q(Y)$ holds if and only if
$\KL_q(Y)$ holds.
\end{theorem}

Two further results proved along the way hold over every finite alphabet: the
even/odd case of the splitting theorem of Merkle, Miller, Nies, Reimann and
Stephan (Theorem~\ref{thm:split}), and the $r$-ary version of the theorem of Liu
and Meng, which gives for every $r\ge2$ a sequence over $[r]$ that is KL random
and not ML random (Theorem~\ref{thm:klnotml}).

\subsection{Overview of the proofs}

\paragraph{Dependent bases.}
We follow the approach of~\cite[Remarks~11.7--11.8]{KjosHanssen2026}. A strategy
over $r^a$ letters is the same as a strategy over $r$ letters that reads aligned
blocks of $a$ digits (Theorem~\ref{thm:bridge}), and this gives the implication
when $a$ divides~$c$. Suppose that $a$ does not divide $c$, and put $M=2ac$. A
position $k\equiv c-1\pmod M$ lies in the same aligned block of $a$ digits as
$k+1$, but $k$ ends an even-numbered block of $c$ digits and $k+1$ begins an
odd-numbered one. We run an $r$-ary version of the Liu--Meng construction against
all strategies that read aligned blocks of $a$ digits, and we confine its stages
alternately to the residue classes of $c-1$ and of $c$ modulo~$M$. The resulting
sequence $X$ defeats all these strategies, so its base-$r^a$ view is KL random,
while both residue classes fail ML tests. Hence the even-indexed and the
odd-indexed digits of the base-$r^c$ view of $X$ both fail to be ML random, and the
splitting theorem shows that the base-$r^c$ view is not KL random.

\paragraph{Independent bases.}
The splitting method does not work for independent bases, because a base-$q$ digit
is not a function of boundedly many base-$b$
digits~\cite[Remark~11.10]{KjosHanssen2026}. We use instead the fact that the
strategies of the other base can see the Liu--Meng blocks. The $b$-ary Liu--Meng
measure imposes systems of linear equations of large rank that have short
descriptions. Changing one base-$q$ digit of a real at position $\beta$ moves the
real by $j\,q^{-(\beta+1)}$ for some integer $j$. When $q$ has a prime factor that
does not divide~$b$, this amount has an infinite periodic base-$b$ expansion, and
adding it changes deep base-$b$ digits through carries that are essentially
random. A base-$q$ strategy that has read every digit except one, which we call
its \emph{blind spot}, knows the real up to $q$ hypotheses. It waits, at zero
stake, until the enumeration of short descriptions produces a system of equations
that exactly one of the hypotheses satisfies, and then it bets on the blind spot.
The true system singles out the true hypothesis, and a wrong hypothesis satisfies a
given system of rank~$k$ only with probability exponentially small in~$k$,
provided that the carry probabilities at the positions of the system are bounded
away from $0$ and~$1$. We arrange this by placing the blocks on positions chosen by
a number-theoretic \emph{tower}; the only arithmetic used is the lifting of
exponents and discrete logarithms in $1+P^t\mathbb Z$. When every prime factor of
$q$ divides~$b$, as for $(b,q)=(6,2)$, a base-$q$ digit change is a $b$-adic
rational and affects only a finite \emph{window} of base-$b$ positions. We then
confine the blocks to windows, using a new pool lemma for pools spread over several
windows, and the strategy keeps the blind spots of all unresolved windows open at
the same time.

\subsection{Formalization}

All main results of this paper are formalized in Lean~4~\cite{Lean4} with
Mathlib~\cite{Mathlib}, building on the library klr~\cite{klr}. Several
intermediate results of Sections~\ref{sec:lm} and~\ref{sec:blind}
to~\ref{sec:winpools} are formalized in a different but equivalent form, for
instance as separate instances or with different constants; Section~\ref{sec:formal}
lists these differences. The statements are fixed in short files that import only
Mathlib and one another, and every formal proof depends only on the axioms
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}
(Section~\ref{sec:formal}).

\subsection{Organization}

Section~\ref{sec:prelim} fixes the definitions for sequences and for reals.
Section~\ref{sec:partial} proves Theorem~\ref{thm:partial}.
Sections~\ref{sec:easy} to~\ref{sec:dep} treat dependent bases: the bridge between
alphabets, the splitting theorem, the $r$-ary Liu--Meng construction in a general
form that is also used later, and the proof of Theorem~\ref{thm:dep-reals}.
Sections~\ref{sec:blind} to~\ref{sec:winpools} treat independent bases: the
blind-spot strategy, the towers for the case in which some prime factor of $q$ does
not divide $b$, the windows for the remaining case, and the pool lemma for windows.
Section~\ref{sec:char} combines the two halves. Section~\ref{sec:formal} describes
the formalization, and Section~\ref{sec:open} lists open questions. Appendix~\ref{app:lean} lists the
Lean declarations of the results.

%======================================================================
\section{Preliminaries}\label{sec:prelim}

\subsection{Words, sequences and base views}

For $q\in\N$ let $[q]=\{0,\dots,q-1\}$, let $\words q$ be the set of finite words
over $[q]$, and let $\seqs q$ be the set of infinite sequences over~$[q]$. For a
word $\sigma$ we write $|\sigma|$ for its length, $\sigma e$ for its extension by
the letter~$e$, $\sigma\restr n$ for its prefix of length~$n$, and
$\cyl\sigma=\{Y\in\seqs q:Y\restr|\sigma|=\sigma\}$ for the cylinder it
determines. For $q\ge1$, $\lambda_q$ is the uniform product measure on $\seqs q$,
so that $\lambda_q\cyl\sigma=q^{-|\sigma|}$. Computability refers to the standard
codings of $\N$, $\Q$, pairs and words. For a real $u$ we write
$\frc u=u-\lfloor u\rfloor$ for its fractional part.

\begin{definition}[Base views and selections]\label{def:views}
Let $r,a\ge1$. For $w\in[r]^a$ let $\val(w)=\sum_{j<a}w(j)\,r^{a-1-j}\in[r^a]$.
For $X\in\seqs r$ let $V_aX\in\seqs{r^a}$ be given by
$V_aX(n)=\val\bigl(X(an)X(an+1)\cdots X(an+a-1)\bigr)$. For $\rho<M$ let
$\sel_{M,\rho}X(n)=X(Mn+\rho)$. For $c\ge1$, the \emph{even and odd $c$-blocks}
of $X$ are the sequences
$\Ev_cX(n)=X(2c\lfloor n/c\rfloor+(n\bmod c))$ and
$\Od_cX(n)=X(2c\lfloor n/c\rfloor+c+(n\bmod c))$.
\end{definition}

Thus $V_c(\Ev_cX)(n)=V_cX(2n)$ and $V_c(\Od_cX)(n)=V_cX(2n+1)$. For
$u\in\words{r^a}$ let $\mathrm{unpack}(u)\in[r]^{a|u|}$ be the concatenation of the
base-$r$ representations, with $a$ digits each, of the letters of~$u$. For
$w\in\words r$ let $\mathrm{pack}(w)$ be the word formed by the
$\lfloor|w|/a\rfloor$ complete letters of~$w$. Then
$\mathrm{pack}(\mathrm{unpack}(u)\tau)=u$ whenever $|\tau|<a$, and every $w$ can be
written uniquely as $\mathrm{unpack}(\mathrm{pack}(w))\tau$ with $|\tau|<a$.

\subsection{Strategies}

\begin{definition}[Strategies]\label{def:strategy}
Let $q\in\N$. A \emph{scan rule} is a total computable function
$\pi\colon\words q\to\N$ such that $\pi(\sigma\restr m)\neq\pi(\sigma)$ for every
$\sigma$ and every $m<|\sigma|$. Its \emph{transcript} on $Y\in\seqs q$ is the
sequence of words given by $\sigma_0=\eps$ and
$\sigma_{t+1}=\sigma_t\,Y(\pi(\sigma_t))$. A \emph{capital process} is a function
$d\colon\words q\to\R$ with $d\ge0$, $d(\eps)=1$ and
$\sum_{e<q}d(\sigma e)=q\,d(\sigma)$ for every~$\sigma$. It is \emph{uniformly
computable} if some computable function $\hat d\colon\words q\times\N\to\Q$
satisfies $|\hat d(\sigma,n)-d(\sigma)|\le2^{-n}$ for all $\sigma$ and~$n$. A
\emph{strategy} is a pair $(\pi,d)$ of a scan rule and a uniformly computable
capital process. It \emph{succeeds} on $Y$ if $\sup_td(\sigma_t)=\infty$. We write
$\KL_q(Y)$ if no strategy succeeds on~$Y$.
\end{definition}

The value $d(\sigma)$ is the capital after the digits $\sigma$ have been read, in
the order in which they were read. The fairness condition says that before each
read the current capital is distributed over the $q$ possible digits. We say that
$\pi$ \emph{reads} the position $k$ on $Y$ if $\pi(\sigma_t)=k$ for some~$t$.

\begin{definition}[Partial strategies]\label{def:partial}
A \emph{partial scan rule} is a partial computable function
$\pi\colon\words q\rightharpoonup\N$ such that $\pi(\sigma\restr m)\ne\pi(\sigma)$
whenever $m<|\sigma|$ and both values are defined. Its transcript is defined as
above, and it is undefined from the first $t$ at which $\pi(\sigma_t)$ is
undefined. A \emph{partial strategy} is a triple $(\pi,d,\hat d)$ consisting of a
partial scan rule, a capital process $d$, and a partial computable function
$\hat d\colon\words q\times\N\rightharpoonup\Q$ such that
$|\hat d(\sigma,n)-d(\sigma)|\le2^{-n}$ whenever $\hat d(\sigma,n)$ is defined. The
partial strategy is \emph{defined at} $\sigma$ if $\pi(\sigma)$ and all values
$\hat d(\sigma e,n)$, for $e<q$ and $n\in\N$, are defined; this means that the next
position and the bet on it can be computed. It \emph{succeeds} on $Y$ if every
$\sigma_t$ is defined, the strategy is defined at every~$\sigma_t$, and
$\sup_td(\sigma_t)=\infty$. We write $\PKL_q(Y)$ if no partial strategy succeeds
on~$Y$.
\end{definition}

For $q=2$, being defined at $\sigma$ means that the scan rule and the stake
function of~\cite[Section~2]{MMNRS2006} are defined at~$\sigma$. A partial
strategy that is undefined at some history along $Y$ fails on~$Y$. For $q=2$ these
are the conventions of~\cite{klr,LiuMeng2026}, and for $q\ge2$
Definition~\ref{def:strategy} is the definition of base-$q$ strategies
in~\cite[Section~2]{KjosHanssen2026}.

\subsection{Martin-L\"of randomness}

\begin{definition}[Martin-L\"of randomness]\label{def:ml}
Let $q\ge1$. A \emph{test} is a sequence of classes
$U_n=\bigcup\{\cyl\sigma:(n,\sigma)\in W\}$, for a c.e.\ set
$W\subseteq\N\times\words q$, such that $\lambda_q(U_n)\le2^{-n}$ for all~$n$. We
write $\ML_q(Y)$ if for every test some level $U_n$ does not contain~$Y$.
\end{definition}

For a scan rule $\pi$, total or partial, and a word $v$, let $C_\pi(v)$ be the
class of the sequences $Y$ whose transcript $\sigma_{|v|}$ is defined and equal
to~$v$. If $\pi$ halts on every proper prefix of~$v$, then
$C_\pi(v)=\{Y:Y(\pi(v\restr i))=v(i)\text{ for all }i<|v|\}$, and the positions
$\pi(v\restr i)$ are distinct, so $\lambda_q(C_\pi(v))=q^{-|v|}$. Otherwise
$C_\pi(v)=\emptyset$. The classes $C_\pi(v)$ for incomparable words $v$ are
disjoint.

\begin{lemma}[Ville's inequality for partial scans]\label{lem:ville}
Let $q\ge1$, let $\pi$ be a partial scan rule and $d$ a capital process over $[q]$,
and let $m\in\N$. The class of the sequences $Y$ such that $d(\sigma_t)>2^m$ for
some $t$ with $\sigma_t$ defined has $\lambda_q$-measure at most $2^{-m}$.
\end{lemma}

\begin{proof}
Let $F$ be the set of words $v$ with $d(v)>2^m$ such that $d(u)\le2^m$ for every
proper prefix $u$ of~$v$. The class in question is the union of the classes
$C_\pi(v)$ for $v\in F$, as one sees by taking the least $t$ with
$d(\sigma_t)>2^m$, and these classes are pairwise disjoint because $F$ is
prefix-free. For every finite prefix-free set $F'$ we have
$\sum_{v\in F'}q^{-|v|}d(v)\le d(\eps)=1$. Indeed, by fairness
$q^{-|u|}d(u)=\sum_{e<q}q^{-|ue|}d(ue)$, so replacing the longest words of $F'$ that
share a parent $u$ by $u$ itself does not decrease the sum and keeps the set
prefix-free, and this process ends at $\{\eps\}$ or at~$\emptyset$. Hence the
measure is at most $\sum_{v\in F}q^{-|v|}\le2^{-m}\sum_{v\in F}q^{-|v|}d(v)\le2^{-m}$.
\end{proof}

\begin{proposition}\label{prop:sanity}
\leavevmode
\begin{enumerate}[(a),nosep]
\item For $q\ge2$, no computable $Y\in\seqs q$ satisfies $\KL_q(Y)$ or $\PKL_q(Y)$.
\item For $q\ge1$ there is $Y\in\seqs q$ with $\ML_q(Y)$, and $\ML_q(Y)$ implies
both $\KL_q(Y)$ and $\PKL_q(Y)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $Y$ be computable and $q\ge2$. Let $\pi(\sigma)=|\sigma|$, and let
$d(\sigma)=q^{|\sigma|}$ if $\sigma=Y\restr|\sigma|$ and $d(\sigma)=0$ otherwise.
If $\sigma=Y\restr|\sigma|$, only the child $\sigma Y(|\sigma|)$ has positive
capital, so $\sum_ed(\sigma e)=q^{|\sigma|+1}=q\,d(\sigma)$; otherwise all children
have capital~$0$. The capital is rational and computable, and along $Y$ it equals
$q^t$, so the strategy succeeds on~$Y$. A strategy is a partial strategy with the
same successes, so $\PKL_q(Y)$ fails as well.

(b) A test is determined by a c.e.\ set, so there are countably many tests, and
the class of the sequences that lie in every level of a given test is null. Hence
$\lambda_q$-almost every $Y$ satisfies $\ML_q(Y)$. Since $q\ge1$, $\lambda_q$ is a
probability measure, and such sequences $Y$ exist.

Let $s=(\pi,d,\hat d)$ be a partial strategy that succeeds on~$Y$. Let $U_m$ be the
union of the classes $C_\pi(v)$ over the words $v$ for which, for some~$t$, $\pi$
halts within $t$ steps on every proper prefix of $v$ and $\hat d(v,0)$ halts within
$t$ steps with a value larger than $2^m+1$. The classes $U_m$ are uniformly c.e.\
unions of cylinders. Since $|\hat d(v,0)-d(v)|\le1$, the class $U_m$ is contained
in the class of Lemma~\ref{lem:ville}, so $\lambda_q(U_m)\le2^{-m}$. Given $m$,
choose $t$ with $d(\sigma_t)>2^m+2$. Then $t\ge1$, and $s$ is defined at
$\sigma_{t-1}$, so $\hat d(\sigma_t,0)$ halts, with a value larger than $2^m+1$.
So $Y\in U_m$ for every $m$, and $\ML_q(Y)$ fails. For a strategy the same argument
applies, with Lemma~\ref{lem:ville} for its total scan rule.
\end{proof}

\begin{proposition}[Base invariance of ML randomness for sequences]\label{prop:mlbase}
For $r,a\ge1$ and $X\in\seqs r$, $\ML_{r^a}(V_aX)$ holds if and only if
$\ML_r(X)$ holds.
\end{proposition}

\begin{proof}
The map $V_a$ is a bijection from $\seqs r$ onto $\seqs{r^a}$ with
$V_a^{-1}\cyl u=\cyl{\mathrm{unpack}(u)}$, so it carries $\lambda_r$ to
$\lambda_{r^a}$, since both measures agree on cylinders.

Suppose that $\ML_r(X)$ holds, and let $(U_n)$ be a test over $[r^a]$ generated
by~$W$. The classes $V_a^{-1}(U_n)=\bigcup\{\cyl w:(n,\mathrm{pack}(w))\in W\}$ form
a test over $[r]$ with the same measures, so some level does not contain $X$, and
the corresponding level of $(U_n)$ does not contain $V_aX$.

Conversely, suppose that $\ML_{r^a}(V_aX)$ holds, and let $(T_n)$ be a test over
$[r]$, enumerated by a fixed program. Let $E(n,t)$ be the class of the sequences
$Z$ such that some prefix of $Z$ of length at most $t$ is enumerated into level
$n$ within $t$ steps. It depends only on $Z\restr t$, it increases with $t$, and
$\bigcup_tE(n,t)=T_n$. The set $W$ of the pairs $(n,u)$ with
$\cyl{\mathrm{unpack}(u)}\subseteq E(n,a|u|)$ is computable, and the class $U_n$ it
generates satisfies $V_a^{-1}(U_n)=T_n$. The inclusion $\subseteq$ holds because
$E(n,t)\subseteq T_n$; for the other inclusion, if $Z\in E(n,t)$, then
$u=V_aZ\restr t$ witnesses $V_aZ\in U_n$, because $a|u|\ge t$. So
$\lambda_{r^a}(U_n)=\lambda_r(T_n)\le2^{-n}$, some level $U_n$ does not contain
$V_aX$, and then $T_n$ does not contain~$X$.
\end{proof}

\begin{lemma}[Selection]\label{lem:selection}
Let $r\ge1$, let $e\colon\N\to\N$ be computable and strictly increasing, and let
$W\in\seqs r$. If $\ML_r\bigl((W(e(n)))_n\bigr)$ fails, then $\ML_r(W)$ fails.
\end{lemma}

\begin{proof}
For a word $\tau$ let $\mathrm{s}(\tau)=\tau(e(0))\cdots\tau(e(k-1))$, where $k$ is
the number of $i$ with $e(i)<|\tau|$; since $e$ is increasing, these are exactly
the $i<k$. Let $(T_n)$, generated by a c.e.\ set $G$, contain $(W(e(n)))_n$ in all
its levels, and let $U_n=\bigcup\{\cyl\tau:(n,\mathrm{s}(\tau))\in G\}$. Then
$U_n\subseteq\{Z:(Z(e(n)))_n\in T_n\}$, and this class has measure
$\lambda_r(T_n)$ because the map $Z\mapsto(Z(e(n)))_n$ carries $\lambda_r$ to
itself, $e$ being injective. Moreover $W\in U_n$: if $(W(e(n)))_n\in\cyl\sigma$ with
$(n,\sigma)\in G$, then the word $\tau=W\restr e(|\sigma|)$ satisfies
$\mathrm{s}(\tau)=\sigma$.
\end{proof}

\subsection{Reals}

\begin{definition}\label{def:expansion}
Let $b\ge2$. The \emph{base-$b$ expansion} of a real $x$ is the sequence
$e_b(x)\in\seqs b$ with $e_b(x)(n)=\lfloor b^{n+1}x\rfloor\bmod b$, where
$\lfloor\cdot\rfloor$ is the floor function truncated at~$0$. We write $\KL_b(x)$,
$\PKL_b(x)$ and $\ML_b(x)$ for $\KL_b(e_b(x))$, $\PKL_b(e_b(x))$ and
$\ML_b(e_b(x))$. A real $x$ is \emph{computable} if some computable sequence of
rationals $(s_n)$ satisfies $|s_n-x|\le2^{-n}$ for all~$n$.
\end{definition}

For $x\in[0,1)$, digit $n$ of $e_b(x)$ has weight $b^{-(n+1)}$, we have
$x=\sum_ne_b(x)(n)\,b^{-(n+1)}$, and $e_b(x)$ does not end in an infinite run of
the digit $b-1$; in particular, a $b$-adic rational gets its terminating expansion.
Conversely, every $X\in\seqs b$ that does not end in $b-1$ is $e_b(x)$ for
$x=\sum_nX(n)b^{-(n+1)}\in[0,1)$.

\begin{lemma}\label{lem:dependent}
If $b,q\ge2$ and $b^m=q^n$ with $m,n\ge1$, then there are $r\ge2$ and $a,c\ge1$
with $b=r^a$ and $q=r^c$.
\end{lemma}

\begin{proof}
Put $g=\gcd(m,n)$. For each prime~$\ell$ the exponents satisfy
$(m/g)\,v_\ell(b)=(n/g)\,v_\ell(q)$. Since $m/g$ and $n/g$ are coprime, $n/g$
divides $v_\ell(b)$, and $r=\prod_\ell\ell^{\,g\,v_\ell(b)/n}$ satisfies
$b=r^{n/g}$ and $q=r^{m/g}$. Since $b\ge2$, also $r\ge2$.
\end{proof}

\begin{proposition}\label{prop:reals}
Let $b,c\ge2$, $k\ge1$, and let $x$ be a real.
\begin{enumerate}[(a),nosep]
\item $e_{b^k}(x)=V_k\,e_b(x)$.
\item If $x$ is computable, then $\KL_b(x)$ fails.
\item $\ML_b(x)$ holds if and only if $\ML_c(x)$ holds.
\item $\ML_b(x)$ implies $\KL_b(x)$.
\item Some $x\in[0,1)$ satisfies $\ML_b(x)$ for every $b\ge2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Digit $n$ of $e_{b^k}(x)$ is $\lfloor b^{k(n+1)}x\rfloor\bmod b^k$. If we write
$\lfloor b^{k(n+1)}x\rfloor$ in base~$b$, its last $k$ digits are the digits
$kn,\dots,kn+k-1$ of $e_b(x)$, most significant first.

(b) Let $x$ be computable. We may assume $x\in[0,1)$, because $e_b(x)$ depends only
on the fractional part of $x$ for $x\ge0$ and is constant for $x<0$. If $x$ is a
$b$-adic rational, $e_b(x)$ is eventually~$0$. Otherwise, for each $n$ the real
$b^{n+1}x$ is not an integer, so an unbounded search through the rational
approximations of $x$ finds one that determines $\lfloor b^{n+1}x\rfloor$. In both
cases $e_b(x)$ is a computable sequence, and Proposition~\ref{prop:sanity}(a)
applies.

(c) Again we may assume $x\in[0,1)$. Let $U$ be a base-$c$ test that covers
$e_c(x)$. Let level $n$ of a base-$b$ test $V$ be generated by the base-$b$ words
$u$ of length $c\,|w|$ whose $b$-adic interval meets the $c$-adic interval of a word
$w$ enumerated into level $n+2$ of~$U$. Since $x$ lies in both intervals, $V$ covers
$e_b(x)$. For the measure, replace each enumerated $w$ by its shortest enumerated
prefix~$w^*$; these prefixes generate pairwise disjoint cylinders with the same
union. Every sequence in a cylinder $\cyl u$ as above is the expansion of a real in
$[(w^*-1)c^{-m},(w^*+2)c^{-m}]$, where $m=|w^*|$ and $w^*$ is read as an integer in
base~$c$, and the sequences that expand reals in an interval of length $3c^{-m}$
have measure at most $4c^{-m}$. Hence
$\lambda_b(V_n)\le4\lambda_c(U_{n+2})\le2^{-n}$. By symmetry the equivalence
follows.

(d) This is Proposition~\ref{prop:sanity}(b) applied to $e_b(x)$.

(e) Take $Y\in\seqs2$ with $\ML_2(Y)$, which exists by
Proposition~\ref{prop:sanity}(b). It is not computable, so it is not eventually
equal to~$1$, and $Y=e_2(x)$ for some $x\in[0,1)$. Part~(c) applies.
\end{proof}

%======================================================================
\section{Partial and total strategies}\label{sec:partial}

A strategy is a partial strategy whose scan rule and approximations always halt,
and it has the same transcripts and the same successes when it is regarded as a
partial strategy. So $\PKL_q$ implies $\KL_q$, and Theorem~\ref{thm:partial}
follows from the next theorem.

\begin{theorem}\label{thm:totalize}
Let $q\in\N$, let $Y\in\seqs q$, and let $s$ be a partial strategy over $[q]$ that
succeeds on~$Y$. Then some strategy over $[q]$ succeeds on~$Y$.
\end{theorem}

For $q=2$ this is Merkle's theorem. Bienvenu's sketch splits the bets according to
the parity of the position read~\cite[Remark~1.7.7]{Bienvenu2008}, and klr
formalizes this totalization for binary programs with rational
wagers~\cite{klr}. Two features are new here: the alphabet is arbitrary, and the
capital is real-valued and only approximable, so the simulation cannot reproduce
the bets exactly. We build two total strategies $T_0$ and $T_1$. The strategy $T_b$
simulates $s$ with a step budget, bets only on the positions of parity~$b$ that $s$
reads, and spends the waiting time, while a simulated computation has not halted,
on reading \emph{fillers}, which are fresh positions of parity $1-b$. Digits that
$s$ requests after they have been read as fillers are taken from a cache. Since $s$
reads distinct positions, a position of parity $b$ requested by $s$ has never been
read as a filler, so $T_b$ can bet on it.

\subsection{The strategies $T_0$ and $T_1$}

Let $s=(\pi,d,\hat d)$ be a partial strategy over $[q]$ that succeeds on $Y$; then
$q\ge1$. Fix programs for $\pi$ and $\hat d$, and write $\pi^t(\sigma)$ and
$\hat d^t(\sigma,n)$ for their outputs if they halt within $t$ steps. Let
$w=(d+1)/2$. Then $w\ge\frac12$, $w(\eps)=1$ and $\sum_{e<q}w(\sigma e)=q\,w(\sigma)$.

Let $m(\sigma)=|\sigma|+4$. We say that $(\sigma,t)$ is \emph{ready with position
$p$} if $\pi^t(\sigma)=p$ and $\hat d^t(\sigma e,m(\sigma))$ is defined for every
$e<q$. In that case we put
\[
\ell_e=\max\Bigl(\frac{\hat d^t(\sigma e,m(\sigma))+1}{2}-2^{-m(\sigma)},\,0\Bigr),
\qquad
g_e=\frac{q\,\ell_e}{\sum_{e'<q}\ell_{e'}},
\]
with $g_e=1$ for all $e$ if the denominator is~$0$. Thus $g_e\ge0$ and
$\sum_eg_e=q$. Fix $b\in\{0,1\}$. A \emph{state} is a triple $(\sigma,A,t)$
consisting of a word $\sigma$ (the simulated history), a finite list $A$ of pairs
(position, digit) (the cache), and a number $t\in\N$ (the step budget). Let
$f(A)=2N+1-b$, where $N$ is larger than every position occurring in~$A$; this is a
position of parity $1-b$ that does not occur in~$A$. In the state $(\sigma,A,t)$
the strategy $T_b$ reads a position $k$ and, on reading the digit $e$, multiplies
its capital by a factor and moves to a new state, as follows.
\begin{itemize}[nosep]
\item[(W)] If $(\sigma,t)$ is not ready, then $k=f(A)$, the factor is $1$, and the
new state is $(\sigma,\,A+(k,e),\,t+1)$.
\item[(F)] If $(\sigma,t)$ is ready with position $p$ and $p$ does not occur in
$A$, then $k=p$, the factor is $g_e$ if $p\equiv b\pmod2$ and $1$ otherwise, and
the new state is $(\sigma e,\,A+(p,e),\,0)$.
\item[(C)] If $(\sigma,t)$ is ready with position $p$ and $(p,x)$ is the first pair
in $A$ with position $p$, then $k=f(A)$, the factor is $1$, and the new state is
$(\sigma x,\,A+(k,e),\,0)$.
\end{itemize}
The state after a history $h$ of digits is obtained from $(\eps,\emptyset,0)$ by
these rules. The scan rule of $T_b$ maps $h$ to the position read in that state,
and the capital $D(h)$ of $T_b$ is the product of the factors along~$h$.

\begin{claim}\label{claim:Tb}
$T_b$ is a strategy with rational capital.
\end{claim}

\begin{proof}
By induction on $h$, the positions in the state after $h$ are exactly the positions
read along $h$, and each step reads a position that is not among them; so the scan
rule never reads a position twice on any history. The factors are nonnegative and
sum to $q$ over the digits, so $D$ is a capital process, and it is rational-valued.
The rules use only simulations with a bounded number of steps, so the scan rule and
$D$ are primitive recursive.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:totalize}}

Let $\sigma_k$ be the transcript of $s$ on~$Y$ and $p_k=\pi(\sigma_k)$. These are
defined for all $k$, and the positions $p_k$ are pairwise distinct. Let
$(\Sigma_n,A_n,t_n)$ be the state of $T_b$ after its first $n$ reads on~$Y$.

\begin{claim}[Invariant]\label{claim:invariant}
For every $n$: every pair $(k,x)\in A_n$ satisfies $x=Y(k)$; $\Sigma_n=\sigma_j$ for
some $j$; and every position in $A_n$ is a filler, of parity $1-b$, or one of
$p_0,\dots,p_{j-1}$.
\end{claim}

\begin{proof}
By induction on $n$. Digits are recorded as they are read from~$Y$. If the state is
ready with position $p$ at $\Sigma_n=\sigma_j$, then $p=\pi(\sigma_j)=p_j$. In
case~(F) the new history is $\sigma_jY(p_j)=\sigma_{j+1}$ and $p_j$ is added to the
cache; in case~(C) the cached digit is $Y(p_j)$ and a filler is added; in case~(W) a
filler is added.
\end{proof}

Consequently, if $p_j\equiv b\pmod2$ and the state at $\sigma_j$ is ready, then
$p_j$ does not occur in the cache, because fillers have the other parity and
$p_j\neq p_i$ for $i<j$. So case~(F) applies, and $T_b$ bets on~$p_j$. Moreover
every stage $\sigma_j$ is passed: $s$ is defined at $\sigma_j$, so $(\sigma_j,t_0)$
is ready for some $t_0$, readiness persists as $t$ grows, and each step of case~(W)
increases $t$. Hence after finitely many fillers a step of case~(F) or~(C) moves the
simulated history from $\sigma_j$ to $\sigma_{j+1}$.

\begin{lemma}[Bet bound]\label{lem:gain}
If $\hat d^t(\sigma e,m(\sigma))$ is defined for every $e<q$, then
$g_e\ge\frac{w(\sigma e)}{w(\sigma)}\bigl(1-2^{-|\sigma|-2}\bigr)$ for every $e<q$.
\end{lemma}

\begin{proof}
Let $\delta=2^{-m(\sigma)}\le\frac1{16}$. Since $\hat d$ is within $\delta$ of $d$,
the number $\frac{\hat d^t(\sigma e,m(\sigma))+1}2$ is within $\delta/2$ of
$w(\sigma e)$, so $w(\sigma e)-2\delta\le\ell_e\le w(\sigma e)$. Since
$w(\sigma e)\ge\frac12$, every $\ell_e$ is positive and
$0<\sum_e\ell_e\le\sum_ew(\sigma e)=q\,w(\sigma)$. Hence
\[
g_e\ \ge\ \frac{\ell_e}{w(\sigma)}\ \ge\ \frac{w(\sigma e)-2\delta}{w(\sigma)}
\ \ge\ \frac{w(\sigma e)}{w(\sigma)}(1-4\delta),
\]
where we used $2\delta\le4\delta\,w(\sigma e)$; and $4\delta=2^{-|\sigma|-2}$.
\end{proof}

\begin{lemma}[Stages]\label{lem:reaches}
Let $D_n$ be the capital of $T_b$ after its first $n$ reads on $Y$, and let
$P_b(k)=\prod\{w(\sigma_{j+1})/w(\sigma_j):j<k,\ p_j\equiv b\pmod 2\}$. For every
$k$ there is $n$ with $\Sigma_n=\sigma_k$ and
$D_n\ge P_b(k)\bigl(\frac12+2^{-k-1}\bigr)$.
\end{lemma}

\begin{proof}
For $k=0$ take $n=0$; the capital is $1=P_b(0)(\frac12+\frac12)$. Suppose that $n$
works for $k$, and follow the run until the simulated history becomes
$\sigma_{k+1}$; the steps of case~(W) do not change the capital. If
$p_k\not\equiv b\pmod 2$, the last step has factor~$1$, $P_b(k+1)=P_b(k)$, and
$\frac12+2^{-k-1}\ge\frac12+2^{-k-2}$. If $p_k\equiv b\pmod2$, the last step is of
case~(F), and its factor is at least $\frac{w(\sigma_{k+1})}{w(\sigma_k)}(1-x)$ with
$x=2^{-k-2}$, by Lemma~\ref{lem:gain}. Since $x\le\frac14$, we have
$(\frac12+2x)(1-x)=\frac12+\frac32x-2x^2\ge\frac12+x$, which is the claim for
$k+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:totalize}]
We have
$P_0(k)P_1(k)=\prod_{j<k}w(\sigma_{j+1})/w(\sigma_j)=w(\sigma_k)=(d(\sigma_k)+1)/2$,
which is unbounded because $s$ succeeds on~$Y$. Both factors are nonnegative, so one
of them, say $P_b$, is unbounded. By Lemma~\ref{lem:reaches} the capital of $T_b$ on
$Y$ is unbounded, and $T_b$ succeeds on~$Y$.
\end{proof}

The strategies $T_0$ and $T_1$ depend only on the programs for $\pi$ and $\hat d$,
and not on~$Y$. So one of two fixed total strategies succeeds wherever $s$
succeeds.

\begin{proof}[Proof of Theorem~\ref{thm:partial}]
If a strategy succeeds on $Y$, then the same strategy, regarded as a partial
strategy, succeeds on $Y$; so $\PKL_q(Y)$ implies $\KL_q(Y)$. If a partial strategy
succeeds on $Y$, then some strategy succeeds on $Y$ by Theorem~\ref{thm:totalize};
so $\KL_q(Y)$ implies $\PKL_q(Y)$.
\end{proof}

\begin{corollary}\label{cor:partialreals}
For every $b\ge2$ and every real $x$, $\PKL_b(x)$ holds if and only if $\KL_b(x)$
holds.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:partial} to $Y=e_b(x)$.
\end{proof}

\subsection{Comparison with other definitions}

Two further checks concern Definition~\ref{def:partial}. First, the implication
from $\ML_q$ to $\PKL_q$ has the direct proof of Proposition~\ref{prop:sanity}(b),
which does not use Theorem~\ref{thm:totalize}: a partial scan reaches a history
$\sigma$ only on inputs that agree with $\sigma$ at $|\sigma|$ distinct positions,
so Ville's inequality holds for partial scans (Lemma~\ref{lem:ville}). Second, for
$q=2$, the formalization proves (Section~\ref{sec:formal}) that every strategy
in the sense of~\cite[Section~2]{MMNRS2006} with rational stakes yields a partial
strategy in our sense that succeeds on the same sequences, so $\PKL_2(Y)$ implies
KL randomness of $Y$ in the sense of~\cite{MMNRS2006}. Conversely, a total strategy
can be replaced by one with the same scan rule and positive rational capital that
succeeds wherever it does~\cite[Lemma~2]{LiuMeng2026}, and the stakes of such a
strategy form a stake function in the sense of~\cite{MMNRS2006}. With
Theorem~\ref{thm:partial}, the two notions therefore agree. This converse is not
part of the formalization.

%======================================================================
\section{Strategies that read whole digits}\label{sec:easy}

\begin{definition}\label{def:br}
Let $r,a\ge1$. A scan rule $\pi$ over $[r]$ is \emph{$a$-block-respecting} if for
every $\sigma$ with $a\mid|\sigma|$ we have $a\mid\pi(\sigma)$ and
$\pi(\sigma\tau)=\pi(\sigma)+|\tau|$ for every $\tau$ with $|\tau|<a$. We write
$\BR_a(X)$ if no strategy over $[r]$ whose scan rule is $a$-block-respecting
succeeds on $X\in\seqs r$.
\end{definition}

Whenever such a scan rule has read a multiple of $a$ digits, it starts an aligned
block of $a$ positions and reads the whole block in order, whatever the digits are.
Every scan rule is $1$-block-respecting, so $\BR_1=\KL_r$.

\begin{theorem}[Bridge]\label{thm:bridge}
For $r,a\ge1$ and $X\in\seqs r$, $\KL_{r^a}(V_aX)$ holds if and only if $\BR_a(X)$
holds.
\end{theorem}

A strategy over $[r^a]$ is simulated in base~$r$ by reading the $a$ digits of each
requested letter consecutively and by splitting the $r^a$-way bet into $a$
successive conditional $r$-way bets; this is the simulation behind
\cite[Proposition~1.2]{KjosHanssen2026}. Conversely, a block-respecting strategy
observed only at block boundaries is a strategy over $[r^a]$. Between boundaries
its capital grows by a factor of at most $r^{a-1}$, so success is preserved. Let
$\varrho(w)=(a-(|w|\bmod a))\bmod a$ be the number of base-$r$ digits missing from
the current letter.

\begin{proof}
($\Leftarrow$) Let $(\pi,d)$ be a strategy over $[r^a]$ that succeeds on $V_aX$.
Define a strategy over $[r]$ by
\[
\pi'(w)=a\,\pi(\mathrm{pack}(w))+(|w|\bmod a),\qquad
d'(w)=r^{-\varrho(w)}\sum_{\nu\in[r]^{\varrho(w)}}d(\mathrm{pack}(w\nu)).
\]
Thus $d'(w)$ is the average of $d$ over all completions of the current letter, and
$d'$ agrees with $d$ at letter boundaries: $d'(\mathrm{unpack}(u))=d(u)$ for all
$u\in\words{r^a}$. Write $w=\mathrm{unpack}(u)\tau$ with $|\tau|<a$. If $\tau=\eps$,
then $\varrho(we)=a-1$ for all $e$, and
\[
\sum_{e<r}d'(we)=r^{1-a}\sum_{\nu\in[r]^a}d\bigl(u\,\val(\nu)\bigr)
=r^{1-a}\sum_{f<r^a}d(uf)=r\,d(u)=r\,d'(w).
\]
If $0<|\tau|<a$, then $\varrho(we)=\varrho(w)-1$, and splitting the sum that
defines $d'(w)$ according to the first digit of $\nu$ gives
$\sum_ed'(we)=r\,d'(w)$. Clearly $d'\ge0$ and $d'(\eps)=1$, and averaging
approximations of $d$ approximates $d'$ with the same error. If
$\pi'(w\restr m)=\pi'(w)$ with $m<|w|$, then $m\equiv|w|\pmod a$, so
$\lfloor m/a\rfloor<\lfloor|w|/a\rfloor$ and
$\pi(\mathrm{pack}(w)\restr\lfloor m/a\rfloor)=\pi(\mathrm{pack}(w))$, which
contradicts the definition of a scan rule for~$\pi$. If $a\mid|w|$, then
$a\mid\pi'(w)$, and $\pi'(w\tau)=\pi'(w)+|\tau|$ for $|\tau|<a$; so $\pi'$ is
$a$-block-respecting. Let $(\sigma_n)$ and $(w_t)$ be the transcripts of $\pi$ on
$V_aX$ and of $\pi'$ on $X$. By induction on $n$ and on $j\le a$,
$w_{an+j}=\mathrm{unpack}(\sigma_n)X(ak_n)\cdots X(ak_n+j-1)$ with
$k_n=\pi(\sigma_n)$. For $j=a$, the last $a$ digits represent $V_aX(k_n)$, so
$w_{a(n+1)}=\mathrm{unpack}(\sigma_{n+1})$. Hence $d'(w_{an})=d(\sigma_n)$ is
unbounded, and $\BR_a(X)$ fails.

($\Rightarrow$) Let $(\pi,d)$ be a strategy over $[r]$ with an
$a$-block-respecting scan rule that succeeds on~$X$. Define
$\pi''(u)=\pi(\mathrm{unpack}(u))/a$, which is an integer because
$a\mid|\mathrm{unpack}(u)|$, and $d''(u)=d(\mathrm{unpack}(u))$. Iterating
fairness gives $\sum_{\nu\in[r]^a}d(w\nu)=r^ad(w)$, so
$\sum_{f<r^a}d''(uf)=r^ad''(u)$, and approximations of $d$ approximate~$d''$. The
scan rule $\pi''$ never repeats a position because $\pi$ does not, applied to the
words $\mathrm{unpack}(u\restr m)=\mathrm{unpack}(u)\restr am$. Because $\pi$ reads
an aligned block in order after each multiple of $a$ reads, the transcript of $\pi$
on $X$ at time $an$ is $\mathrm{unpack}$ of the transcript of $\pi''$ on $V_aX$ at
time~$n$. Finally, $d(we)\le r\,d(w)$ by fairness and nonnegativity, so the capital
at time $an+j$, for $j<a$, is at most $r^{a-1}$ times the capital at time $an$.
Since the capital of $(\pi,d)$ is unbounded, it is unbounded at the times $an$, and
$(\pi'',d'')$ succeeds on $V_aX$.
\end{proof}

\begin{proposition}\label{prop:dvd}
Let $a,c\ge1$ with $a\mid c$. Every $c$-block-respecting scan rule is
$a$-block-respecting. Consequently, for $r\ge1$ and $X\in\seqs r$,
$\KL_{r^a}(V_aX)$ implies $\KL_{r^c}(V_cX)$.
\end{proposition}

\begin{proof}
Let $\pi$ be $c$-block-respecting and let $a\mid|\sigma|$. Write
$\sigma=\sigma'\xi$ with $|\sigma'|=c\lfloor|\sigma|/c\rfloor$. Then
$|\xi|=|\sigma|\bmod c$ is a multiple of $a$, because $a\mid c$, so
$|\xi|\le c-a$. Since $\pi(\sigma)=\pi(\sigma')+|\xi|$ and $c\mid\pi(\sigma')$, we
get $a\mid\pi(\sigma)$; and for $|\tau|<a$ we have $|\xi\tau|<c$, so
$\pi(\sigma\tau)=\pi(\sigma')+|\xi|+|\tau|=\pi(\sigma)+|\tau|$. Hence $\BR_a(X)$
implies $\BR_c(X)$, and the second statement follows from
Theorem~\ref{thm:bridge} for $a$ and for~$c$.
\end{proof}

%======================================================================
\section{Splitting over larger alphabets}\label{sec:split}

The following theorem is the even/odd case of the splitting theorem of Merkle,
Miller, Nies, Reimann and Stephan~\cite[Theorem~12]{MMNRS2006}, which is stated
there for binary sequences. We write $\ML_q$ for ML randomness over~$[q]$.

\begin{theorem}[Splitting over $r^c$ letters]\label{thm:split}
Let $r,c\ge1$ and $Y\in\seqs{r^c}$. If $\KL_{r^c}(Y)$, then
$\ML_{r^c}\bigl((Y(2n))_{n}\bigr)$ or $\ML_{r^c}\bigl((Y(2n+1))_{n}\bigr)$.
\end{theorem}

By Theorem~\ref{thm:bridge} and Proposition~\ref{prop:mlbase}, applied to the
sequence $X\in\seqs r$ with $V_cX=Y$, Theorem~\ref{thm:split} is equivalent to the
following statement about block-respecting strategies.

\begin{theorem}[Block splitting]\label{thm:blocksplit}
Let $r,c\ge1$ and $X\in\seqs r$. If $\BR_c(X)$, then $\ML_r(\Ev_cX)$ or
$\ML_r(\Od_cX)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:split} from Theorem~\ref{thm:blocksplit}]
Let $Y\in\seqs{r^c}$ with $\KL_{r^c}(Y)$, and let $X\in\seqs r$ be the sequence with
$V_cX=Y$. By Theorem~\ref{thm:bridge}, $\BR_c(X)$ holds, and by
Theorem~\ref{thm:blocksplit}, $\ML_r(\Ev_cX)$ or $\ML_r(\Od_cX)$ holds. Since
$V_c(\Ev_cX)=(Y(2n))_n$ and $V_c(\Od_cX)=(Y(2n+1))_n$,
Proposition~\ref{prop:mlbase} gives the claim.
\end{proof}

We follow the proof of~\cite[Theorem~12]{MMNRS2006} in the form of the binary
even/odd case formalized in~\cite{klr}. Suppose that tests cover both halves. One
of the halves, the \emph{target}, enters each of infinitely many levels of its test
no later than the other half, the \emph{oracle}, enters the corresponding level of
its test. A strategy that reads the oracle without betting can then compute, from
the oracle prefix, martingales that bet on the target and gain $2^m$ on level~$m$.
The new point is that the strategy must be $c$-block-respecting. We achieve this by
a scheduler that starts a block of the target only when the stakes for all $c$
digits of that block are already computable, and that otherwise reads the next
block of the oracle.

The digit of index $n$ of $\Ev_cX$ sits at position $2c\lfloor n/c\rfloor+(n\bmod c)$
of $X$, and that of $\Od_cX$ at position $2c\lfloor n/c\rfloor+c+(n\bmod c)$. Each
block of $c$ digits of either half occupies an aligned block of $c$ positions
of~$X$.

\begin{lemma}[Block scheduler]\label{lem:scheduler}
Let $(B,A)$ be $(\Ev_cX,\Od_cX)$ or $(\Od_cX,\Ev_cX)$. Let
$\mathrm{ready}\colon\words r\times\N\to\{0,1\}$ and
$\mathrm{bet}\colon\words r\times\words r\times[r]\to\Q$ be computable, and suppose
that $\mathrm{ready}(o,n)=1$ implies $\mathrm{ready}(o,n')=1$ for $n'\le n$. Let
$Q\colon\words r\to\Q$ and $\mathrm q\colon\words r\times[r]\to\Q$ be functions with
$Q(\eps)=1$, $Q>0$, $\sum_e\mathrm q(v,e)=0$ and $Q(ve)=Q(v)+\mathrm q(v,e)$.
Suppose that
\begin{enumerate}[(a),nosep]
\item for every $n$ there is $K$ with $\mathrm{ready}(A\restr k,n)=1$ for all
$k\ge K$;
\item if $\mathrm{ready}(A\restr k,n)=1$, then
$\mathrm{bet}(A\restr k,B\restr n,e)=\mathrm q(B\restr n,e)$ for every~$e$;
\item $\sup_nQ(B\restr n)=\infty$.
\end{enumerate}
Then $\BR_c(X)$ fails.
\end{lemma}

\begin{proof}
The strategy keeps a state $(o,v,C)$ consisting of the digits $o$ of the oracle half
read so far, the digits $v$ of the target half read so far, and a rational
capital~$C$; initially the state is $(\eps,\eps,1)$. It \emph{reads a target
digit} if $|v|\not\equiv0\pmod c$, or if $|o|\equiv0\pmod c$ and
$\mathrm{ready}(o,|v|+c-1)=1$; in that case it reads the position of the target
digit of index~$|v|$. Otherwise it reads the position of the oracle digit of
index~$|o|$. Before a target digit it computes the requested fractions
$\varphi(e)=\mathrm{bet}(o,v,e)/C$ (or $\varphi=0$ if $C=0$), centres them by
$\bar\varphi(e)=\varphi(e)-\frac1r\sum_{e'}\varphi(e')$, and uses $\bar\varphi$ if
$\bar\varphi(e)\ge-1$ for all $e$, and the zero wager otherwise. Before an oracle
digit it wagers nothing. On reading $e$ the capital becomes $C(1+\bar\varphi(e))$.

\emph{Total strategy.} The wagers sum to $0$ and are at least $-1$, so the capital
is a nonnegative fair rational capital process on every history, and it is
computable. The target positions and the oracle positions are disjoint, and the
indices of both only grow, so no position is read twice.

\emph{Blocks.} By induction, at most one of $|o|$ and $|v|$ is not a multiple of
$c$, and $|o|+|v|$ is the number of digits read. After a multiple of $c$ reads, both
are multiples of~$c$, so the next read starts an aligned block, and the rule then
forces the remaining $c-1$ reads of that block, whatever the digits are. So the
scan rule is $c$-block-respecting.

\emph{Bets along $X$.} If $|v|\not\equiv0\pmod c$, then
$\mathrm{ready}(o,c\lfloor|v|/c\rfloor+c-1)=1$, because this was checked when the
block started and $o$ does not change inside a target block. By monotonicity,
$\mathrm{ready}(o,|v|)=1$ whenever a target digit is read. Along $X$, the words $o$
and $v$ are prefixes of $A$ and~$B$, so by (b) the requested stake is
$\mathrm{bet}(o,v,e)=\mathrm q(v,e)$. By induction $C=Q(v)$: the fractions
$\mathrm q(v,e)/Q(v)$ sum to~$0$ and are at least $-1$ because $Q(ve)>0$, so they are
used unchanged, and the new capital is $Q(v)+\mathrm q(v,e)=Q(ve)$.

\emph{Progress.} If $|v|=n\not\equiv0\pmod c$, the next read is a target digit. If
$n\equiv0\pmod c$, take $K$ for $n+c-1$ from (a). Oracle blocks are read until $|o|$
is a multiple of $c$ that is at least $K$, and then a target block starts. So every
target length is reached, the capital takes every value $Q(B\restr n)$, and by~(c)
it is unbounded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:blocksplit}]
Suppose that $\ML_r(\Ev_cX)$ and $\ML_r(\Od_cX)$ both fail, and fix tests that cover
the two halves, each enumerated by a fixed program. For a test $P$ let $E_P(n,t)$ be
the class of the sequences $Z$ such that some prefix of $Z$ of length at most $t$ is
enumerated into level $n$ within $t$ steps. It is a finite union of cylinders of
length~$t$, it increases with~$t$, $\bigcup_tE_P(n,t)=P_n$, and for a word $o$ with
$|o|\ge t$ it is decidable whether $\cyl o\subseteq E_P(n,t)$. For a half $Z$ that is
covered by its test $P$, let $\mathrm{wit}_Z(m)$ be the least $t$ with
$Z\in E_P(2m+2,t)$. For each $m$, one of the two witness times is at most the other,
so one of the halves, which we call the target $B$ (with test~$T$), satisfies
$\mathrm{wit}_B(m)\le\mathrm{wit}_A(m)$ for infinitely many~$m$, where the oracle $A$
is the other half (with test~$O$).

\emph{Martingales.} For $m\in\N$ let
$d_m(v)=r^{|v|}\lambda_r\bigl(E_T(2m+2,\mathrm{wit}_A(m))\cap\cyl v\bigr)$. This is
a nonnegative fair rational martingale over $[r]$ with
$d_m(\eps)\le\lambda_r(T_{2m+2})\le2^{-2m-2}$ and $d_m(v)\le r^{|v|}d_m(\eps)$. Put
$D_K(v)=\sum_{m<K}2^md_m(v)$. Then $D_K$ is fair, $D_K(\eps)\le\frac12$, and for
$L\le K$
\begin{equation}\label{eq:tail}
0\le D_K(v)-D_L(v)\le r^{|v|}\sum_{m\ge L}2^{-m-2}=r^{|v|}2^{-L-1}.
\end{equation}

\emph{Stakes and reserve.} Let $\kappa(n)=r(n+1)+n+6$; since $r\le2^r$, we have
$r^{n+1}2^{-\kappa(n)-1}\le2^{-n-6}$. Define
$\mathrm q(v,e)=D_{\kappa(|v|)}(ve)-D_{\kappa(|v|)}(v)$, $Q(\eps)=1$ and
$Q(ve)=Q(v)+\mathrm q(v,e)$. Then $\sum_e\mathrm q(v,e)=0$. Fix $v$ and
$K\ge\kappa(|v|)$. For a proper prefix $u$ of $v$, \eqref{eq:tail} applied to $u$
and to $ue$ with $L=\kappa(|u|)$ shows that $\mathrm q(u,e)$ differs from
$D_K(ue)-D_K(u)$ by at most $2^{-|u|-6}$. Summing along the prefixes of~$v$ gives
\[
\bigl|Q(v)-(D_K(v)+1-D_K(\eps))\bigr|\le\textstyle\sum_{j<|v|}2^{-j-6}\le\frac1{32},
\]
so $Q(v)\ge D_K(v)+\frac{15}{32}>0$, and in particular $Q(v)\ge2^md_m(v)$ for every
$m<\kappa(|v|)$. If $\mathrm{wit}_B(m)\le\mathrm{wit}_A(m)$, then
$B\in E_T(2m+2,\mathrm{wit}_A(m))$, a class determined by the first
$\mathrm{wit}_A(m)$ digits, so $d_m(B\restr n)=1$ and $Q(B\restr n)\ge2^m$ for all
large~$n$. This happens for infinitely many $m$, so $\sup_nQ(B\restr n)=\infty$.

\emph{Computable bets.} Let $\mathrm{ready}(o,n)=1$ if
$\cyl o\subseteq E_O(2m+2,|o|)$ for every $m<\kappa(n)$; this is computable and
monotone in~$n$. Let $\mathrm{bet}(o,v,e)$ be computed like $\mathrm q(v,e)$, with
$\mathrm{wit}_A(m)$ replaced by the least $t\le|o|$ such that
$\cyl o\subseteq E_O(2m+2,t)$. If $\mathrm{ready}(A\restr k,n)=1$, then
$A\in E_O(2m+2,k)$ for every $m<\kappa(n)$, so $\mathrm{wit}_A(m)\le k$, and the least
such $t$ for $o=A\restr k$ is $\mathrm{wit}_A(m)$. Hence
$\mathrm{bet}(A\restr k,v,e)=\mathrm q(v,e)$ whenever $|v|=n$. Condition~(a) holds
with $K=\max_{m<\kappa(n)}\mathrm{wit}_A(m)$. By Lemma~\ref{lem:scheduler},
$\BR_c(X)$ fails.
\end{proof}

A requested wager that would make the capital negative is replaced by no wager, so
the scheduler is a total strategy by itself, and no totalization step is needed;
along $X$ the replacement never happens.

%======================================================================
\section{The \texorpdfstring{$r$}{r}-ary Liu--Meng construction}\label{sec:lm}

This section adapts the construction of Liu and Meng~\cite{LiuMeng2026} to the
alphabet $[r]$ and states it in a general form (Theorem~\ref{thm:stage}) in which
the blocks can be confined to sets of positions and in which the description budget
can be chosen. The dependent case uses confinement to residue classes
(Theorem~\ref{thm:construction}), and the independent case uses confinement to
sparse sets of positions (Theorem~\ref{thm:lmset}) and to windows
(Theorem~\ref{thm:winlm}).

\paragraph{The binary construction.}
Liu and Meng impose, on infinitely many disjoint finite blocks of positions,
systems of independent parity equations of large rank, and they let $\mu$ be the
law of a sequence that is a uniformly random solution on each block and a fair coin
elsewhere. Each system has a description by a program of length about half its
rank, so the solutions of all systems lie in one ML test. To show that
$\mu$-almost every sequence is KL random, they use three facts. When a strategy
reads a position of a block, the next bit is \emph{fair} if the column of that
position lies in the span of the columns that have not yet been read, and
\emph{forced} otherwise, in which case the remaining rank drops. Strategies are
normalized so that their wager fractions are square
summable~\cite[Lemma~2]{LiuMeng2026}. The block of stage~$n$ is chosen in a
\emph{pool} of positions that each protected strategy either reads with high
probability or misses in large numbers~\cite[Lemma~3]{LiuMeng2026}, from a list of
sparse candidate systems most of which keep full rank on every large set of unread
positions~\cite[Lemma~4]{LiuMeng2026}. Estimates at finite stages transfer to $\mu$
and make the wagers at forced reads summable almost
surely~\cite[(6)--(11)]{LiuMeng2026}, and this bounds the capital. The
formalization~\cite{klr} of the construction allows an arbitrary restriction of the
positions at each stage, which Kjos-Hanssen used with the parity classes of
positions for base four~\cite{KjosHanssen2026}.

\paragraph{What changes over $r$ letters.}
A reduction to the binary case is not available, because for odd~$r$ no bit of a
uniform digit is uniform. We fix a prime $\mathfrak p$ dividing $r$ and impose
linear equations over $\F_{\mathfrak p}$ on the residues of the digits modulo
$\mathfrak p$. The argument changes in six places.
\begin{enumerate}[(1),nosep]
\item \emph{Fair or forced} (Lemma~\ref{lem:fairforced}). The residue at the next
position of a block is uniform if no rank drops and determined otherwise, and in
both cases the quotient of the digit by $\mathfrak p$ is uniform given the residue,
so digits with the same residue have equal conditional mass.
\item \emph{Capital at forced reads} (Lemma~\ref{lem:capital}). The multiplier of
the capital factors into a part that is fair within each residue class, which is
bounded almost surely by a maximal inequality, and a part whose factors are at most
$\exp\sum_e|f(e)|$.
\item \emph{Normalization over $r$ outcomes} (Lemma~\ref{lem:normalize}). The
returns are scaled by $1/(r-1)$, which keeps them in $(-1,1)$; by Bernoulli's
inequality this preserves a positive reserve and unboundedness.
\item \emph{Square budget in expectation.} Only the realized squared fractions have
a pathwise budget. At a fair read their conditional expectation dominates the square
of the scaled wager $\frac1r\sum_e|f(e)|$, and this is all that the candidate
estimate needs, because new pools lie beyond all earlier blocks and are read fairly
under the earlier stage laws.
\item \emph{Counting.} A system of rank $k$ over $\F_{\mathfrak p}$ has measure
$\mathfrak p^{-k}\le2^{-k}$, so the description test with binary programs is
unchanged.
\item \emph{Confinement} (Lemmas~\ref{lem:setpools} and~\ref{lem:pools}). Auxiliary
scan rules force the pools into a prescribed computable set of positions, and for
block-respecting scan rules a pool can be shifted by one position.
\end{enumerate}

\subsection{Affine blocks, descriptions and block laws}

Fix $r\ge2$ and a prime $\mathfrak p\mid r$. For a digit $e\in[r]$ let
$\mathrm{res}(e)=e\bmod\mathfrak p\in\F_{\mathfrak p}$ and
$\mathrm{quo}(e)=\lfloor e/\mathfrak p\rfloor$. The map
$e\mapsto(\mathrm{res}(e),\mathrm{quo}(e))$ is a bijection
$[r]\to\F_{\mathfrak p}\times[r/\mathfrak p]$, so under $\lambda_r$ the residue is
uniform and, given the residue, the quotient is uniform. Since $\mathfrak p\mid r$,
we have $\mathrm{res}(e+e')=\mathrm{res}(e)+\mathrm{res}(e')$ whenever $e+e'$ is
reduced modulo~$r$, and more generally $\mathrm{res}(m\bmod r)=m\bmod\mathfrak p$
for every integer~$m$.

\begin{definition}[Affine blocks]\label{def:codes}
An \emph{affine block} over $\F_{\mathfrak p}$ is a triple $c=(S,\mathsf A,y)$
consisting of a finite set $S\subseteq\N$ of positions (its \emph{support}), a
$k\times S$ matrix $\mathsf A$ over $\F_{\mathfrak p}$ of rank~$k$, and a vector
$y\in\F_{\mathfrak p}^k$ (its \emph{syndrome}). Its \emph{event} is
$[c]=\{X\in\seqs r:\mathsf A\,(\mathrm{res}\,X(s))_{s\in S}=y\}$, its \emph{rank}
is $\operatorname{rank}c=k$, and its \emph{width} is $\max S+1$. We write
$\mathsf A_s$ for the column of $\mathsf A$ indexed by $s\in S$, and we call
$S^+(c)=\{s\in S:\mathsf A_s\ne0\}$ the \emph{active support} of~$c$.
\end{definition}

Since $\mathsf A$ has rank $k$, we have $\lambda_r[c]=\mathfrak p^{-k}$. Membership
in $[c]$ depends only on the digits at the positions of $S^+(c)$, and the columns
$\mathsf A_s$, $s\in S^+(c)$, span $\F_{\mathfrak p}^k$. For a scan rule $\pi$ and a
history $v$, the \emph{remaining rank} of $c$ at $v$ is the rank of the submatrix of
$\mathsf A$ formed by the columns of the positions of $S$ that have not been read
along~$v$.

\paragraph{Descriptions.}
Following~\cite{klr}, a binary string encodes a program and an input, and a fixed
interpreter runs the program and decodes its output, if any, as a width $w$, $k$
rows of a matrix over $\F_{\mathfrak p}$ on the residues of the first $w$ digits, a
syndrome, and a certificate. The output is \emph{valid} if the certificate is a right
inverse of the matrix modulo~$\mathfrak p$; then the matrix has rank~$k$ and the
output is an affine block. A binary string $\mathtt u$ \emph{describes} an affine
block $c$ if the interpreter, run on $\mathtt u$, halts with a valid output that
equals~$c$. The set of blocks described by strings of length at most $t$ whose
computations halt within $t$ steps is computable from~$t$.

\paragraph{Block laws.}
Let $(c_n)$ be affine blocks with pairwise disjoint supports. The \emph{block law}
$\mu$ of $(c_n)$ is the probability measure on $\seqs r$ under which the residues on
each support form a uniformly random solution of the system of that block,
independently for different blocks, and all quotients and all digits outside the
supports are independent and uniform. It is constructed from its finite-dimensional
marginals by Kolmogorov's extension theorem, and $\mu[c_n]=1$ for every~$n$. We call
the positions outside all supports \emph{free}. Under $\mu$ the digits at free
positions are uniform and independent of each other and of all other digits.

\subsection{Fair and forced reads}

\begin{lemma}[Fair or forced]\label{lem:fairforced}
Let $c$ be an affine block, let $(c_j)$ be countably many affine blocks, let $\pi$ be
a scan rule over $[r]$, let $v$ be a history, $k=\pi(v)$, and
$H=[c]\cap\bigcap_j[c_j]\cap C_\pi(v)$. For $e\in[r]$ let $H_e=H\cap\{X(k)=e\}$.
\begin{enumerate}[(a),nosep]
\item If $\mathrm{res}(e)=\mathrm{res}(e')$, then $\lambda_r(H_e)=\lambda_r(H_{e'})$.
\item If $k$ lies in the support of $c$, the supports of the $c_j$ are disjoint from
the support of $c$, and reading $k$ does not lower the remaining rank of $c$, then
$\lambda_r(H_e)=\lambda_r(H)/r$ for every~$e$.
\item If $k$ lies in the support of $c$ and reading $k$ lowers the remaining rank of
$c$, then there is $y_0\in\F_{\mathfrak p}$ such that
$\lambda_r(H_e)=\frac{\mathfrak p}r\lambda_r(H)$ if $\mathrm{res}(e)=y_0$ and
$\lambda_r(H_e)=0$ otherwise.
\item If $k$ lies in none of the supports, then $\lambda_r(H_e)=\lambda_r(H)/r$ for
every~$e$.
\end{enumerate}
\end{lemma}

\begin{proof}
The class $C_\pi(v)$ depends only on the digits at the positions read along~$v$, and
$k$ is not one of them. The events of the blocks depend only on residues.

(a) Exchanging the digits $e$ and $e'$ at position $k$ preserves $\lambda_r$, all
residues and $C_\pi(v)$, and it maps $H_e$ onto $H_{e'}$.

(b) Let $U$ be the set of unread positions of the support of $c$, so $k\in U$. If
reading $k$ does not lower the remaining rank, the column of $k$ is a combination
$\sum_{j\in U\setminus\{k\}}\gamma_j\,\mathsf A_j$ of the other unread columns, so the
vector $z$ with $z_k=1$, $z_j=-\gamma_j$ on $U\setminus\{k\}$ and $z=0$ elsewhere
lies in the kernel of~$\mathsf A$. Adding $tz$ to the residues of $X$, and keeping
the quotients, preserves $\lambda_r$, the event $[c]$, the events $[c_j]$ (whose
supports avoid $U$) and $C_\pi(v)$ (since $z$ vanishes on the read positions), and
it adds $t$ to the residue at~$k$. So all residues at $k$ have the same mass, and
by (a) all $r$ digits do.

(c) If reading $k$ lowers the remaining rank, the column of $k$ is not in the span of
the other unread columns. For $X,X'\in H$ the digits at the read positions agree, so
$\mathsf A$ maps the difference of their residue vectors on the unread positions
to~$0$. The $k$-component of this difference must vanish, since otherwise the column
of $k$ would lie in the span of the others. So all $X\in H$ have the same residue
$y_0$ at~$k$, and by (a) the $r/\mathfrak p$ digits with that residue share the mass
equally.

(d) Translating the residue at $k$ and exchanging digits at $k$ preserve every event
involved.
\end{proof}

By Lemma~\ref{lem:fairforced}, applied to the finite stages that define a block law
$\mu$, the conditional law of the next digit under $\mu$ has two properties at every
history $v$ of a scan rule $\pi$: digits with the same residue have equal mass, and if
reading $\pi(v)$ lowers the remaining rank of no block, then every digit has
conditional mass $1/r$. We call the read at $v$ \emph{fair} in the latter case and
\emph{forced} otherwise.

\begin{lemma}[Capital at forced reads]\label{lem:capital}
Let $\mu$ be a probability measure on $\seqs r$, $\pi$ a scan rule, and
$\mathrm{fair}$ a set of histories. Suppose that, for every history $v$ and all
digits $e,e'$, $\mu(C_\pi(ve))=\frac1r\mu(C_\pi(v))$ if $v\in\mathrm{fair}$, and
$\mu(C_\pi(ve))=\mu(C_\pi(ve'))$ if $\mathrm{res}(e)=\mathrm{res}(e')$. Let
$N(\eps)=1$ and $N(ve)=N(v)(1+f(v,e))$ with $f(v,e)\ge-\frac12$ and
$\sum_ef(v,e)=0$. If $\mu$-almost surely
$\sum_t[\sigma_t\notin\mathrm{fair}]\sum_e|f(\sigma_t,e)|<\infty$ along the
transcript $(\sigma_t)$, then $\mu$-almost surely $\sup_tN(\sigma_t)<\infty$.
\end{lemma}

\begin{proof}
For $v$ and $e$ let $g(v,e)$ be the average of $f(v,e')$ over the digits $e'$ with
$\mathrm{res}(e')=\mathrm{res}(e)$. Then $g\ge-\frac12$ and
$|g(v,e)|\le\sum_{e'}|f(v,e')|$. Write $N=A\cdot F$, where $A$ and $F$ are the
products along the history of the factors
\[
\alpha(v,e)=\begin{cases}1+f(v,e),&v\in\mathrm{fair},\\
\frac{1+f(v,e)}{1+g(v,e)},&v\notin\mathrm{fair},\end{cases}
\quad\text{and}\quad
\beta(v,e)=\begin{cases}1,&v\in\mathrm{fair},\\ 1+g(v,e),&v\notin\mathrm{fair}.\end{cases}
\]
Both factors are nonnegative. The process $A$ satisfies
$\sum_eA(ve)\,\mu(C_\pi(ve))=A(v)\,\mu(C_\pi(v))$: for $v\in\mathrm{fair}$ because
$\sum_e(1+f(v,e))/r=1$, and otherwise because the masses $\mu(C_\pi(ve))$ are
constant on each residue class and, on each class, the sums of $1+f(v,e)$ and of
$1+g(v,e)$ agree. The argument of Lemma~\ref{lem:ville}, with $\mu(C_\pi(v))$ in
place of $q^{-|v|}$, gives $\mu\{\sup_tA(\sigma_t)>a\}\le1/a$, so $A$ is almost
surely bounded. Moreover
$F(\sigma_t)\le\exp\sum_{s<t,\ \sigma_s\notin\mathrm{fair}}\sum_e|f(\sigma_s,e)|$,
which is almost surely bounded by hypothesis.
\end{proof}

Liu and Meng bound the capital with an $L^2$ martingale convergence argument. The
factorization above, which klr also uses in the binary case, handles the residue
classes directly.

\subsection{Normalization}

\begin{lemma}[Normalization over $r$ outcomes]\label{lem:normalize}
Let $s=(\pi,d)$ be a strategy over $[r]$. There is a strategy $s^*=(\pi,N)$ with the
same scan rule and positive rational capital such that, with
$f(v,e)=N(ve)/N(v)-1$ and $\mathrm{w}(v)=\frac1r\sum_e|f(v,e)|$:
\begin{enumerate}[(i),nosep]
\item $|f(v,e)|\le\frac12$ and $\sum_ef(v,e)=0$; hence $\mathrm{w}(v)\le\frac12$
and $\mathrm{w}(v)^2\le\frac1r\sum_ef(v,e)^2$;
\item along every $X$, $\sum_{t<n}f(\sigma_t,X(\pi(\sigma_t)))^2\le\frac12$ for
every~$n$;
\item $s^*$ succeeds on every $X$ on which $s$ succeeds.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Reserve.} Let $\hat d$ approximate $d$, and put
$\hat c(v,e)=\hat d(ve,|v|+3)$ and
$R(ve)=R(v)+\frac12\bigl(\hat c(v,e)-\frac1r\sum_{e'}\hat c(v,e')\bigr)$, with
$R(\eps)=1$. Then $R$ is fair, rational and computable, and the increments of $R$
differ from those of $(d+1)/2$ by at most $2^{-|v|-3}$, so
$|R(v)-(d(v)+1)/2|\le\frac14$. Hence $R\ge\frac14$, and $R$ is unbounded wherever $d$
is.

\emph{Scaled returns.} Let $x(v,e)=\bigl(R(ve)/R(v)-1\bigr)/(r-1)$. Then
$\sum_ex(v,e)=0$, and $-1<x(v,e)<1$ because $0<R(ve)<\sum_{e'}R(ve')=rR(v)$, all
children being positive and $r\ge2$. By Bernoulli's inequality,
$1+y/(r-1)\ge(1+y)^{1/(r-1)}$ for $y\ge-1$, so along every path
$C_n=\prod_{t<n}(1+x_t)\ge(R(\sigma_n)/R(\eps))^{1/(r-1)}\ge4^{-1/(r-1)}$, where
$x_t=x(\sigma_t,X(\pi(\sigma_t)))$; and $C_n$ is unbounded wherever $R$ is.

\emph{Damping.} With $Q(v)$ the sum of the squared realized returns along $v$, let
$f(v,e)=x(v,e)/(2(1+Q(v)))$ and $N(ve)=N(v)(1+f(v,e))$, $N(\eps)=1$. Then
$|f|\le\frac12$, $\sum_ef(v,e)=0$, $N>0$ is rational and computable, and (i) follows
by the Cauchy--Schwarz inequality. Along a path, with $Q_t=\sum_{s<t}x_s^2$ and
$h_t=x_t/(2(1+Q_t))$, we have $1+Q_{t+1}\le2(1+Q_t)$, so
$h_t^2\le\frac12\bigl(\frac1{1+Q_t}-\frac1{1+Q_{t+1}}\bigr)$, and the sum telescopes
to at most~$\frac12$. This is~(ii).

\emph{Success.} It remains to show that if $|x_t|<1$, $C_n\ge\delta>0$ for all $n$,
and $\sup_nC_n=\infty$, then $D_n=\prod_{t<n}(1+h_t)$ is unbounded. Since
$\log(1+x)\le x-x^2/4$ on $(-1,1)$, the partial sums $S_n=\sum_{t<n}x_t$ satisfy
$S_n\ge\log C_n+Q_n/4\ge\log\delta+Q_n/4$. Since $\log(1+h)\ge h-h^2$ for
$|h|\le\frac12$ and $\sum h_t^2\le\frac12$, we have
$\log D_n\ge\sum_{t<n}h_t-\frac12$. With $\phi_t=1/(2(1+Q_t))$, which is positive and
nonincreasing, Abel summation gives
\[
\sum_{t<n}h_t=S_n\phi_{n-1}+\sum_{0<t<n}S_t(\phi_{t-1}-\phi_t)
\ge S_n\phi_{n-1}+\tfrac12\log\delta+\tfrac14\sum_{0<t<n}Q_t(\phi_{t-1}-\phi_t).
\]
If $(Q_t)$ is bounded, then $\phi_{n-1}$ is bounded below by a positive constant and
$S_n\ge\log C_n$ is unbounded, so $D_n$ is unbounded. Otherwise $Q_t\to\infty$ and
$S_n\phi_{n-1}\ge\frac12\log\delta$, while for $Q_t\ge1$
\[
Q_t(\phi_{t-1}-\phi_t)=\frac{Q_t\,(Q_t-Q_{t-1})}{2(1+Q_{t-1})(1+Q_t)}\ge
\frac14\cdot\frac{Q_t-Q_{t-1}}{1+Q_{t-1}}\ge\frac14\log\frac{1+Q_t}{1+Q_{t-1}},
\]
and the sum of the right-hand sides diverges; so $D_n\to\infty$. Applied to the path
of an $X$ on which $s$ succeeds, this gives~(iii).
\end{proof}

\subsection{Pools}

For scan rules $(\pi_i)$, measurable classes $(H_i)$, numbers $\ell,z,N\in\N$,
$\eta>0$ and $\tau\in\Q$, a list $G$ of positions is a \emph{good pool} (of size $N$,
for $(\pi_i)_{i<\ell}$, $(H_i)_{i<\ell}$, $z$, $\eta$ and $\tau$) if it consists of
$N$ distinct positions $\ge z$ and, for every $i<\ell$,
\begin{align*}
&\lambda_r\{Z\in H_i:\pi_i\text{ misses some position of }G\text{ on }Z\}<\eta,\\
&\lambda_r\{Z\notin H_i:\pi_i\text{ misses fewer than }\tau N\text{ positions of }G\text{ on }Z\}<\eta.
\end{align*}
A \emph{pool program} for $(\pi_i)_{i<\ell}$, $(H_i)_{i<\ell}$, $z$, $\eta$ and
$\tau$ is a program that, on every sufficiently large input $N$, halts and outputs a
good pool of size $N$ for these data.

\begin{lemma}[Pool lemma~{\cite[Lemma~3]{LiuMeng2026}}]\label{lem:lmpools}
For every sequence $(\pi_i)$ of scan rules over $[r]$ there are measurable classes
$(H_i)$ such that for all $\ell$, $\eta>0$ and $z$ there are a rational
$\tau\in(0,\frac14)$ and a pool program for $(\pi_i)_{i<\ell}$, $(H_i)_{i<\ell}$,
$z$, $\eta$ and $\tau$.
\end{lemma}

This is the pool lemma of Liu and Meng in the form formalized in~\cite{klr}, ported
to the alphabet~$[r]$. The pools are selected along positions on which the weighted
query probability
$\Phi(k)=\sum_i2^{-i-1}\lambda_r\{Z:\pi_i\text{ reads }k\text{ on }Z\}$ tends to
$\limsup_k\Phi(k)$, and $H_i$ is the set on which the weak limit of the indicators of
the reads by $\pi_i$ along these positions equals~$1$. Section~\ref{sec:winpools}
proves a version for pools spread over several windows in full, and that proof also
shows how the classes $H_i$ arise.

\begin{lemma}[Pools in a computable set]\label{lem:setpools}
Let $A\subseteq\N$ be an infinite computable set, and let $(\pi_i)$ be a sequence of
scan rules over $[r]$. There are measurable classes $(H_i)$ such that for all $\ell$,
$\eta>0$ and $z$ there are a rational $\tau\in(0,\frac14)$ and a pool program for
$(\pi_i)_{i<\ell}$, $(H_i)_{i<\ell}$, $z$, $\eta$ and $\tau$ all of whose outputs are
subsets of~$A$.
\end{lemma}

\begin{proof}
Let $a_0<a_1<\cdots$ enumerate $A$, and let $\pi^\circ(\sigma)=a_{|\sigma|}$. This is
a scan rule that reads exactly the positions of $A$, in increasing order, on
every~$Z$. Apply Lemma~\ref{lem:lmpools} to the family
$(\pi^\circ,\pi^\circ,\pi_0,\pi_1,\dots)$, in which the two copies of $\pi^\circ$
receive the weights $\frac12$ and $\frac14$ and $\pi_i$ receives the weight
$2^{-i-3}$. The weighted query probability then satisfies $\Phi(k)\ge\frac34$ for
$k\in A$ and $\Phi(k)\le\frac14$ for $k\notin A$. Since $A$ is infinite,
$\limsup_k\Phi(k)\ge\frac34$, so every sequence of positions along which $\Phi$ tends
to its limit superior lies in $A$ from some point on. Along such a sequence, the
indicators of the reads of the first copy of $\pi^\circ$ are eventually identically
equal to~$1$, so their weak limit is $1$ and the class $H^\circ$ of the first copy is
the whole space up to a null set. Let $G$ be a good pool for the augmented family
with an error $\eta'<\min(\eta,1)$. If $G$ contained a position outside $A$, the first
copy of $\pi^\circ$ would miss that position on every $Z$, so the set of $Z\in
H^\circ$ on which it misses a position of $G$ would have measure $1>\eta'$, which is
impossible. Hence $G\subseteq A$. After the two auxiliary scan rules are dropped,
$G$ is a good pool for $(\pi_i)_{i<\ell}$ with the corresponding classes $(H_i)$.
So the pool program for the augmented family, run with $\ell+2$ protected scan rules
and the error $\eta'$, is a pool program as required.
\end{proof}

\begin{lemma}[Shifted pools]\label{lem:pools}
Let $a\ge1$ and $\rho+1<M$, let $(\pi_i)$ be $a$-block-respecting scan rules over
$[r]$, and suppose that $\lfloor(k+1)/a\rfloor=\lfloor k/a\rfloor$ for every
$k\equiv\rho\pmod M$. There are measurable classes $(H_i)$ such that for all $\ell$,
$\eta>0$, $z$ and $e\in\{0,1\}$ there are a rational $\tau\in(0,\frac14)$ and a pool
program for $(\pi_i)_{i<\ell}$, $(H_i)_{i<\ell}$, $z$, $\eta$ and $\tau$ all of whose
outputs consist of positions congruent to $\rho+e$ modulo~$M$.
\end{lemma}

\begin{proof}
For $e=0$ this is Lemma~\ref{lem:setpools} with $A=\{k:k\equiv\rho\pmod M\}$. For
$e=1$, note that an $a$-block-respecting scan rule reads aligned blocks of $a$
positions completely and in order. So it reads $k$ on $Z$ if and only if it reads
$k+1$ on $Z$, whenever $\lfloor(k+1)/a\rfloor=\lfloor k/a\rfloor$. Hence, for a good
pool $G$ in the class of $\rho$, the pool $G+1=\{k+1:k\in G\}$ has exactly the same
missed sets for every $\pi_i$ and every~$Z$. It is therefore a good pool with the same
classes and parameters, it lies in the class of $\rho+1$, and a pool program for it
adds $1$ to the outputs of the pool program for the class of~$\rho$.
\end{proof}

\subsection{Description tests}

\begin{lemma}[Projected tests]\label{lem:projected}
Let $\rho<M$, let $(c_j)$ be affine blocks, and let $\mathrm{st}\colon\N\to\N$
satisfy $\mathrm{st}(n)\ge n$ and $S(c_{\mathrm{st}(n)})\subseteq\{k:k\equiv\rho\pmod
M\}$ for every~$n$, where $S(c)$ denotes the support of~$c$. Suppose that for every
$j$ some binary string $\mathtt u_j$ describes $c_j$ and satisfies
$2|\mathtt u_j|+j+1\le\operatorname{rank}c_j$. If $X\in[c_j]$ for every~$j$, then
$\ML_r(\sel_{M,\rho}X)$ fails.
\end{lemma}

\begin{proof}
For a binary string $\mathtt u$ and $n\in\N$ let $P_{\mathtt u,n}$ be empty unless
$\mathtt u$ describes an affine block $c$ with
$\operatorname{rank}c\ge2|\mathtt u|+n+1$ whose event depends only on the positions
congruent to $\rho$ modulo $M$; this is a finite check, since the event depends on
finitely many positions. In that case let $P_{\mathtt u,n}$ be the class of the
sequences $Y$ such that the sequence equal to $Y(i)$ at position $Mi+\rho$ and to $0$
elsewhere lies in~$[c]$. The classes $U_n=\bigcup_{\mathtt u}P_{\mathtt u,n}$ are
uniformly c.e.\ unions of cylinders. Since $[c]$ depends only on the class of $\rho$,
and since selecting that class carries $\lambda_r$ to $\lambda_r$, we get
$\lambda_r(P_{\mathtt u,n})=\lambda_r[c]\le2^{-2|\mathtt u|-n-1}$, and summing over
the $2^L$ strings of each length $L$ gives $\lambda_r(U_n)\le2^{-n}$. For each $n$
let $j=\mathrm{st}(n)$. The event $[c_j]$ depends only on the class of $\rho$,
$\operatorname{rank}c_j\ge2|\mathtt u_j|+n+1$, and the sequence built from
$\sel_{M,\rho}X$ agrees with $X$ on that class, so it lies in $[c_j]$. Hence
$\sel_{M,\rho}X\in U_n$ for every~$n$.
\end{proof}

\subsection{The stage construction}

A \emph{pool supply} for a sequence of scan rules $(\pi_i)$ over $[r]$ consists of
measurable classes $(H_i)$ and properties $\mathcal P_{n,w}$ of finite sets of
positions, for $n\in\N$ and $w\ge1$, each inherited by subsets, such that for all
$n$, $\eta>0$ and $z$ there are a rational $\tau\in(0,\frac14)$, an integer $w\ge1$
and a pool program for $(\pi_i)_{i\le n}$, $(H_i)_{i\le n}$, $z$, $\eta$ and $\tau$
all of whose outputs have property~$\mathcal P_{n,w}$. A \emph{budget} is a family of
functions $\beta_{n,w}\colon\N\to\N$ such that, for all fixed $n$ and $w$,
$\beta_{n,w}(L)\le C(L+1)$ for some constant $C$ and all~$L$.

\begin{theorem}[Stage construction]\label{thm:stage}
Let $(s_i)$ be strategies over $[r]$ with normalizations $(s_i^*)$
(Lemma~\ref{lem:normalize}). Suppose that the scan rules of $(s_i^*)$ have a pool
supply $(H_i)$, $(\mathcal P_{n,w})$, and let $(\beta_{n,w})$ be a budget. Then there
are affine blocks $c_n$ over $\F_{\mathfrak p}$ with pairwise disjoint supports, and
integers $w_n\ge1$, with the following properties.
\begin{enumerate}[(a),nosep]
\item The support of $c_n$ has property $\mathcal P_{n,w_n}$.
\item Some binary string $\mathtt u_n$ describes $c_n$ and satisfies
$\beta_{n,w_n}(|\mathtt u_n|)+1\le\operatorname{rank}c_n$.
\item For the block law $\mu$ of $(c_n)$, $\mu$-almost every $X$ lies in every
$[c_n]$, and no strategy $s_i$ succeeds on $\mu$-almost every~$X$.
\end{enumerate}
\end{theorem}

This is the construction of~\cite[Sections~4--6]{LiuMeng2026}, in the form with a
restriction of the positions at each stage formalized in~\cite{klr}, with the six
changes listed at the beginning of this section. We recall its structure and then
explain why the pool supply and the budget can be as general as stated.

At stage $n$ the protected strategies are $s_0^*,\dots,s_n^*$, and all earlier
supports lie below a cutoff $z_n$. The tolerance $\eta_n$ of stage $n$ is determined
by the earlier stages. The pool supply gives $\tau_n$, $w_n$ and a pool program for
these data. For a trial rank $k$, the pool program supplies a pool of size $k^8$
beyond the cutoff, and a finite search supplies a list of $k^{24}$ candidate pairs,
each consisting of a support of size $k^2$ inside the pool and a matrix of full rank
$k$ over $\F_{\mathfrak p}$ on it, such that every position of the pool lies in few
supports and such that, for every set of at least a $\tau_n$-fraction of the pool,
few candidates lose full rank on its intersection with their
support~\cite[Lemma~4]{LiuMeng2026}. One candidate is chosen so that, simultaneously
for all protected strategies, the expected total wager on its support under the
current stage law is small, by Lemma~\ref{lem:normalize}(i)--(ii) and item~(4) above,
since the pool is read fairly under that law; and so that rank drops in the low
classes $H_i^c$ are unlikely under all earlier stage laws. A horizon, encoded by
bounded advice, and a syndrome that minimizes a finite rational objective complete
the block; under the current stage law every syndrome has probability
$\mathfrak p^{-k}$, so the minimum is at most the average. The stage
estimates~\cite[(6)--(9)]{LiuMeng2026} hold at each stage, they transfer to the block
law by~\cite[(10)]{LiuMeng2026}, and they give the almost sure summability of the
scaled wagers of each $s_i^*$ at forced reads~\cite[(11)]{LiuMeng2026} by the
Borel--Cantelli lemma.

\begin{proof}[Proof of Theorem~\ref{thm:stage}]
The pools enter the construction only through their size, the two inequalities that
define a good pool, and the requirement that the support of the block be a subset of
the pool. A support chosen inside a pool with property $\mathcal P_{n,w_n}$ therefore
has property $\mathcal P_{n,w_n}$, because the property is inherited by subsets,
and nothing else changes; this gives~(a). The budget enters only through the choice
of the trial rank $k$ at stage $n$. All stage estimates hold for every sufficiently
large trial rank, because the pool program, the candidate list, the horizon and the
syndrome are produced for every large~$k$. The block of stage $n$ is described by one
fixed program that receives $k$, the index of the chosen candidate among at most
$k^{24}$ candidates, and advice from a finite set that is fixed before $k$ is chosen.
So the length of its description is at most $C_n+C'\log_2k$ for constants $C_n$ and
$C'$ that do not depend on $k$. Since $w_n$ is fixed before $k$ is chosen and
$\beta_{n,w_n}(L)\le C(L+1)$, we have $\beta_{n,w_n}(C_n+C'\log_2k)+1\le k$ for all
large $k$, and we choose the trial rank of stage $n$ among these~$k$; this
gives~(b). For~(c), the block law gives probability $1$ to each $[c_n]$. For each
$i$, Lemma~\ref{lem:fairforced} shows that $s_i^*$ satisfies the hypotheses of
Lemma~\ref{lem:capital} under $\mu$, with the fair reads as $\mathrm{fair}$, its
capital as $N$ and its fractions as $f$; the summability of the scaled wagers at
forced reads is the hypothesis of that lemma, because $\sum_e|f|=r\,\mathrm{w}$. So
$\mu$-almost surely the capital of $s_i^*$ is bounded, $s_i^*$ does not succeed, and
by Lemma~\ref{lem:normalize}(iii) neither does~$s_i$. There are countably many~$i$.
\end{proof}

\subsection{Three instances}

\begin{theorem}[Construction for residue classes]\label{thm:construction}
Let $r\ge2$, $a\ge1$ and $\rho+1<M$, and suppose that
$\lfloor(k+1)/a\rfloor=\lfloor k/a\rfloor$ for every $k\equiv\rho\pmod M$. Then there
is $X\in\seqs r$ with $\BR_a(X)$ such that neither $\ML_r(\sel_{M,\rho}X)$ nor
$\ML_r(\sel_{M,\rho+1}X)$ holds.
\end{theorem}

\begin{proof}
Let $(s_i)$ enumerate the strategies over $[r]$ with $a$-block-respecting scan
rules, with repetitions; there are countably many, and their normalizations have the
same scan rules. Lemma~\ref{lem:pools} gives a pool supply with the property
$\mathcal P_{n,w}$ of being contained in the class of $\rho+(n\bmod2)$ modulo $M$
(with $w=1$). Apply Theorem~\ref{thm:stage} with the budget
$\beta_{n,w}(L)=2L+n$, and let $(c_n)$ and $\mu$ be the resulting blocks and their
block law. By Theorem~\ref{thm:stage}(c), $\mu$-almost every $X$ satisfies
$\BR_a(X)$ and lies in every $[c_n]$; fix such an~$X$. Lemma~\ref{lem:projected}
with $\mathrm{st}(n)=2n$, and with $\mathrm{st}(n)=2n+1$ and $\rho+1$ in place
of~$\rho$, shows that neither $\sel_{M,\rho}X$ nor $\sel_{M,\rho+1}X$ is ML random.
\end{proof}

\begin{theorem}[KL randomness without ML randomness over $r$ letters]\label{thm:klnotml}
For every $r\ge2$ there is $X\in\seqs r$ such that $\KL_r(X)$ holds and $\ML_r(X)$
fails.
\end{theorem}

\begin{proof}
Run the stage construction against all strategies over $[r]$, with the pools of
Lemma~\ref{lem:lmpools}, the trivial properties $\mathcal P_{n,w}$, and the budget
$\beta_{n,w}(L)=2L+n$. As in the previous proof, $\mu$-almost every $X$ satisfies
$\KL_r(X)$ and lies in every $[c_n]$, and Lemma~\ref{lem:projected} with $M=1$,
$\rho=0$ and $\mathrm{st}(n)=n$ shows that $\ML_r(X)$ fails.
\end{proof}

\begin{theorem}[Confined Liu--Meng measures]\label{thm:lmset}
Let $r\ge2$, let $\mathfrak p$ be a prime dividing $r$, let $A\subseteq\N$ be an
infinite computable set, and let $K\ge1$. There are affine blocks $c_n$ over
$\F_{\mathfrak p}$ with pairwise disjoint supports contained in $A$ such that, for
every $n$, some binary string $\mathtt u_n$ describes $c_n$ and satisfies
$K|\mathtt u_n|+n+1\le\operatorname{rank}c_n$, and such that $\mu$-almost every $X$
satisfies $\KL_r(X)$ for the block law $\mu$ of $(c_n)$.
\end{theorem}

\begin{proof}
Let $(s_i)$ enumerate all strategies over $[r]$, with repetitions.
Lemma~\ref{lem:setpools}, applied to the scan rules of their normalizations and to
$A$, gives a pool supply with the property $\mathcal P_{n,w}$ of being a subset of
$A$. Apply Theorem~\ref{thm:stage} with the budget $\beta_{n,w}(L)=KL+n$.
\end{proof}

%======================================================================
\section{Dependent bases}\label{sec:dep}

We first prove the dependent case for sequences and then pass to reals.

\begin{theorem}[Dependent bases for sequences]\label{thm:main}
Let $r\ge2$ and $a,c\ge1$. The following are equivalent.
\begin{enumerate}[(i),nosep]
\item For every $X\in\seqs r$, if $V_aX$ is KL random, then $V_cX$ is KL random.
\item $a$ divides $c$.
\end{enumerate}
\end{theorem}

\begin{lemma}[Coordinates]\label{lem:coord}
Let $a,c\ge1$ with $a\nmid c$. Then $\lfloor(k+1)/a\rfloor=\lfloor k/a\rfloor$ for
every $k\equiv c-1\pmod{2ac}$.
\end{lemma}

\begin{proof}
Write $k=2act+c-1$. Then $\lfloor k/a\rfloor=2ct+\lfloor(c-1)/a\rfloor$ and
$\lfloor(k+1)/a\rfloor=2ct+\lfloor c/a\rfloor$, and
$\lfloor(c-1)/a\rfloor=\lfloor c/a\rfloor$ because $a\nmid c$.
\end{proof}

\begin{theorem}\label{thm:separation}
Let $r\ge2$ and $a,c\ge1$ with $a\nmid c$. There is $X\in\seqs r$ such that
$\KL_{r^a}(V_aX)$ holds and $\KL_{r^c}(V_cX)$ fails.
\end{theorem}

\begin{proof}
Since $a\nmid c$, we have $a\ge2$. Put $M=2ac$ and $\rho=c-1$, so that $\rho+1=c<M$,
and take $X$ from Theorem~\ref{thm:construction}, whose hypothesis is
Lemma~\ref{lem:coord}. By Theorem~\ref{thm:bridge}, $\KL_{r^a}(V_aX)$ holds.
Moreover
\begin{align*}
\sel_{M,c-1}X(t)&=X(2act+c-1)=\Ev_cX(act+c-1),\\
\sel_{M,c}X(t)&=X(2act+c)=\Od_cX(act),
\end{align*}
so Lemma~\ref{lem:selection}, with $e(t)=act+c-1$ and with $e(t)=act$, shows that
neither $\Ev_cX$ nor $\Od_cX$ is ML random. By Theorem~\ref{thm:blocksplit},
$\BR_c(X)$ fails, and by Theorem~\ref{thm:bridge}, $\KL_{r^c}(V_cX)$ fails.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $a\mid c$, then (i) holds by Proposition~\ref{prop:dvd}. If $a\nmid c$, then (i)
fails by Theorem~\ref{thm:separation}.
\end{proof}

For $(r,a,c)=(3,2,3)$ the relevant positions are $k\equiv2\pmod{12}$: digits $2$
and~$3$ of $X$ form one base-$9$ digit but lie in different base-$27$ digits. For
$(r,a,c)=(3,3,2)$ they are $k\equiv1\pmod{12}$: digits $1$ and~$2$ lie in one
base-$27$ digit but in different base-$9$ digits. For $r=2$ these are the adjacent
bits of~\cite[Remark~11.8]{KjosHanssen2026}. The modulus $2ac$, rather than
$\operatorname{lcm}(a,c)$, places the two residue classes in an even and in an odd
block of $c$ digits, so that the even/odd case of the splitting theorem suffices.

\begin{corollary}\label{cor:milestones}
There are $X,X'\in\seqs3$ such that $\KL_9(V_2X)$ holds and $\KL_{27}(V_3X)$ fails,
and such that $\KL_{27}(V_3X')$ holds and $\KL_9(V_2X')$ fails.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:separation} with $(r,a,c)=(3,2,3)$ and with
$(r,a,c)=(3,3,2)$.
\end{proof}

\begin{theorem}\label{thm:combined}
Let $r\ge2$ and $a,c\ge1$. Then $a\mid c$ if and only if, for every $X\in\seqs r$,
$\PKL_{r^a}(V_aX)$ implies $\PKL_{r^c}(V_cX)$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:partial}, $\PKL_{r^a}=\KL_{r^a}$ and $\PKL_{r^c}=\KL_{r^c}$, and
Theorem~\ref{thm:main} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dep-reals}]
If $a\mid c$, then $r^c=(r^a)^{c/a}$. By Proposition~\ref{prop:reals}(a), applied in
base $r^a$, and by Proposition~\ref{prop:dvd}, applied to $e_{r^a}(x)$ over the
alphabet $[r^a]$, every real that is KL random in base $r^a$ is KL random in
base~$r^c$. If $a\nmid c$, Theorem~\ref{thm:separation} gives $X\in\seqs r$ such
that $\KL_{r^a}(V_aX)$ holds and $\KL_{r^c}(V_cX)$ fails. If $X$ ended in an infinite
run of the digit $r-1$, it would be computable, and $V_aX$ would not be KL random by
Proposition~\ref{prop:sanity}(a). So $X=e_r(x)$ for some $x\in[0,1)$, and by
Proposition~\ref{prop:reals}(a), $x\in\KL_{r^a}\setminus\KL_{r^c}$.
\end{proof}

The formal proof of the second half takes a shorter route through the following
corollary. By the formal version of Theorem~\ref{thm:main} for reals, no base $s$
satisfies $\KL_{r^a}\subseteq\KL_s\subseteq\KL_{r^c}$ when $a\nmid c$, and the choice
$s=r^c$ gives the claim.

\begin{corollary}[No intermediate base]\label{cor:free}
Let $r\ge2$ and $a,c\ge1$ with $a\nmid c$. No base $s\ge2$ satisfies both
$\KL_{r^a}\subseteq\KL_s$ and $\KL_s\subseteq\KL_{r^c}$. In particular, for every
base~$s$, $\KL_4\not\subseteq\KL_s$ or $\KL_s\not\subseteq\KL_2$.
\end{corollary}

\begin{proof}
Otherwise $\KL_{r^a}\subseteq\KL_{r^c}$, which contradicts
Theorem~\ref{thm:dep-reals}. For $(r,a,c)=(2,2,1)$ this
is~\cite[Corollary~1.3]{KjosHanssen2026}.
\end{proof}

With $s=3$, Corollary~\ref{cor:free} already shows that base~$4$ does not imply
base~$3$ or base~$3$ does not imply base~$2$, so KL randomness is not invariant
between all pairs of multiplicatively independent bases. The following sections show
that it is invariant between no such pair.

%======================================================================
\section{The blind-spot strategy}\label{sec:blind}

Throughout this section and the next two, $b,q\ge2$ are bases, $\mathfrak p$ is a
prime dividing~$b$, and affine blocks, descriptions and block laws are those of
Section~\ref{sec:lm}, taken over the alphabet $[b]$. The separating reals are drawn
from block laws given by Theorem~\ref{thm:lmset}, with the blocks confined to a sparse
computable set of base-$b$ positions. We first isolate three arithmetic properties of
that set and of the blind spots (Definition~\ref{def:tower}), then define the
strategy, and then prove that these properties suffice
(Theorem~\ref{thm:attack}). Section~\ref{sec:radical} supplies such sets whenever
some prime factor of $q$ does not divide~$b$.

\subsection{Towers}

\begin{definition}\label{def:tower}
Let $M\ge1$. A \emph{tower} for $(b,q)$ with carry constant $M$ is a pair of
computable, strictly increasing sequences $(\beta_i)_{i\in\N}$ and
$(a_m)_{m\in\N}$ of natural numbers with the following properties, where
$N_i=q^{\beta_i+1}$.
\begin{enumerate}[(T1),nosep]
\item $2a_m+7<a_{m+1}$ for every $m$.
\item $4M\le b^{a_m+7}$ for every $m$.
\item For all $i\le m$ and all $e\in\{j,N_i-j:0<j<q\}$, the residue
$F=b^{a_m+1}e\bmod N_i$ satisfies $N_i\le2MF$ and $2MF+N_i\le2MN_i$.
\end{enumerate}
\end{definition}

The positions $\beta_i$ are base-$q$ positions (the \emph{blind spots}), and the
positions $a_m$ are base-$b$ positions (the positions that carry the blocks).
For a base-$b$ position $s$ let $G_s=\{s+1,\dots,2s+7\}$ be its \emph{gap}, of
length $g_s=s+7$. By (T1), for $m\ne m'$ the gaps $G_{a_m}$ and $G_{a_{m'}}$ are
disjoint and no gap contains a point~$a_{m''}$. Condition (T3) says that the
\emph{carry fraction} $F/N_i$ lies in $[\frac1{2M},1-\frac1{2M}]$. Since
$(a_m)$ is strictly increasing, $a_m\ge m$.

\subsection{The strategy}

Fix a tower and put $\chi=1-\frac1{4M}$ and $K=8M$. For a binary string
$\mathtt u$ and an index $i$, the affine block $c$ described by $\mathtt u$ is
\emph{eligible for} $i$ if every position of its active support is a position $a_m$
with $m\ge i$ and $\operatorname{rank}c\ge K|\mathtt u|+i+10$. Eligibility is
decidable from $c$, $|\mathtt u|$ and~$i$.

The strategy $\Sigma$ over $[q]$ maintains a state consisting of a step
counter~$t$, a \emph{frontier}~$f$, an \emph{index}~$i$, the digits read so far
indexed by their positions, and the numbers $n_+$ and $n_-$ of won and lost bets.
Initially all of these numbers are $0$. The current \emph{blind spot} is
$\beta_i$, and the positions read so far are always exactly the positions in
$[0,f)\setminus\{\beta_i\}$. Write $Y\in\seqs q$ for the sequence on which $\Sigma$
runs. For $h\in[q]$, the \emph{hypothesis} $h$ is the half-open interval $I_h$ of
length $q^{-f}$ that consists of the reals in $[0,1)$ whose base-$q$ expansion agrees
with the digits read at the positions in $[0,f)\setminus\{\beta_i\}$ and has the
digit $h$ at~$\beta_i$. A block $c$ is \emph{decided} if for every $h\in[q]$ the
interval $I_h$ lies inside a single base-$b$ cylinder interval of length
$b^{-\mathrm{width}(c)}$. In that case all reals in $I_h$ have the same base-$b$
digits at the positions of the support of~$c$, and we say that \emph{$h$ satisfies
$c$} if these digits form a sequence in~$[c]$, that is, if they satisfy the system
of~$c$. At step $t$ the strategy does the following.
\begin{enumerate}[(S1),nosep]
\item If $\beta_i<f$, it runs the interpreter for $t$ steps on each of the first $t$
binary strings and considers, in order, the blocks they describe. Let $c$ be the
first of these blocks that is eligible for $i$, for the length of the string that
describes it, that is decided, and that is satisfied by exactly one hypothesis $h$.
If there is such a block, $\Sigma$ reads position $\beta_i$ and bets on~$h$: if the
digit read is $h$, the capital is multiplied by $\frac{q+1}2$ and $n_+$ increases by
one; otherwise the capital is multiplied by $\frac12$ and $n_-$ increases by one. The
index becomes $f$, and the frontier is unchanged. Since $(\beta_k)$ is strictly
increasing, $\beta_f\ge f$, so the new blind spot has not been read.
\item Otherwise $\Sigma$ reads position $f$ if $f\ne\beta_i$, and position $f+1$ if
$f=\beta_i$, at zero stake, and it advances the frontier past the position read.
\end{enumerate}
In both cases $t$ increases by one.

\begin{lemma}\label{lem:strategy}
$\Sigma$ is a strategy over $[q]$ in the sense of
Definition~\ref{def:strategy}, with rational capital
$\bigl(\frac{q+1}2\bigr)^{n_+}2^{-n_-}$.
\end{lemma}

\begin{proof}
The state after a history $\sigma$ is computed from $\sigma$ by a primitive
recursive iteration, because every step runs programs only for a bounded number
of steps; so the next position and the capital are computable functions of the
history. The position read in (S2) is the frontier or the position after it,
which has not been read, and the position read in (S1) is the blind spot, which
has not been read; afterwards the new blind spot $\beta_f$ lies at or above the
frontier, so it has not been read either. Hence no position is read twice on any
history. Before a bet on $h$ the capital after the next digit is
$\frac{q+1}2C$ for the digit $h$ and $\frac12C$ for each of the other $q-1$
digits, whose sum is $qC$; before a zero-stake read it is $C$ for every digit.
So the capital process is fair, nonnegative, and starts at~$1$.
\end{proof}

\subsection{Hypotheses, carries and the rank bound}

Let $x\in[0,1)$, $X=e_b(x)$ and $Y=e_q(x)$, and suppose that $X$ does not end in
$b-1$ and $Y$ does not end in $q-1$.

\begin{lemma}[Hypotheses are shifts]\label{lem:shift}
Let $h\in[q]$ with $h\ne Y(\beta_i)$, and let $x_h$ be the real whose base-$q$
expansion is $Y$ with digit $\beta_i$ replaced by~$h$. Then
$x_h=\frc{x+e/N_i}$ for $e=h-Y(\beta_i)$ if $h>Y(\beta_i)$ and
$e=N_i-(Y(\beta_i)-h)$ if $h<Y(\beta_i)$. In both cases
$e\in\{j,N_i-j:0<j<q\}$.
\end{lemma}

\begin{proof}
Changing digit $\beta_i$ from $Y(\beta_i)$ to $h$ changes the real by
$(h-Y(\beta_i))q^{-(\beta_i+1)}$, and the result lies in $[0,1)$. If
$h<Y(\beta_i)$, adding $N_i/N_i=1$ does not change the fractional part.
\end{proof}

\begin{lemma}[Carries]\label{lem:carry}
Let $\delta\in[0,1)$ and $z=\frc{x+\delta}$, and let $s\in\N$. Then
\[
e_b(z)(s)\equiv X(s)+\lfloor b^{s+1}\delta\rfloor+\kappa_s\pmod b,
\qquad
\kappa_s=\begin{cases}1&\text{if }\frc{b^{s+1}x}+\frc{b^{s+1}\delta}\ge1,\\
0&\text{otherwise.}\end{cases}
\]
\end{lemma}

\begin{proof}
$\lfloor b^{s+1}(x+\delta)\rfloor=\lfloor b^{s+1}x\rfloor+\lfloor
b^{s+1}\delta\rfloor+\kappa_s$. Subtracting the integer $\lfloor x+\delta\rfloor$
from $x+\delta$ changes $\lfloor b^{s+1}(x+\delta)\rfloor$ by a multiple of
$b^{s+1}$. Reduce modulo~$b$, using $e_b(x)(s)=\lfloor b^{s+1}x\rfloor\bmod b$.
\end{proof}

For a position $s$, a gap length $g$ and a shift $\delta=e/N$ with $0\le e<N$,
put $F=b^{s+1}e\bmod N$, let $U_s=\sum_{k=1}^{g}X(s+k)b^{-k}$ be the value of the
$g$ digits after $s$, and define the \emph{coupled carry}
\[
\kappa'_s=\begin{cases}1&\text{if }U_s+F/N\ge1,\\0&\text{otherwise.}\end{cases}
\]
Since $\frc{b^{s+1}\delta}=F/N$, we have $\frc{b^{s+1}x}=U_s+b^{-g}R$ with
$R\in[0,1)$, and $\kappa_s\ne\kappa'_s$ implies $1-F/N-b^{-g}\le U_s<1-F/N$. We
call this event $\mathrm{Bad}(s,g,e,N)$.

\begin{lemma}[Coupled carries]\label{lem:coupled}
Let $\mu$ be a block law and let $s$ be a position such that the positions
$s+1,\dots,s+g$ are free. Then $\mu(\mathrm{Bad}(s,g,e,N))\le b^{-g}$. If
moreover $F/N\in[\frac1{2M},1-\frac1{2M}]$ and $4M\le b^g$, then
$\mu(\kappa'_s=v)\le\chi$ for $v\in\{0,1\}$, also conditionally on any event
that depends only on positions outside $\{s+1,\dots,s+g\}$.
\end{lemma}

\begin{proof}
The digits $X(s+1),\dots,X(s+g)$ are uniform and independent of all other
digits, so $U_s$ is uniform on the grid $\{kb^{-g}:k<b^g\}$ and independent of
every event that depends only on other positions. An interval of length $b^{-g}$
that is closed on the left and open on the right contains exactly one grid point
when its endpoints are grid-aligned and at most one in general, so
$\mu(\mathrm{Bad})\le b^{-g}$. Next, $\kappa'_s=1$ if and only if $U_s\ge1-F/N$,
which has probability at most $F/N+b^{-g}\le1-\frac1{2M}+\frac1{4M}=\chi$;
and $\kappa'_s=0$ if and only if $U_s<1-F/N$, which has probability at most
$1-F/N+b^{-g}\le\chi$.
\end{proof}

\begin{lemma}[Rank bound]\label{lem:rank}
Let $v_s\in\F_{\mathfrak p}^k$, for $s$ in a finite set $T$, be linearly
independent vectors. Let $(\kappa_s)_{s\in T}$ be independent random variables
with values in $\{0,1\}$ such that $\Pr(\kappa_s=v)\le\chi$ for every $s\in T$ and
$v\in\{0,1\}$, and let $w$ be a random vector in $\F_{\mathfrak p}^k$ that is
independent of $(\kappa_s)_{s\in T}$. Then for every $u\in\F_{\mathfrak p}^k$,
\[
\Pr\Bigl(w+\sum_{s\in T}\kappa_s v_s=u\Bigr)\le\chi^{|T|}.
\]
\end{lemma}

\begin{proof}
Condition on the value of $w$; by independence, the conditional law of
$(\kappa_s)_{s\in T}$ is unchanged. The map
$\F_{\mathfrak p}^T\to\F_{\mathfrak p}^k$, $(z_s)\mapsto\sum_sz_sv_s$, is injective
because the vectors $v_s$ are linearly independent. Its restriction to
$\{0,1\}^T$ (with $0,1$ read in $\F_{\mathfrak p}$) is therefore injective, so at
most one value $\epsilon\in\{0,1\}^T$ satisfies
$\sum_s\epsilon_sv_s=u-w$. By independence, that value has probability
$\prod_{s\in T}\Pr(\kappa_s=\epsilon_s)\le\chi^{|T|}$. Integrating over $w$ gives
the claim.
\end{proof}

\subsection{The attack theorem}

\begin{theorem}[Attack theorem]\label{thm:attack}
If $(b,q)$ has a tower with carry constant $M$, then some $x\in[0,1)$ satisfies
$\KL_b(x)$ and not $\KL_q(x)$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:lmset} with $r=b$, the prime $\mathfrak p$, the set
$A=\{a_m:m\in\N\}$ and $K=8M$, and let $\mu$ be the block law of the resulting
blocks~$(c_n)$, with descriptions $\mathtt u_n$. Every position in a gap $G_{a_m}$ is free, by (T1). Let
$\Omega_0$ be the set of $X$ such that $\KL_b(X)$ and $X\in [c_n]$ for every
$n$; then $\mu(\Omega_0)=1$. For $X\in\Omega_0$, $X$ is not computable, so $X$
does not end in $b-1$, and $X=e_b(x)$ for $x=\sum_nX(n)b^{-(n+1)}$; moreover $x$
is irrational, so $Y=e_q(x)$ does not end in $q-1$ and every real of the form
$\frc{x+e/N}$ with $N$ a power of $q$ is irrational and in particular not a
$b$-adic rational. We run $\Sigma$ on~$Y$.

\emph{Step 1: coupled events.} Let $c=(S,\mathsf A,y)$ be an affine block, let
$i$ be an index, and let $e$ be a shift numerator. For $s\in S^+(c)$ let
$\kappa'_s$ be the coupled carry for the position $s$, the gap length
$g_s=s+7$ and the shift $e/N_i$. Let $C(c,i,e)$ be the event that
\[
\mathsf A\,\bigl(\mathrm{res}\bigl(X(s)+\lfloor b^{s+1}e/N_i\rfloor+\kappa'_s\bigr)\bigr)_{s\in S^+(c)}=y,
\]
where the columns indexed by $S\setminus S^+(c)$ are omitted because they are
zero. Suppose that every position of $S^+(c)$ is a point $a_m$ with $m\ge i$, and
that $e\in\{j,N_i-j:0<j<q\}$. We claim that
\[
\mu(C(c,i,e))\le\chi^{\operatorname{rank}c}.
\]
Choose $T\subseteq S^+(c)$ with $|T|=\operatorname{rank}c$ such that the columns
$\mathsf A_s$, $s\in T$, are linearly independent; this is possible because the
columns indexed by $S^+(c)$ span $\F_{\mathfrak p}^{\operatorname{rank}c}$. Since
$\mathfrak p$ divides $b$, the residue modulo $\mathfrak p$ of
$X(s)+\lfloor b^{s+1}e/N_i\rfloor+\kappa'_s$ is
$\mathrm{res}\bigl(X(s)+\lfloor b^{s+1}e/N_i\rfloor\bigr)+\kappa'_s$. Hence the left-hand side
of the equation is $w+\sum_{s\in T}\kappa'_s\mathsf A_s$, where
\[
w=\sum_{s\in S^+(c)}\mathrm{res}\bigl(X(s)+\lfloor b^{s+1}e/N_i\rfloor\bigr)\,\mathsf A_s
+\sum_{s\in S^+(c)\setminus T}\kappa'_s\mathsf A_s .
\]
Each $\kappa'_s$ is a function of the digits in the gap $G_s$. For $s\in T$ these
gaps are pairwise disjoint, they are disjoint from the gaps of the other points
of $A$, and they contain no point of $A$, by (T1). So $w$ is a function of
digits outside $\bigcup_{s\in T}G_s$, the variables $\kappa'_s$, $s\in T$, are
functions of digits in disjoint sets of free positions, and under $\mu$ these
families of digits are independent. By (T3) with $m\ge i$, and by (T2),
Lemma~\ref{lem:coupled} shows that each $\kappa'_s$, $s\in T$, takes each value
with probability at most $\chi$. Lemma~\ref{lem:rank} gives the claim.

\emph{Step 2: wrong hypotheses are coupled events.} Let $c$ be a block whose
active support consists of points $a_m$ with $m\ge i$, suppose that $c$ is
decided, and suppose that a hypothesis $h\ne Y(\beta_i)$ satisfies $c$. Let $x_h$
and $e$ be as in Lemma~\ref{lem:shift}. Since $x_h\in I_h$ and $c$ is decided,
the digits of $e_b(x_h)$ at the positions of $S^+(c)$ are the common digits of
the reals in $I_h$, so $e_b(x_h)\in [c]$. By Lemma~\ref{lem:carry}, with
$\delta=e/N_i$, we have
$e_b(x_h)(s)\equiv X(s)+\lfloor b^{s+1}e/N_i\rfloor+\kappa_s\pmod b$ for every
$s$. If $X\notin\mathrm{Bad}(s,s+7,e,N_i)$ for every $s\in S^+(c)$, then
$\kappa_s=\kappa'_s$ for every $s\in S^+(c)$, and $X\in C(c,i,e)$. Hence $X$ lies
in $C(c,i,e)$ or in $\bigcup_{m\ge i}\mathrm{Bad}(a_m,a_m+7,e,N_i)$.

\emph{Step 3: finitely many wrong bets.} Say that $i$ is \emph{misleading} for
$X$ if, at some time at which the index of $\Sigma$ on $Y$ equals $i$, $\Sigma$
bets on a wrong hypothesis. Then some binary string $\mathtt u$ describes a block $c$ that
is eligible for $i$ and is satisfied by a wrong hypothesis. Summing over the at
most $2(q-1)$ shift numerators, over the $2^{L}$ strings of each length $L$, and
using Steps~1 and~2 and Lemma~\ref{lem:coupled},
\[
\mu(i\text{ misleading})\le2(q-1)\Bigl(\sum_{L\ge0}2^{L}\chi^{KL+i+10}
+\sum_{m\ge i}b^{-(a_m+7)}\Bigr)
\le2(q-1)\Bigl(\frac{\chi^{i+10}}{1-2\chi^{K}}+2\cdot2^{-(i+7)}\Bigr),
\]
where we used $a_m\ge m$ and $b\ge2$. Here $2\chi^K<1$, because
$\chi^{8M}=(1-\frac1{4M})^{8M}\le e^{-2}<\frac12$. The right-hand side is
summable in $i$, so by the Borel--Cantelli lemma, for $\mu$-almost every $X$ only
finitely many indices are misleading. Each index is current during at most one
epoch of $\Sigma$, and each epoch ends with at most one bet, so almost surely
$\Sigma$ makes only finitely many wrong bets.

\emph{Step 4: every epoch ends.} Fix $i$, and let $D_i$ be the event that
$X\in\Omega_0$ and that at some time the index of $\Sigma$ on $Y$ equals $i$ and
then never changes. We show $\mu(D_i)=0$. On $D_i$, from that time on, step (S2)
is always taken, so the frontier tends to infinity and $t$ tends to infinity.
Only finitely many blocks $c_n$ have a support point $a_m$ with $m<i$, because
the supports are disjoint and contained in~$A$. Let $S_n$ denote the support of $c_n$, and let $n\ge i+9$ be such that the
support of $c_n$ consists of points $a_m$ with $m\ge i$. Then $c_n$ is eligible
for $i$, because $K|\mathtt u_n|+n+1\le\operatorname{rank}c_n$. The computation of
the interpreter on $\mathtt u_n$ halts, so
$c_n$ is considered at every sufficiently large~$t$. The block $c_n$ is decided
once the frontier is large enough: each interval $I_h$ contains the real $x_h$
of Lemma~\ref{lem:shift} (or $x$ itself, for $h=Y(\beta_i)$), has length
$q^{-f}\to0$, and $x_h$ is not a $b$-adic rational, so $x_h$ lies in the
interior of a base-$b$ cylinder interval of length $b^{-\mathrm{width}(c_n)}$,
which then contains $I_h$ for all large~$f$. The true hypothesis
$Y(\beta_i)$ satisfies $c_n$, because $X\in [c_n]$. So if no wrong hypothesis
satisfies $c_n$, then $c_n$, or an earlier block in the search order, ends the
epoch. Hence
\[
D_i\subseteq\bigcap_{n\ge n_i}\ \bigcup_{e}\Bigl(C(c_n,i,e)\cup
\bigcup_{s\in S_n}\mathrm{Bad}(s,s+7,e,N_i)\Bigr)
\]
for a suitable $n_i$, and for each $n$ the right-hand event has probability at
most $2(q-1)\bigl(\chi^{\operatorname{rank}c_n}+\sum_{s\in S_n}b^{-(s+7)}\bigr)$,
which tends to $0$ as $n\to\infty$ because $\operatorname{rank}c_n\ge n$ and
$\min S_n\to\infty$. So $\mu(D_i)=0$.

\emph{Step 5: conclusion.} For $\mu$-almost every $X$, every epoch ends and only
finitely many bets are wrong. Since an epoch with index $i$ ends with a bet and
the next index is larger, there are infinitely many bets, and all but finitely
many of them are right. After the last wrong bet, $n_-$ is constant and $n_+$
tends to infinity, so the capital $\bigl(\frac{q+1}2\bigr)^{n_+}2^{-n_-}$ is
unbounded, because $\frac{q+1}2\ge\frac32$. So $\Sigma$ succeeds on
$Y=e_q(x)$, and $\KL_q(x)$ fails, while $\KL_b(x)$ holds because
$e_b(x)=X$.
\end{proof}

%======================================================================
\section{Towers and the radical criterion}\label{sec:radical}

This section constructs towers in the sense of Definition~\ref{def:tower}. We first
treat bases $2$ and $3$ by hand, then prove three arithmetic lemmas, and then
construct towers whenever some prime factor of $q$ does not divide~$b$.

\subsection{Bases 2 and 3}

Define $\rho_0=5$, $\rho_{i+1}=2\cdot3^{\rho_i}+6$,
$t_m=\sum_{i\le m}3^{\rho_i-1}$ and $a_m=2t_m-1$, so that $2^{a_m+1}=4^{t_m}$.

\begin{lemma}\label{lem:arith23}
Let $i\le m$ and $N=3^{\rho_i+1}$. Then $2^{a_m+1}\bmod N=v_i+3^{\rho_i}$, where
$v_0=1$, $v_{i+1}=4^{t_i}$, and $300\,v_i\le N$. Consequently, for every
$e\in\{1,2,N-1,N-2\}$ the fraction $\frc{e\,2^{a_m+1}/N}$ lies in $[0.32,0.68]$.
\end{lemma}

\begin{proof}
First, $4^{3^k}=1+3^{k+1}(1+3w_k)$ for some $w_k\in\N$, by induction on $k$: for
$k=0$ take $w_0=0$, and if $4^{3^k}=1+3^{k+1}u$ with $u\equiv1\pmod3$, then
$4^{3^{k+1}}=(1+3^{k+1}u)^3=1+3^{k+2}u+3^{2k+3}u^2+3^{3k+3}u^3=1+3^{k+2}u'$ with
$u'=u+3^{k+1}u^2+3^{2k+1}u^3\equiv u\equiv1\pmod 3$. Now
$4^{t_m}=v_i\cdot4^{3^{\rho_i-1}}\cdot\prod_{i<j\le m}4^{3^{\rho_j-1}}$. For
$j>i$ we have $\rho_j-1\ge\rho_i+1$, so $4^{3^{\rho_j-1}}\equiv1\pmod{3^{\rho_j}}$
and hence modulo $N$. The middle factor is $\equiv1+3^{\rho_i}\pmod N$. And
$v_i\equiv1\pmod 3$, so $v_i3^{\rho_i}\equiv3^{\rho_i}\pmod N$. Hence
$4^{t_m}\equiv v_i+3^{\rho_i}\pmod N$. For the size bound, $v_0=1$, and for
$i\ge0$ we have $t_i\le\sum_{n<\rho_i}3^n<3^{\rho_i}$, because the exponents
$\rho_j-1$, $j\le i$, are distinct and smaller than $\rho_i$. Hence
$v_{i+1}=4^{t_i}<4^{3^{\rho_i}}<9^{3^{\rho_i}}=3^{2\cdot3^{\rho_i}}=3^{\rho_{i+1}-6}$,
and therefore $300v_{i+1}<300\cdot3^{\rho_{i+1}-6}<3^{\rho_{i+1}+1}$, because
$300<3^7$. So $300v_i\le N$ for every $i$, and $v_i+3^{\rho_i}<N$ and the residue is exactly
$v_i+3^{\rho_i}$. Finally $3^{\rho_i}/N=\frac13$ and $v_i/N\le\frac1{300}$. For
$e=1$ the fraction lies in $[\frac13,\frac13+\frac1{300}]$, for $e=2$ in
$[\frac23,\frac23+\frac2{300}]$, for $e=N-1$ in $[\frac23-\frac1{300},\frac23]$,
and for $e=N-2$ in $[\frac13-\frac2{300},\frac13]$, since
$(N-e')r\equiv-e'r\pmod N$. All four intervals lie in $[0.32,0.68]$.
\end{proof}

\begin{theorem}\label{thm:23}
There is $x\in[0,1)$ with $\KL_2(x)$ and not $\KL_3(x)$, and there is $x'\in[0,1)$
with $\KL_3(x')$ and not $\KL_2(x')$. The same holds for $\PKL$.
\end{theorem}

\begin{proof}
For the first statement, $(\beta_i)=(\rho_i)$ and $(a_m)$ form a tower for
$(b,q)=(2,3)$ with carry constant $M=2$: (T1) holds because
$a_{m+1}\ge2\cdot3^{\rho_{m+1}-1}-1$ is much larger than $2a_m+7$; (T2) holds
because $2^{a_m+7}\ge8$; and (T3) holds because $[0.32,0.68]\subseteq[\frac14,\frac34]$
by Lemma~\ref{lem:arith23}, the shift numerators for $q=3$ being exactly
$1,2,N-1,N-2$. Theorem~\ref{thm:attack} applies.

For the second statement, put $\rho'_0=8$, $\rho'_{i+1}=4\cdot2^{\rho'_i}+10$,
$t'_m=\sum_{i\le m}2^{\rho'_i-3}$ and $a'_m=2t'_m-1$, so that
$3^{a'_m+1}=9^{t'_m}$. The same argument as in Lemma~\ref{lem:arith23}, with
$9^{2^k}=1+2^{k+3}(1+2w'_k)$ in place of $4^{3^k}=1+3^{k+1}(1+3w_k)$, gives
$3^{a'_m+1}\bmod2^{\rho'_i+1}=v'_i+2^{\rho'_i}$ with $v'_i$ odd and
$200v'_i\le2^{\rho'_i+1}$, so the carry fractions of the shift numerators
$1$ and $2^{\rho'_i+1}-1$ lie in $[0.32,0.68]$. So $(\rho'_i)$ and $(a'_m)$
form a tower for $(b,q)=(3,2)$ with $M=2$, and Theorem~\ref{thm:attack} applies.
The statement for $\PKL$ follows from Corollary~\ref{cor:partialreals}.
\end{proof}

The formal proof of Theorem~\ref{thm:23} uses the sharper value
$\chi=0.69$ and the description budget $K=2$, which suffice because
$2\cdot0.69^2<1$; the general argument above uses $\chi=\frac78$ and $K=16$.

\subsection{Lifting, discrete logarithms and base cases}

\begin{lemma}[Lifting]\label{lem:lift}
Let $P\ge2$, $t\ge2$ and $u=1+P^tW$ with $\gcd(W,P)=1$. Then for every $k$
there is an integer $z_k$ with $u^{P^k}=1+P^{t+k}(W+Pz_k)$.
\end{lemma}

\begin{proof}
By induction on $k$; the case $k=0$ holds with $z_0=0$. Write
$u^{P^k}=1+a$ with $a=P^{t+k}(W+Pz_k)$. By the binomial theorem
$(1+a)^P=1+Pa+a^2Q$ for an integer~$Q$. Here $Pa=P^{t+k+1}(W+Pz_k)$, and
$a^2Q=P^{2(t+k)}(W+Pz_k)^2Q$ is divisible by $P^{t+k+2}$ because
$2(t+k)\ge t+k+2$. So $u^{P^{k+1}}=1+P^{t+k+1}(W+Pz_{k+1})$ for an integer
$z_{k+1}$.
\end{proof}

\begin{lemma}[Discrete logarithms]\label{lem:dlog}
Let $P$, $t$ and $u$ be as in Lemma~\ref{lem:lift}, and let $H\ge t$. If
$u^e\equiv1\pmod{P^H}$, then $P^{H-t}$ divides $e$. Every $T\equiv1\pmod{P^t}$
satisfies $T\equiv u^d\pmod{P^H}$ for some $d<P^{H-t}$.
\end{lemma}

\begin{proof}
We prove the first claim by induction on $H\ge t$; for $H=t$ there is nothing to
prove. Suppose the claim holds for $H$ and $u^e\equiv1\pmod{P^{H+1}}$. By the
induction hypothesis $e=P^{H-t}f$. By Lemma~\ref{lem:lift},
$u^{P^{H-t}}=1+P^HY$ with $Y=W+Pz$ coprime to $P$, and
$(1+P^HY)^f\equiv1+fP^HY\pmod{P^{H+1}}$, because $2H\ge H+1$. So $P\mid fY$, and
since $Y$ is coprime to~$P$, $P\mid f$, that is, $P^{H+1-t}\mid e$. For the second
claim, the first shows that $u^d$, $d<P^{H-t}$, are pairwise distinct modulo
$P^H$: if $u^d\equiv u^{d'}$ with $d<d'$, then $u^{d'-d}\equiv1$, because $u$ is
invertible modulo $P^H$, so $P^{H-t}\mid d'-d$, which is impossible. All these
powers are $\equiv1\pmod{P^t}$, and there are exactly $P^{H-t}$ residues modulo
$P^H$ that are $\equiv1\pmod{P^t}$. So the powers fill these residues.
\end{proof}

\begin{lemma}[Base cases]\label{lem:basecase}
Let $P\ge2$ and $n\ge1$ with $\gcd(P,n)=1$. For every sufficiently large $t$
there are $e\ge1$ and $W$ with $\gcd(W,P)=1$ such that $n^e=1+P^tW$.
\end{lemma}

\begin{proof}
Let $u=n^{\varphi(P^2)}$. By Euler's theorem $u\equiv1\pmod{P^2}$, and if $P$ is
even then $\varphi(P^2)$ is even and $u$ is an odd square, so
$u\equiv1\pmod8$. For a prime $\ell\mid P$ let $s_\ell=v_\ell(u-1)$; then
$s_\ell\ge2v_\ell(P)\ge2$. By the lifting-the-exponent lemma (for odd $\ell$
with $\ell\mid u-1$, and for $\ell=2$ with $4\mid u-1$),
$v_\ell(u^f-1)=s_\ell+v_\ell(f)$ for every $f\ge1$. Let $t$ satisfy
$t\,v_\ell(P)\ge s_\ell$ for every prime $\ell\mid P$, and put
$f=\prod_{\ell\mid P}\ell^{\,t v_\ell(P)-s_\ell}$. Then
$v_\ell(u^f-1)=t\,v_\ell(P)$ for every prime $\ell\mid P$, so
$u^f-1=P^tW$ with $\gcd(W,P)=1$, and $e=\varphi(P^2)f$ works.
\end{proof}

\subsection{The radical criterion}

\begin{proposition}[Coprime towers]\label{prop:coprimetower}
If $\gcd(q,b)=1$, then $(b,q)$ has a tower with carry constant $M=q$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:basecase} there are $n\ge1$, $t\ge2$ and $W$ coprime to $q$
with $u=b^n=1+q^tW$. Define $\rho_0=t+9$, $\rho_{i+1}=u\,q^{\rho_i}+t+10$,
$\tau_m=\sum_{i\le m}q^{\rho_i-t}$, and $a_m=n\tau_m-1$, so that
$b^{a_m+1}=u^{\tau_m}$, and put $v_0=1$ and $v_{i+1}=u^{\tau_i}$. The sequences
are primitive recursive and strictly increasing. Let $i\le m$ and
$N=q^{\rho_i+1}$. Then
$u^{\tau_m}=v_i\cdot u^{q^{\rho_i-t}}\cdot\prod_{i<j\le m}u^{q^{\rho_j-t}}$. By
Lemma~\ref{lem:lift}, $u^{q^{\rho_i-t}}=1+q^{\rho_i}(W+qz)$, and for $j>i$,
$u^{q^{\rho_j-t}}\equiv1\pmod{q^{\rho_j}}$, hence modulo $N$. Since $u\equiv1$
and hence $v_i\equiv1\pmod q$,
\[
b^{a_m+1}\equiv v_i\bigl(1+q^{\rho_i}(W+qz)\bigr)\equiv v_i+q^{\rho_i}W'\pmod N,
\]
with $W'=W\bmod q$, a unit modulo $q$. Next, $2qv_i\le q^{\rho_i}$ for every $i$.
For $i=0$ this holds because $\rho_0\ge11$. For the step, the exponents
$\rho_j-t$ are strictly increasing, so $\tau_i\le2q^{\rho_i-t}\le2q^{\rho_i}$;
moreover $u\ge q^t+1\ge5$, so $u^2\le2^u\le q^u$. Hence
$v_{i+1}=u^{\tau_i}\le(u^2)^{q^{\rho_i}}\le q^{u\,q^{\rho_i}}$, and
$2qv_{i+1}\le q^{u\,q^{\rho_i}+t+10}=q^{\rho_{i+1}}$. So $v_i+q^{\rho_i}W'<N$, and
this is the exact residue.
For $0<j<q$, the residue $F=b^{a_m+1}j\bmod N$ is
$jv_i+q^{\rho_i}(jW'\bmod q)$, and $jW'\bmod q\in[1,q-1]$ because $W'$ is a unit,
so $F/N\in[\frac1q,\frac{q-1}q+\frac{jv_i}N]\subseteq[\frac1{2q},1-\frac1{2q}]$.
For $N-j$ the residue is $N-F$, which lies in the same interval. This is (T3)
with $M=q$. For (T1), note that
$\tau_{m+1}-\tau_m=q^{\rho_{m+1}-t}\ge q^{q^{\rho_m}+10}>2q^{\rho_m}+6\ge\tau_m+6$,
so $\tau_{m+1}\ge2\tau_m+7$ and $a_{m+1}=n\tau_{m+1}-1\ge2n\tau_m+6>2a_m+7$. For
(T2), $a_m\ge\tau_0-1=q^{\rho_0-t}-1=q^9-1\ge q$, so $b^{a_m+7}\ge2^{q+7}\ge4q$.
\end{proof}

\begin{proposition}[Towers with a common factor]\label{prop:radicaltower}
Let $q=PR$ with $P,R\ge2$, $\gcd(P,b)=1$, and $R\mid b^{e_R}$ for some $e_R$.
Then $(b,q)$ has a tower with carry constant $M=P^c$, where $c$ is any exponent
with $P^c\ge q$.
\end{proposition}

\begin{proof}
Since every prime factor of $R$ divides $b$, $R$ is coprime to~$P$. By
Lemma~\ref{lem:basecase} applied to $b$ and to $R$, with a common $t\ge2$,
there are base cases $u=b^{n_b}=1+P^tW_b$ and $\varrho=R^{n_R}=1+P^tW_R$ with
$W_b$ and $W_R$ coprime to~$P$.

\emph{Blind spots.} Define $\gamma_0=t+2c+10$,
$\gamma_{i+1}=\gamma_i+P^{\,n_R\gamma_i-c-t}$, and $\beta_i=n_R\gamma_i-1$. These
are primitive recursive and strictly increasing. For $i\le m$, the difference
$\gamma_{m+1}-\gamma_i=\sum_{i\le\ell\le m}P^{\,n_R\gamma_\ell-c-t}$ is
$P^{\,n_R\gamma_i-c-t}(1+Pw)$ for an integer $w$, because the exponents
$n_R\gamma_\ell-c-t$, $\ell>i$, exceed $n_R\gamma_i-c-t$. By
Lemma~\ref{lem:lift},
\begin{equation}\label{eq:rhopow}
\varrho^{\gamma_{m+1}-\gamma_i}\equiv1+P^{\,n_R\gamma_i-c}\,Y\pmod{P^{\,n_R\gamma_i}}
\end{equation}
for an integer $Y$ coprime to~$P$. Indeed, put $a=n_R\gamma_i-c$. By
Lemma~\ref{lem:lift} with $k=a-t$, $\varrho^{P^{a-t}}=1+P^aY_0$ with $Y_0$ coprime
to $P$. By the binomial theorem $(1+P^aY_0)^P\equiv1\pmod{P^{a+1}}$, so
$\varrho^{\gamma_{m+1}-\gamma_i}=(1+P^aY_0)\bigl((1+P^aY_0)^P\bigr)^w\equiv
1+P^aY_0\pmod{P^{a+1}}$. Hence $\varrho^{\gamma_{m+1}-\gamma_i}=1+P^aY$ for an
integer $Y\equiv Y_0\pmod P$, which is coprime to~$P$.

\emph{Block positions.} Let $H_m=n_R\gamma_m=\beta_m+1$, and let $\pi_m=
n_b\,P^{H_m-t}$, a period of $u$ modulo $P^{H_m}$ by Lemma~\ref{lem:lift}. The
target $\varrho^{\gamma_{m+1}}$ is $\equiv1\pmod{P^t}$, so by
Lemma~\ref{lem:dlog} some $d<P^{H_m-t}$ satisfies
$u^d\equiv\varrho^{\gamma_{m+1}}\pmod{P^{H_m}}$, and so does every
$d+jP^{H_m-t}$. Let $\alpha_m$ be the largest such exponent in
$[\mathrm{lb}_m,\mathrm{lb}_m+2P^{H_m-t}]$, where
$\mathrm{lb}_0=e_R(\beta_0+1)+M$ and
$\mathrm{lb}_{m+1}=2\alpha_m+8+e_R(\beta_{m+1}+1)+M$; it exists by the
periodicity. Put $a_m=n_b\alpha_m-1$. Then $(a_m)$ is primitive recursive (the
search is bounded), $\alpha_{m+1}\ge2\alpha_m+8$ gives $2a_m+7<a_{m+1}$, which is
(T1), and $a_m+1\ge\alpha_m\ge M$ gives $b^{a_m+7}\ge2^{M+7}\ge4M$, which is
(T2). Moreover $\alpha_m\ge e_R(\beta_m+1)$, so $R^{\beta_m+1}\mid
(b^{e_R})^{\beta_m+1}\mid b^{a_m+1}$.

\emph{Carry fractions.} Let $i\le m$ and $N=q^{\beta_i+1}=P^{\beta_i+1}R^{\beta_i+1}$.
Since $R^{\beta_i+1}\mid R^{\beta_m+1}\mid b^{a_m+1}$, the quotient
$D=b^{a_m+1}/R^{\beta_i+1}$ is an integer. We have
$R^{\beta_i+1}=R^{n_R\gamma_i}=\varrho^{\gamma_i}$ and
$R^{\beta_i+1}D=b^{a_m+1}=u^{\alpha_m}\equiv\varrho^{\gamma_{m+1}}\pmod{P^{\beta_m+1}}$,
hence modulo $P^{\beta_i+1}$. Since $\varrho$ is invertible modulo~$P$,
\eqref{eq:rhopow} gives
\[
D\equiv\varrho^{\gamma_{m+1}-\gamma_i}\equiv1+P^{\beta_i+1-c}\,Y\pmod{P^{\beta_i+1}}.
\]
For $0<j<q$, $b^{a_m+1}j/N=Dj/P^{\beta_i+1}$, so
\[
\frc{b^{a_m+1}j/N}=\Bigl\{\frac{j}{P^{\beta_i+1}}+\frac{jY}{P^c}\Bigr\}.
\]
Since $Y$ is coprime to $P$ and $0<j<q\le P^c$, $P^c\nmid jY$, so
$\frc{jY/P^c}\in[P^{-c},1-P^{-c}]$; and $j/P^{\beta_i+1}\le q/P^{\beta_i+1}\le
P^{-c-1}$, because $\beta_i+1\ge2c+10$. So the fraction lies in
$[P^{-c},1-P^{-c}+P^{-c-1}]\subseteq[\frac1{2M},1-\frac1{2M}]$. For $N-j$ the
residue is $N$ minus the residue for $j$, so its fraction lies in the same
interval. This is (T3).
\end{proof}

\begin{theorem}[Radical criterion]\label{thm:radical}
Let $b,q\ge2$ and suppose some prime factor of $q$ does not divide~$b$. Then some
$x\in[0,1)$ satisfies $\KL_b(x)$ and not $\KL_q(x)$. Consequently, if
$\KL_b\subseteq\KL_q$, then every prime factor of $q$ divides $b$; and if each of
$b$ and $q$ has a prime factor not dividing the other, $\KL_b$ and $\KL_q$ are
incomparable.
\end{theorem}

\begin{proof}
Let $R=\gcd(q,b^q)$ and $P=q/R$. For a prime $\ell$ dividing both $q$ and $b$,
$v_\ell(b^q)\ge q>v_\ell(q)$, so $v_\ell(R)=v_\ell(q)$ and $\ell\nmid P$; hence
$P$ is coprime to $b$, and $P\ge2$ by hypothesis. Also $R\mid b^q$. If $R=1$,
then $\gcd(q,b)=1$ and Proposition~\ref{prop:coprimetower} gives a tower. If
$R\ge2$, Proposition~\ref{prop:radicaltower} with $e_R=q$ gives a tower. In both
cases Theorem~\ref{thm:attack} gives the real. The second statement is the
contrapositive, and the third follows by applying the first to $(b,q)$ and to
$(q,b)$.
\end{proof}

The formal development proves the attack argument separately for the towers of
this section: for $q\in\{2,3\}$ and $q\nmid b$ (\lean{independentGeneralStatement},
with a tower built from $b^2=1+q^sy$), for coprime $q$ and $b$
(\lean{independentCoprimeStatement}), for $q=Pb^k$ with $P$ coprime to $b$
(\lean{independentMixedStatement}), and in general
(\lean{independentRadicalStatement}). The abstract Theorem~\ref{thm:attack} is
the common form of these proofs and is not itself a formal statement.

Theorem~\ref{thm:radical} settles every pair except those in which every prime
factor of $q$ divides $b$. Among multiplicatively independent pairs these are,
for example, $(b,q)=(6,2)$, $(6,4)$, $(10,4)$ and $(12,18)$.

%======================================================================
\section{Windows: the remaining pairs}\label{sec:windows}

\begin{theorem}\label{thm:windows}
Let $b,q\ge2$ be multiplicatively independent, and suppose that every prime factor
of $q$ divides~$b$. Then some $x\in[0,1)$ satisfies $\KL_b(x)$ and not $\KL_q(x)$.
\end{theorem}

\subsection{Why the blind-spot strategy needs windows}

Let $c_0$ be such that $q$ divides $b^{c_0}$, which exists because every prime
factor of $q$ divides~$b$. Changing the base-$q$ digit at position $\beta$ by $j$
moves the real by $j/q^{\beta+1}$. At a base-$b$ position $s$ with
$s+1\ge c_0(\beta+1)$, the number $b^{s+1}j/q^{\beta+1}$ is an integer, so by
Lemma~\ref{lem:carry} the change alters the digit at $s$ by the fixed amount
$b^{s+1}j/q^{\beta+1}\bmod b$ and produces no carry. A carry fraction in the
sense of Definition~\ref{def:tower} is therefore nonzero only at positions $s$
with $s+1<c_0(\beta+1)$, and for a fixed blind spot $\beta$ there are only finitely
many such positions. Condition (T3) cannot hold for all $m\ge i$, and
Theorem~\ref{thm:attack} does not apply. The remedy has three parts. First, each
blind spot $\beta_k$ is assigned a finite set of base-$b$ positions, its
\emph{window}, at which the carry fractions are bounded away from $0$ and $1$.
Second, the blocks of the measure are confined to unions of boundedly many windows.
Third, the strategy keeps all blind spots of the windows it has not resolved open
at the same time and evaluates blocks under joint hypotheses for these blind spots.

The second part requires a new form of the pool lemma, because pools contained in
a single window do not exist in general; Remark~\ref{rem:nogo} in
Section~\ref{sec:winpools} gives a scan rule that rules them out. We use pools that
consist of a fixed number $w$ of intervals in $w$ distinct windows, where $w$
depends on the tolerance but not on the size of the pool.

\subsection{Window towers}

\begin{definition}\label{def:wintower}
A \emph{window tower} for $(b,q)$ consists of an integer $B\ge4$ with $2q\le B$,
and computable sequences of natural numbers $(\beta_k)_{k\in\N}$, $(g_k)_{k\in\N}$
and $(s_{k,t})_{k\in\N,\,t\le k}$, with the following properties, where
$N_k=q^{\beta_k+1}$ and $W_k=\{s_{k,0},\dots,s_{k,k}\}$ is the $k$-th
\emph{window}.
\begin{enumerate}[(W1),nosep]
\item The sequence $(\beta_k)$ is strictly increasing, $g_k\ge2k+q+8$, and
$b^{g_k}\ge2B$.
\item $s_{k,t}+g_k<s_{k,t+1}$ for $t<k$, and $s_{k,k}+g_k<s_{k+1,0}$.
\item $N_{k'}$ divides $b^{s_{k,0}}$ for every $k'<k$.
\item $2\,b^{s_{k,k}+1+g_k}\le q^{\beta_{k+1}}$ for every $k$.
\item For every $k$, every $t\le k$ and every integer $\sigma$ with $0<|\sigma|<q$,
the carry fraction $F_{k,t}(\sigma)=\frc{\sigma\,b^{s_{k,t}+1}/N_k}$ lies in
$[\frac1B,1-\frac1B]$.
\end{enumerate}
\end{definition}

For a window point $s=s_{k,t}$ we call $G_s=\{s+1,\dots,s+g_k\}$ its \emph{gap}.
By (W2) the gaps of distinct window points are pairwise disjoint, and no gap
contains a window point. Property (W3) says that the blind spots of earlier
windows are invisible at the points of later windows: changing the base-$q$ digit
at $\beta_{k'}$ changes $b^{s+1}x$, for $s\in W_k$ with $k>k'$, by a multiple
of~$b$. Property (W4) says that the blind spots of later windows are below the
precision of the gaps of earlier windows. Property (W5) is the analogue of (T3).

\begin{proposition}[Existence of window towers]\label{prop:wintower}
If $b,q\ge2$ are multiplicatively independent and every prime factor of $q$
divides $b$, then $(b,q)$ has a window tower.
\end{proposition}

\begin{proof}
\emph{The exponents.} Among the prime factors of $q$ choose one, $p_0$, for which
$v_{p}(q)/v_{p}(b)$ is largest, and put $\alpha=v_{p_0}(q)$ and
$\gamma=v_{p_0}(b)$; both are at least $1$ because $p_0$ divides $q$ and $b$. For
every prime $p\mid q$ we have $v_p(q)/v_p(b)\le\alpha/\gamma$, so
$\gamma v_p(q)\le\alpha v_p(b)$; and primes not dividing $q$ do not divide
$q^\gamma$. Hence $q^\gamma$ divides $b^\alpha$, and we put $U=b^\alpha/q^\gamma$.
Then $v_{p_0}(U)=\alpha\gamma-\gamma\alpha=0$, so $p_0\nmid U$. If $U=1$, then
$b^\alpha=q^\gamma$, which contradicts multiplicative independence; so $U\ge2$.

\emph{Splitting $b$.} Put $b'=\gcd(b,U^b)$ and $b^*=b/b'$. Let $p$ be a prime
dividing $U$. Then $v_p(U^b)\ge b>v_p(b)$, because $p^{v_p(b)}\le b<2^b$. So
$v_p(b')=v_p(b)$ and $p\nmid b^*$. Hence $\gcd(b^*,U)=1$, and since every prime
factor of $b'$ divides $U$, also $\gcd(b^*,b')=1$. Moreover $p_0\mid b$ and
$p_0\nmid U^b$, so $p_0\nmid b'$ and $p_0\mid b^*$; in particular $b^*\ge2$. By
construction $b'$ divides $U^b$.

\emph{Base case.} By Lemma~\ref{lem:basecase}, applied to $P=b^*$ and $n=U$, there
are $n_0\ge1$, $t_*\ge2$ and $W$ coprime to $b^*$ with $u:=U^{n_0}=1+b^{*t_*}W$.
Put $R=b^{*t_*}$.

\emph{Parameters.} Fix $m\ge1$ with $2q\le b^m$ and put $B=b^m$; then $B\ge4$. Put
$g_k=2k+q+m+8$, so that $g_k\ge2k+q+8$ and $b^{g_k}\ge b^{m+1}\ge2B$. Put
\[
L_k=(g_k+1)k+2,\qquad t_k=\varphi(R)\,(t_*+1+mL_kb),\qquad Z_k=b^{*t_k},
\qquad A(L)=\frac{B^L-1}{B-1}=\sum_{\iota<L}B^\iota .
\]

\emph{Targets.} Since $t_k-t_*\ge mL_kb+1$ and $2^b\ge b$, we have
$Z_k=R\,b^{*(t_k-t_*)}\ge R\,2^{mL_kb}\ge R\,B^{L_k}$. Let $T_k$ be the least
integer with $T_k\ge Z_kA(L_k)/B^{L_k}$ and $T_k\equiv1\pmod R$. Then
$T_k<Z_kA(L_k)/B^{L_k}+R\le Z_k(A(L_k)+1)/B^{L_k}$, so
\begin{equation}\label{eq:target}
\frac{A(L_k)}{B^{L_k}}\le\frac{T_k}{Z_k}<\frac{A(L_k)+1}{B^{L_k}} .
\end{equation}

\emph{Discrete logarithms.} Since $\gcd(b',b^*)=1$ and $\varphi(R)$ divides $t_k$,
Euler's theorem gives $b'^{t_k}\equiv1\pmod R$, so $T_kb'^{t_k}\equiv1\pmod R$.
Since $t_k\ge t_*$, Lemma~\ref{lem:dlog} (with $P=b^*$, $t=t_*$ and $H=t_k$) gives
$d_k<b^{*(t_k-t_*)}$ with $u^{d_k}\equiv T_kb'^{t_k}\pmod{Z_k}$. By
Lemma~\ref{lem:lift}, $u^{b^{*(t_k-t_*)}}\equiv1\pmod{Z_k}$. Hence every
$\nu\equiv n_0d_k\pmod{n_0b^{*(t_k-t_*)}}$ satisfies
\begin{equation}\label{eq:Unu}
U^\nu\equiv T_k\,b'^{t_k}\pmod{Z_k}.
\end{equation}

\emph{The exponents $\nu_k$.} Put $h_0=bt_0+1$. Recursively, let $\nu_k$ be the
least integer $\nu\ge h_k$ with $\nu\equiv n_0d_k\pmod{n_0b^{*(t_k-t_*)}}$, put
$e_k=\alpha\nu_k+m(g_k+1)k+g_k+1$, and put $h_{k+1}=b(e_k+t_{k+1})+2$. Finally
define
\[
\beta_k=\gamma\nu_k-1,\qquad s_{k,t}=\alpha\nu_k-t_k+m(g_k+1)t-1\quad(t\le k).
\]
All these sequences are computable, since each step is a bounded search.

\emph{Inequalities.} By construction $\nu_k\ge h_k\ge bt_k+1$, so
$\alpha\nu_k\ge t_k+1$ and $s_{k,0}\ge0$. Also
$\nu_{k+1}\ge h_{k+1}>e_k>\nu_k$, so $(\nu_k)$ and $(\beta_k)$ are strictly
increasing; this gives (W1) together with the properties of $g_k$ shown above.
For (W2), consecutive points of $W_k$ differ by $m(g_k+1)>g_k$, and
$s_{k,k}+g_k=e_k-t_k-2<e_k\le\alpha\nu_{k+1}-t_{k+1}-1=s_{k+1,0}$, because
$\alpha\nu_{k+1}\ge\nu_{k+1}\ge e_k+t_{k+1}+1$. For (W3), let $k'<k$. Then
$N_{k'}=q^{\gamma\nu_{k'}}$ divides $b^{\alpha\nu_{k'}}$, because $q^\gamma\mid
b^\alpha$, and $\alpha\nu_{k'}\le\alpha\nu_{k-1}<e_{k-1}\le s_{k,0}$, where the last
inequality is the computation just made for (W2) with $k-1$ in place of~$k$. For
(W4), $s_{k,k}+1+g_k<e_k$, so
$2b^{s_{k,k}+1+g_k}\le2b^{e_k}\le2^{be_k+1}\le2^{\nu_{k+1}-1}\le q^{\gamma\nu_{k+1}-1}
=q^{\beta_{k+1}}$, where we used $b\le2^b$, $\nu_{k+1}\ge be_k+2$, $q\ge2$ and
$\gamma\ge1$.

\emph{Carry fractions.} Fix $k$, $t\le k$, and put $s=s_{k,t}$, $\nu=\nu_k$ and
$v=(g_k+1)t$. Since $b^\alpha=Uq^\gamma$ and $b^{t_k}=Z_kb'^{t_k}$,
\[
\frac{b^{s+1}}{N_k}=\frac{b^{\alpha\nu}\,b^{-t_k}\,B^{v}}{q^{\gamma\nu}}
=\frac{U^\nu B^v}{Z_k\,b'^{t_k}} .
\]
Since $b'$ divides $U^b$ and $\nu\ge bt_k$, the number $V=U^\nu/b'^{t_k}$ is an
integer, and by \eqref{eq:Unu} $b'^{t_k}V\equiv b'^{t_k}T_k\pmod{Z_k}$. Since $b'$
is coprime to $b^*$, it is invertible modulo $Z_k$, so $V\equiv T_k\pmod{Z_k}$.
Hence, for every integer $\sigma$, $\sigma b^{s+1}/N_k=\sigma B^vV/Z_k$ differs
from $\sigma B^vT_k/Z_k$ by an integer, and
$F_{k,t}(\sigma)=\frc{\sigma\,\frc{B^vT_k/Z_k}}$.

Put $n=L_k-v$; then $n\ge2$ because $v\le(g_k+1)k$. Write
$T_k/Z_k=A(L_k)/B^{L_k}+\theta$, where $0\le\theta<B^{-L_k}$ by \eqref{eq:target}.
Then $B^vA(L_k)/B^{L_k}=\sum_{\iota<L_k}B^{\iota+v-L_k}$. The terms with
$\iota\ge n$ are integers, and the remaining terms add up to $A(n)/B^n$. Moreover
$0\le B^v\theta<B^{-n}$, and $A(n)+1\le B^n$. Hence
\[
y:=\frc{B^vT_k/Z_k}=\frac{A(n)}{B^n}+B^v\theta\in\Bigl[\frac{A(n)}{B^n},\frac{A(n)+1}{B^n}\Bigr).
\]
Since $A(n)\ge B^{n-1}$, we have $y\ge1/B$. Since $n\ge2$,
\[
\frac{A(n)+1}{B^n}=\frac{B^n+B-2}{(B-1)B^n}\le\frac{1+(B-2)/B^2}{B-1}<\frac{B+1}{B(B-1)} .
\]
Let $1\le\sigma\le q-1$. Since $2q\le B$, we have $\sigma\le(B-2)/2$, so
\[
\sigma y<\frac{(B-2)(B+1)}{2B(B-1)}=\frac{B^2-B-2}{2B^2-2B}<\frac12 .
\]
Hence $F_{k,t}(\sigma)=\sigma y\in[\frac1B,\frac12)$, and
$F_{k,t}(-\sigma)=1-\sigma y\in(\frac12,1-\frac1B]$. This is (W5).
\end{proof}

\subsection{Window-confined measures}

A \emph{window system} is a computable sequence $(W_k)$ of nonempty finite sets of
natural numbers with $\max W_k<\min W_{k+1}$ for every $k$ and $|W_k|\to\infty$.
The windows of a window tower form a window system. An \emph{interval} of a window
system is a nonempty set of consecutive elements of a single window. The following
lemma is proved in Section~\ref{sec:winpools}; good pools and pool programs are
defined in Section~\ref{sec:lm}.

\begin{lemma}[Multi-window pools]\label{lem:winpools}
Let $(W_k)$ be a window system, let $r\ge2$, and let $(\pi_i)$ be a sequence of scan
rules over $[r]$. There are Borel sets $H_i\subseteq\seqs r$ with the following
property. For every $\ell\ge1$, every $\eta>0$ and every $z\in\N$ there are a
rational $\tau\in(0,\frac14)$, an integer $w\ge1$, and a pool program for
$(\pi_i)_{i<\ell}$, $(H_i)_{i<\ell}$, $z$, $\eta$ and $\tau$ each of whose outputs is
the union of $w$ intervals lying in $w$ distinct windows.
\end{lemma}

\begin{theorem}[Window-confined Liu--Meng measures]\label{thm:winlm}
Let $(W_k)$ be a window system, let $\mathfrak p$ be a prime dividing $b$, and let
$K\ge1$. There are affine blocks $c_n$ over $\F_{\mathfrak p}$ with pairwise
disjoint supports contained in $\bigcup_kW_k$, and integers $w_n\ge1$, with the
following properties.
\begin{enumerate}[(a),nosep]
\item The support of $c_n$ meets at most $w_n$ windows.
\item For every $n$ some binary string $\mathtt u_n$ describes $c_n$ and satisfies
$Kw_n|\mathtt u_n|+w_n(Kw_n+n+10)+1\le\operatorname{rank}c_n$.
\item For the block law $\mu$ of $(c_n)$, $\mu$-almost every $X$ satisfies
$\KL_b(X)$.
\end{enumerate}
\end{theorem}

The proof is in Section~\ref{sec:winpools}. The point is that $w_n$ is produced by
Lemma~\ref{lem:winpools} at stage $n$ before the rank of stage $n$ is chosen, so
the description budget in~(b), which is a fixed multiple of $|\mathtt u_n|$ plus a constant
for each fixed stage, can be met by taking the rank large.

\subsection{The window strategy}

Fix a window tower as in Definition~\ref{def:wintower}, put
\[
\chi=1-\frac1{4B},\qquad K=8Bq,
\]
and let $\mathfrak p$ be a prime dividing~$b$. Then $\chi^K\le e^{-2q}$, so
$(2q-1)\chi^K\le1$ and $2\chi^K<1$. Let $\mathrm{Bl}=\{\beta_k:k\in\N\}$ be the set
of blind spots.

For an affine block $c$, let $T(c)$ be the set of windows that meet its active
support $S^+(c)$. For a binary string $\mathtt u$ and an index $i$, the block $c$
described by $\mathtt u$ is \emph{eligible for} $i$ if
$S^+(c)\subseteq\bigcup_{k\ge i}W_k$. A window $j\in T(c)$ is \emph{heavy} for
$(c,\mathtt u,i)$ if the columns $\mathsf A_s$, $s\in S^+(c)\cap W_j$, span a space
of dimension at least
\[
\mathrm{thr}(c,\mathtt u,i)=K|\mathtt u|+K\,|T(c)|+i+10 .
\]
Eligibility and heaviness are decidable from $c$, $|\mathtt u|$ and~$i$.

The strategy $\Sigma_W$ over $[q]$ maintains a step counter $t$, a frontier $f$, an
index $i$, the digits read so far indexed by their positions, and the numbers $n_+$
and $n_-$ of won and lost bets; all of these numbers start at~$0$. It maintains the
invariant that the positions read so far are the positions in
$[0,f)\setminus\mathrm{Bl}$ together with some blind spots $\beta_{k}$ with $k<i$.
Let $Y$ be the sequence on which it runs. For a block $c$ that is eligible for $i$
and satisfies $\beta_k<f$ for all $k\in T(c)$, a \emph{word} is a function
$\omega\colon T(c)\to[q]$. The \emph{consistent set} of $\omega$ is the set of the
reals $x'\in[0,1)$ whose base-$q$ expansion agrees with $Y$ at every position read
so far and has the digit $\omega(k)$ at $\beta_k$ for every $k\in T(c)$. It depends
only on finitely many digits below~$f$, so it is a nonempty finite union of half-open
intervals of length $q^{-f}$ with rational endpoints. The block $c$ is
\emph{decided} if for every word $\omega$ and every $s\in S^+(c)$ all reals in the
consistent set of $\omega$ have the same base-$b$ digit at $s$; this is decidable by
rational arithmetic. If $c$ is decided, a word $\omega$ \emph{satisfies} $c$ if
these common digits satisfy the system of~$c$. At step $t$ the strategy does the
following.
\begin{enumerate}[(V1),nosep]
\item It runs the interpreter for $t$ steps on each of the first $t$ binary strings
and considers, in order, the blocks they describe. For each block $c$, described by
a string $\mathtt u$, it checks that $c$ is eligible for $i$, that $\beta_k<f$ for
every $k\in T(c)$, and that $c$ is decided. It then looks for the least window
$j\in T(c)$ that is heavy for $(c,\mathtt u,i)$ and such that the set of words
satisfying $c$ is nonempty and all of these words take the same value $h$ at~$j$.
For the first block for which such a window $j$ exists, $\Sigma_W$ reads position
$\beta_j$ and bets on $h$: if the digit read is $h$, the capital is multiplied by
$\frac{q+1}2$ and $n_+$ increases by one, and otherwise the capital is multiplied by
$\frac12$ and $n_-$ increases by one. The index becomes $j+1$, and the frontier is
unchanged.
\item If no block qualifies, $\Sigma_W$ reads the least position $f'\ge f$ that is
not a blind spot, at zero stake, and sets the frontier to $f'+1$.
\end{enumerate}
In both cases $t$ increases by one. The invariant is preserved: in (V1) the blind
spot read has index $j<j+1$, and in (V2) the positions skipped are blind spots. As
in Lemma~\ref{lem:strategy}, $\Sigma_W$ is a strategy over $[q]$ with capital
$\bigl(\frac{q+1}2\bigr)^{n_+}2^{-n_-}$. Indeed, the position read in (V1) is a blind
spot $\beta_j$ with $j\ge i$, which has not been read by the invariant; the position
read in (V2) is a position at or above the frontier that is not a blind spot, which
has not been read either; and the capital process is fair for the same reason as
before.

\subsection{Hypothesis words and carries}

Let $x\in[0,1)$, $X=e_b(x)$ and $Y=e_q(x)$, and suppose that $X$ does not end in
$b-1$ and $Y$ does not end in $q-1$. For a finite set $T$ of windows and a word
$\omega\colon T\to[q]$, put $\sigma_k=\omega(k)-Y(\beta_k)$ and
\[
x_\omega=x+\sum_{k\in T}\sigma_k\,q^{-(\beta_k+1)} ,
\]
which is the real whose base-$q$ expansion is $Y$ with the digit at $\beta_k$
replaced by $\omega(k)$ for every $k\in T$; in particular $x_\omega\in[0,1)$. For a
window point $s\in W_k$ and an integer $\sigma$ with $|\sigma|<q$, put
\[
I_s(\sigma)=\Bigl\lfloor\frac{\sigma\,b^{s+1}}{N_k}\Bigr\rfloor,\qquad
F_s(\sigma)=\Bigl\{\frac{\sigma\,b^{s+1}}{N_k}\Bigr\},\qquad
U_s=\sum_{\iota=1}^{g_k}X(s+\iota)\,b^{-\iota},
\]
and define the \emph{coupled carry} $\kappa'_s(\sigma)=\lfloor U_s+F_s(\sigma)\rfloor$,
which lies in $\{0,1\}$. Let $\mathrm{NB}(s,\sigma)$ be the event that
$U_s+F_s(\sigma)$ lies within distance $4b^{-g_k}$ of one of the integers $0,1,2$.
For an index $i$ let
\[
\mathrm{BadAll}_i=\bigcup_{k\ge i}\ \bigcup_{s\in W_k}\ \bigcup_{|\sigma|<q}\mathrm{NB}(s,\sigma).
\]

\begin{lemma}[Hypothesis words]\label{lem:hypwords}
Let $T$ be a finite set of windows, $\omega\colon T\to[q]$ a word, $k\in T$ and
$s\in W_k$, and suppose that $X\notin\mathrm{NB}(s,\sigma_k)$.
\begin{enumerate}[(a),nosep]
\item $e_b(x_\omega)(s)\equiv X(s)+I_s(\sigma_k)+\kappa'_s(\sigma_k)\pmod b$.
\item Suppose that $\Sigma_W$ runs on $Y$, that its index $i$ satisfies
$i\le\min T$, and that $\beta_{k'}<f$ for all $k'\in T$. If the frontier is large
enough that $b^{s+1}q^{-f}<b^{-g_k}$, then all reals in the consistent set of
$\omega$ have the same base-$b$ digit at $s$, namely $e_b(x_\omega)(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $b^{s+1}x_\omega=b^{s+1}x+\sum_{k'\in T}\sigma_{k'}b^{s+1}/N_{k'}$ and split
the sum according to whether $k'<k$, $k'=k$ or $k'>k$. For $k'<k$, $N_{k'}$
divides $b^{s_{k,0}}$ by (W3), hence divides $b^{s}$, so $\sigma_{k'}b^{s+1}/N_{k'}$
is a multiple of~$b$. The term with $k'=k$ equals $I_s(\sigma_k)+F_s(\sigma_k)$.
For $k'>k$ we have $|\sigma_{k'}|q^{-(\beta_{k'}+1)}<q^{-\beta_{k'}}$, and
$\sum_{k'>k}q^{-\beta_{k'}}\le2q^{-\beta_{k+1}}$ because the $\beta_{k'}$ are
strictly increasing integers and $q\ge2$; so by (W4) the terms with $k'>k$ add up
to a number $\epsilon$ with $|\epsilon|\le2b^{s+1}q^{-\beta_{k+1}}\le b^{-g_k}$.
Finally, $b^{s+1}x=\lfloor b^{s+1}x\rfloor+U_s+b^{-g_k}\rho$ with
$\rho=\sum_{\iota\ge1}X(s+g_k+\iota)b^{-\iota}\in[0,1)$, where $\rho<1$ because $X$
does not end in $b-1$. Altogether
\begin{equation}\label{eq:bsx}
b^{s+1}x_\omega=\lfloor b^{s+1}x\rfloor+bJ+I_s(\sigma_k)+\bigl(U_s+F_s(\sigma_k)\bigr)+\rho'
\end{equation}
for an integer $J$ and a real $\rho'=b^{-g_k}\rho+\epsilon$ with
$|\rho'|<2b^{-g_k}$.

(a) Since $U_s+F_s(\sigma_k)\in[0,2)$ is at distance more than $4b^{-g_k}$ from
each of $0,1,2$, it is at distance more than $4b^{-g_k}$ from every integer, so
$\lfloor U_s+F_s(\sigma_k)+\rho'\rfloor=\lfloor U_s+F_s(\sigma_k)\rfloor=\kappa'_s(\sigma_k)$.
Taking integer parts in \eqref{eq:bsx} and reducing modulo $b$, and using
$\lfloor b^{s+1}x\rfloor\equiv X(s)\pmod b$, gives~(a).

(b) By \eqref{eq:bsx} and the argument for (a), $b^{s+1}x_\omega$ is at distance
more than $2b^{-g_k}$ from every integer. Let $x'$ be in the consistent set of
$\omega$. The expansions of $x'$ and $x_\omega$ agree at every position read so far
and at the blind spots of the windows in $T$. They can differ only at unread blind
spots below $f$ and at positions $\ge f$. The unread blind spots are the
$\beta_{k'}$ with $k'\notin T$ (the blind spots $\beta_{k'}$ with $k'\ge i$ are
unread by the invariant, and those of $T$ are fixed by $\omega$). For such $k'$
with $k'<k$, a change of the digit at $\beta_{k'}$ changes $b^{s+1}x'$ by a
multiple of $b$, as in the first paragraph. The changes at blind spots
$\beta_{k'}$ with $k'>k$ change $b^{s+1}x'$ by at most $b^{-g_k}$ in absolute
value, as in the first paragraph, and the changes at positions $\ge f$ change it by
at most $b^{s+1}q^{-f}<b^{-g_k}$. Hence $b^{s+1}x'=b^{s+1}x_\omega+bJ'+\rho''$ with
$J'\in\mathbb Z$ and $|\rho''|<2b^{-g_k}$. Since $b^{s+1}x_\omega$ is at distance more than
$2b^{-g_k}$ from every integer, $\lfloor b^{s+1}x'\rfloor=\lfloor
b^{s+1}x_\omega\rfloor+bJ'$, and the two reals have the same base-$b$ digit
at~$s$.
\end{proof}

\begin{lemma}[Window carries]\label{lem:wincarry}
Let $\mu$ be a block law under which the positions of every gap are free, let
$s\in W_k$, and let $|\sigma|<q$.
\begin{enumerate}[(a),nosep]
\item $\mu(\mathrm{NB}(s,\sigma))\le27\,b^{-g_k}$, and
$\mu(\mathrm{BadAll}_i)\le2^{1-i}$ for every~$i$.
\item If $\sigma\ne0$, then $\mu(\kappa'_s(\sigma)=v)\le\chi$ for $v\in\{0,1\}$,
also conditionally on any event that depends only on digits outside $G_s$.
\end{enumerate}
\end{lemma}

\begin{proof}
The digits in $G_s$ are free, so $U_s$ is uniformly distributed on the grid
$\{\iota b^{-g_k}:0\le\iota<b^{g_k}\}$ and is independent of all digits outside
$G_s$. A closed interval of length $8b^{-g_k}$ contains at most $9$ grid points,
and $\mathrm{NB}(s,\sigma)$ requires $U_s$ to lie in one of three such intervals.
This gives the first bound in~(a). For the second, there are $k+1$ points in $W_k$
and $2q-1$ values of $\sigma$, and $b^{-g_k}\le2^{-(2k+q+8)}$ by (W1). Using
$k+1\le2^k$,
\[
\mu(\mathrm{BadAll}_i)\le27(2q-1)\sum_{k\ge i}(k+1)2^{-(2k+q+8)}
\le\frac{27(2q-1)}{2^{q+8}}\sum_{k\ge i}2^{-k}\le2^{1-i},
\]
since $27(2q-1)\le2^{q+8}$ for every $q\ge2$.

(b) We have $\kappa'_s(\sigma)=1$ if and only if $U_s\ge1-F_s(\sigma)$, which has
probability at most $F_s(\sigma)+b^{-g_k}$, and $\kappa'_s(\sigma)=0$ if and only if
$U_s<1-F_s(\sigma)$, which has probability at most $1-F_s(\sigma)+b^{-g_k}$. By
(W5), $F_s(\sigma)\in[\frac1B,1-\frac1B]$, and by (W1), $b^{-g_k}\le\frac1{2B}$. So
both probabilities are at most $1-\frac1{2B}\le\chi$. The same computation applies
conditionally on events that depend only on digits outside $G_s$, by independence.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:windows}}

\begin{proof}[Proof of Theorem~\ref{thm:windows}]
Fix a window tower (Proposition~\ref{prop:wintower}), a prime $\mathfrak p\mid b$,
and the constants $\chi$ and $K$ above. Apply Theorem~\ref{thm:winlm} to the windows
$(W_k)$ of the tower, the prime $\mathfrak p$ and this $K$, and let $\mu$ be the
block law of the resulting blocks $(c_n)$. The supports lie in $\bigcup_kW_k$, so by
(W2) every gap position is free. Let $\Omega_0$ be the set of $X$ with $\KL_b(X)$
and $X\in [c_n]$ for every $n$; then $\mu(\Omega_0)=1$. As in the proof of
Theorem~\ref{thm:attack}, every $X\in\Omega_0$ is $e_b(x)$ for an irrational
$x\in[0,1)$, and $Y=e_q(x)$ does not end in $q-1$. We run $\Sigma_W$ on $Y$.

\emph{Step 1: coupled events.} For an affine block $c=(S,\mathsf A,y)$ with
$T=T(c)$, and a pattern $\sigma\colon T\to\{-(q-1),\dots,q-1\}$, let $C(c,\sigma)$
be the event that
\[
\mathsf A\,\bigl(\mathrm{res}\bigl(X(s)+I_s(\sigma_{k(s)})+\kappa'_s(\sigma_{k(s)})\bigr)\bigr)_{s\in S^+(c)}=y,
\]
where $k(s)$ denotes the window containing~$s$. Suppose that $j\in T$ is a window
with $\sigma_j\ne0$ such that the columns indexed by $S^+(c)\cap W_j$ span a space
of dimension at least $\rho$. We claim that $\mu(C(c,\sigma))\le\chi^{\rho}$. Choose
a set $T_j\subseteq S^+(c)\cap W_j$ of $\rho$ points whose columns are linearly
independent. As in Step~1 of the proof of Theorem~\ref{thm:attack}, the left-hand
side equals $w+\sum_{s\in T_j}\kappa'_s(\sigma_j)\mathsf A_s$, where $w$ depends
only on digits outside the gaps of the points of $T_j$; these gaps are pairwise
disjoint and free; and by Lemma~\ref{lem:wincarry}(b) each $\kappa'_s(\sigma_j)$
takes each value with probability at most $\chi$. Lemma~\ref{lem:rank} gives the
claim.

\emph{Step 2: wrong verdicts.} Suppose that at some step, with index $i$,
$\Sigma_W$ bets on the value $h$ at the window $j$ because of a block $c$ described by
$\mathtt u$, and that $h\ne Y(\beta_j)$. The set of words satisfying $c$ is nonempty and
all of them take the value $h$ at $j$; so some word $\omega$ with
$\omega(j)\ne Y(\beta_j)$ satisfies $c$. Let $\sigma_k=\omega(k)-Y(\beta_k)$ for
$k\in T=T(c)$; then $\sigma_j\ne0$ and $j$ is heavy, so the columns of $c$ in
window $j$ span a space of dimension at least $\mathrm{thr}(c,\mathtt u,i)$. Since $c$ is
eligible for $i$, $T\subseteq\{i,i+1,\dots\}$. Suppose that
$X\notin\mathrm{BadAll}_i$. Since $c$ is decided and $x_\omega$ lies in the
consistent set of $\omega$, the common digits of that set at the positions of
$S^+(c)$ are the digits of $e_b(x_\omega)$, so $e_b(x_\omega)\in [c]$. By
Lemma~\ref{lem:hypwords}(a) and $\mathfrak p\mid b$, the residues of these digits
are those in the definition of $C(c,\sigma)$, so $X\in C(c,\sigma)$. Hence a wrong
bet with index $i$ implies that $X\in\mathrm{BadAll}_i$ or that $X\in C(c,\sigma)$
for some string $\mathtt u$, the block $c$ described by $\mathtt u$ and eligible for
$i$, and some pattern $\sigma$ on $T(c)$ that is nonzero at a heavy window of
$(c,\mathtt u,i)$.

\emph{Step 3: finitely many wrong bets.} For a fixed string $\mathtt u$ describing a block
$c$, there are at most $(2q-1)^{|T(c)|}$ patterns, and by Step~1 each pattern that
is nonzero at a heavy window has probability at most
$\chi^{K|\mathtt u|+K|T(c)|+i+10}$. Since $(2q-1)\chi^K\le1$, the union over the patterns
has probability at most $\chi^{K|\mathtt u|+i+10}$. Summing over the $2^L$ strings of
length $L$ and using Lemma~\ref{lem:wincarry}(a),
\[
\mu(\text{some bet with index }i\text{ is wrong})\le2^{1-i}+\sum_{L\ge0}2^L\chi^{KL+i+10}
=2^{1-i}+\frac{\chi^{i+10}}{1-2\chi^K},
\]
which is summable in $i$. The index strictly increases at every bet, so each
index is the index of at most one bet. By the Borel--Cantelli lemma, for
$\mu$-almost every $X$ only finitely many bets are wrong.

\emph{Step 4: every index is left.} Fix $i$, and let $D_i$ be the event that
$X\in\Omega_0$ and that from some step on the index of $\Sigma_W$ on $Y$ equals $i$
forever. We show $\mu(D_i)=0$. On $D_i$, step (V2) is taken from some time on, so
the frontier and the step counter tend to infinity. Let $n\ge i$ be so large that
$S^+(c_n)\subseteq\bigcup_{k\ge i}W_k$; all but finitely many $n$ qualify, because
the supports are pairwise disjoint and the windows are finite. Then $c_n$ is
eligible for $i$. Let $T=T(c_n)$; by Theorem~\ref{thm:winlm}(a), $|T|\le w_n$. The
rank of $\mathsf A$ is at most the sum over $k\in T$ of the dimensions of the
spans of the columns in window $k$, so some window $j_0\in T$ has columns spanning
a space of dimension at least $\operatorname{rank}c_n/w_n$. By
Theorem~\ref{thm:winlm}(b),
\[
\frac{\operatorname{rank}c_n}{w_n}>K|\mathtt u_n|+Kw_n+n+10\ge\mathrm{thr}(c_n,\mathtt u_n,i),
\]
so $j_0$ is heavy for $(c_n,\mathtt u_n,i)$. The interpreter halts on $\mathtt u_n$, so $c_n$ is
considered at every sufficiently large step, and $\beta_k<f$ for all $k\in T$ once
$f$ is large. Let $\mathrm{Fail}_n$ be the union of the events
$\mathrm{NB}(s,\sigma)$ for $s\in S^+(c_n)$ and $|\sigma|<q$, and of the events
$C(c_n,\sigma)$ for the patterns $\sigma$ on $T$ with $\sigma_{j_0}\ne0$. Suppose
that $X\in D_i\setminus\mathrm{Fail}_n$. By Lemma~\ref{lem:hypwords}(b), $c_n$ is
decided once $f$ is large, and then a word $\omega$ satisfies $c_n$ if and only if
$e_b(x_\omega)\in [c_n]$. The true word $\omega_0(k)=Y(\beta_k)$ has
$x_{\omega_0}=x$ and satisfies $c_n$, because $X\in [c_n]$. A word $\omega$ with
$\omega(j_0)\ne Y(\beta_{j_0})$ that satisfies $c_n$ would put $X$ in
$C(c_n,\sigma)$ for its pattern $\sigma$, by Lemma~\ref{lem:hypwords}(a); so all
satisfying words take the value $Y(\beta_{j_0})$ at $j_0$. Thus $c_n$ qualifies in
(V1) at every sufficiently large step, and the index changes, which contradicts
$X\in D_i$. Hence $D_i\subseteq\mathrm{Fail}_n$ for every sufficiently large~$n$.
By Lemma~\ref{lem:wincarry}(a) and Step~1, with $\rho=\lceil\operatorname{rank}
c_n/w_n\rceil$,
\[
\mu(\mathrm{Fail}_n)\le27(2q-1)\sum_{s\in S^+(c_n)}b^{-g_{k(s)}}
+(2q-1)^{w_n}\chi^{\rho}
\le27(2q-1)\sum_{s\in S^+(c_n)}b^{-g_{k(s)}}+\chi^{K|\mathtt u_n|+n+10},
\]
where we used $(2q-1)^{w_n}\chi^{Kw_n}\le1$. Both terms tend to $0$ as
$n\to\infty$: the first because the windows met by $c_n$ tend to infinity, the
supports being disjoint, and $\sum_k(k+1)b^{-g_k}<\infty$; the second because
$\chi<1$. Hence $\mu(D_i)=0$.

\emph{Step 5: conclusion.} For $\mu$-almost every $X$, by Step~4 the index of
$\Sigma_W$ changes infinitely often, and it changes only at bets, so there are
infinitely many bets; by Step~3 all but finitely many of them are won. After the
last lost bet the number $n_-$ is constant and $n_+\to\infty$, so the capital
$\bigl(\frac{q+1}2\bigr)^{n_+}2^{-n_-}$ is unbounded. So $\Sigma_W$ succeeds on
$e_q(x)$, while $e_b(x)=X$ is KL random over $[b]$.
\end{proof}

For $(b,q)=(6,2)$ the formal development uses a separate, explicit window tower:
window $k$ has $k+1$ points, the gaps have length $k+4$, the targets lie in an
interval of base-$6$ fractions with all controlled digits equal to $2$, the
discrete logarithms are taken to the base $9=1+2^3$, which generates the residues
congruent to $1$ modulo $8$, all carry fractions lie in $[\frac13,\frac12]$, and
the constants are $\chi=\frac78$ and $K=16$, with $3\chi^{16}\le1$.

%======================================================================
\section{Pools spread over several windows}\label{sec:winpools}

This section proves Lemma~\ref{lem:winpools} and Theorem~\ref{thm:winlm}. The proof
of the lemma follows the structure of the pool lemma of Liu and Meng, with intervals
of windows in place of single positions. We first fix classes $H_i$ through a weak
limit along intervals whose coverage approaches its limit superior. For given
$\ell$, $\eta$ and $z$, we then define finite tests that a program can check, and we
prove two facts: every set accepted by the tests is a good pool (soundness), and for
every large size some set is accepted (halting). The halting proof chooses, in each of $w$ far-apart intervals of the fixed sequence,
one sub-interval at random, and it shows that the union of the chosen sub-intervals
has a small expected cost.

Throughout this section $(W_k)$ is a window system, $r\ge2$, $(\pi_i)$ is a
sequence of scan rules over $[r]$, and $\lambda=\lambda_r$. Put $\omega_i=2^{-i-1}$ and,
for a position $a$, $g_{i,a}(Z)=\mathbf 1\{\pi_i\text{ reads }a\text{ on }Z\}$
and $p(a)=\sum_i\omega_i\int g_{i,a}\,d\lambda$. For a nonempty finite set $J$ of
positions put
\[
v_{i,J}=\frac1{|J|}\sum_{a\in J}g_{i,a},\qquad
\mathrm{cov}(J)=\sum_i\omega_i\int v_{i,J}\,d\lambda=\frac1{|J|}\sum_{a\in J}p(a).
\]
For $\pi_i$ and $Z$, the number of positions of $J$ that $\pi_i$ misses on $Z$ is
$|J|(1-v_{i,J}(Z))$. Hence $\pi_i$ misses some position of $J$ on $Z$ if and only if
$v_{i,J}(Z)<1$, and it misses fewer than $\tau|J|$ positions if and only if
$v_{i,J}(Z)>1-\tau$.

\subsection{Interval coverage}

For $L\ge1$ and a window $k$ with $|W_k|\ge L$, let $m_L(k)$ be the largest
coverage of an interval of length $L$ in $W_k$. Put
$c_L^*=\limsup_{k\to\infty}m_L(k)$, which is defined because $|W_k|\to\infty$, and
$\bar P=\inf_{L\ge1}c_L^*$.

\begin{lemma}\label{lem:coverage}
\begin{enumerate}[(a),nosep]
\item For every $s>0$ there are $L_1$ and $k_1$ such that every interval $J$ of
length at least $L_1$ in a window $W_k$ with $k\ge k_1$ satisfies
$\mathrm{cov}(J)<\bar P+s$.
\item For every $L$, every $s>0$ and every $k_0$ there is an interval $J$ of length
$L$ in a window $W_k$ with $k\ge k_0$ and $\mathrm{cov}(J)>\bar P-s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose $L$ with $c_L^*<\bar P+s/3$, then $k_1$ such that $m_L(k)<\bar P+2s/3$
for all $k\ge k_1$, and put $L_1=\lceil3L/s\rceil$. Let $J$ be an interval of
length $\Lambda\ge L_1$ in $W_k$ with $k\ge k_1$. Split $J$ into
$\lfloor\Lambda/L\rfloor$ consecutive intervals of length $L$ and a remainder of
fewer than $L$ positions. The coverage of $J$ is the average of $p$ over $J$; each
interval of length $L$ contributes an average below $\bar P+2s/3$, and the remainder
contributes at most $L/\Lambda\le s/3$ to the average of $J$, because $p\le1$. So
$\mathrm{cov}(J)<\bar P+2s/3+s/3$.

(b) Since $c_L^*\ge\bar P$, there are infinitely many $k$ with $m_L(k)>\bar P-s$.
\end{proof}

\subsection{The fixed classes}

By Lemma~\ref{lem:coverage}(b) there are intervals $J_n$, of lengths
$\Lambda_n\ge n+1$, in windows $W_{k_n}$ with $k_0<k_1<\cdots$, such that
$\mathrm{cov}(J_n)>\bar P-2^{-n}$. By Lemma~\ref{lem:coverage}(a),
$\limsup_n\mathrm{cov}(J_n)\le\bar P$, so $\mathrm{cov}(J_n)\to\bar P$. The
functions $v_{i,J_n}$ lie in the unit ball of $L^2(\lambda)$. The unit ball is
weakly sequentially compact, and a diagonal argument over $i$ gives one subsequence
along which $v_{i,J_n}$ converges weakly to some $y_i\in L^2(\lambda)$ for every
$i$. We pass to this subsequence and keep the notation. Testing against indicators
of measurable sets shows that $0\le y_i\le1$ almost everywhere; we choose Borel
representatives with values in $[0,1]$ and put
\[
H_i=\{Z:y_i(Z)=1\}.
\]
These classes are fixed once and for all. Testing against $\mathbf 1_{H_i}$ gives
\begin{equation}\label{eq:deficit}
\mathrm{def}_i(J_n):=\int_{H_i}(1-v_{i,J_n})\,d\lambda\longrightarrow\int_{H_i}(1-y_i)\,d\lambda=0 .
\end{equation}

\subsection{Finite tests}

Fix $\ell\ge1$, $\eta>0$ and $z$. Since the sets $\{Z\notin H_i:y_i(Z)>1-2\tau\}$
decrease to the empty set as $\tau\downarrow0$, there is a rational
$\tau\in(0,\frac14)$ with
\[
\lambda\{Z\notin H_i:y_i(Z)>1-2\tau\}<\eta/3\qquad(i<\ell).
\]
Choose a rational $\delta>0$ with $4\delta<\eta$ and $8\delta/\tau<2\eta/3$, put
$s=2^{-\ell}\delta$ and $s'=s/8$, choose a rational $\theta$ with
$\bar P-3s<\theta<\bar P-2s$, and choose $D\ge\ell$ with $2^{-D}<s/4$. Let $L_1$
and $k_1$ be given by Lemma~\ref{lem:coverage}(a) for $s'$; we may increase $k_1$
so that every position of $W_{k_1}$ is at least $z$. Choose a depth $d$, sets
$H'_i$ that are finite unions of cylinders of length $d$, and functions $\psi_i$
that are constant on cylinders of length $d$ with rational values in $[0,1]$, such
that $\lambda(H_i\triangle H'_i)<\delta$ and $\|\psi_i-y_i\|_1<\delta$ for $i<\ell$.
Finally choose an integer $w\ge32\ell/\delta^2$.

For a finite set $G$ of positions and a horizon $V$, let $v_{i,G,V}(Z)$ be the
fraction of the positions of $G$ that $\pi_i$ reads at one of the times $t<V$ on
$Z$; it depends only on $Z\restr V$. A pair $(G,V)$ is \emph{accepted} for the
input $N$ if the following hold.
\begin{enumerate}[label=(A\arabic*),nosep]
\item $G$ consists of $N$ positions and is the union of $w$ intervals, of lengths at
least $L_1$, in $w$ distinct windows $W_k$ with $k\ge k_1$.
\item $\lambda\{Z\in H'_i:v_{i,G,V}(Z)<1\}<3\delta$ for $i<\ell$.
\item $\|v_{i,G,V}-\psi_i\|_1<3\delta$ for $i<\ell$.
\item $\sum_{i<D}\omega_i\int v_{i,G,V}\,d\lambda>\theta$.
\end{enumerate}
Condition (A1) is decidable because the window system is computable. The
quantities in (A2)--(A4) are averages over the words of length $\max(V,d)$ of
rational numbers computed from finitely many scan rules, so they are computable
exactly. The program on input $N$ searches through all pairs $(G,V)$ and outputs
the first set $G$ of an accepted pair. The program depends only on the finite
data $\ell,\delta,\theta,D,w,L_1,k_1,d,(H'_i,\psi_i)_{i<\ell}$ and on the scan
rules $\pi_0,\dots,\pi_{D-1}$.

\subsection{Soundness}

\begin{lemma}\label{lem:soundness}
If $(G,V)$ is accepted for $N$, then $G$ is a good pool of size $N$ for
$(\pi_i)_{i<\ell}$, $(H_i)_{i<\ell}$, $z$, $\eta$ and $\tau$.
\end{lemma}

\begin{proof}
Write $v_i=v_{i,G}$ for the eventual read fractions; then $v_{i,G,V}\le v_i$.
Every interval of $G$ has length at least $L_1$ and lies in a window $W_k$ with
$k\ge k_1$, so it has coverage below $\bar P+s'$, and $\mathrm{cov}(G)$, which is a
weighted average of these coverages, is below $\bar P+s'$. By (A4),
\[
\sum_{i<D}\omega_i\int(v_i-v_{i,G,V})\,d\lambda<\bar P+s'-\theta<3s+s'<4s .
\]
All terms are nonnegative and $\omega_i\ge2^{-\ell}$ for $i<\ell$, so
$\|v_i-v_{i,G,V}\|_1<2^\ell\cdot4s=4\delta$ for $i<\ell$. With (A3) and the choice
of $\psi_i$, $\|v_i-y_i\|_1<4\delta+3\delta+\delta=8\delta$.

\emph{High classes.} If $Z\in H_i$ and $v_i(Z)<1$, then $v_{i,G,V}(Z)<1$, and either
$Z\in H_i\setminus H'_i$ or $Z$ lies in the set of (A2). Hence
$\lambda\{Z\in H_i:\pi_i\text{ misses a position of }G\}<\delta+3\delta<\eta$.

\emph{Low classes.} Let $Z\notin H_i$ with $v_i(Z)>1-\tau$. Then either
$y_i(Z)>1-2\tau$, or $|v_i(Z)-y_i(Z)|>\tau$. The first set has measure below
$\eta/3$ by the choice of $\tau$, and the second has measure below $8\delta/\tau$
by Markov's inequality. Hence
$\lambda\{Z\notin H_i:\pi_i\text{ misses fewer than }\tau N\text{ positions of }G\}
<\eta/3+8\delta/\tau<\eta$. The positions of $G$ are at least $z$ because $k\ge k_1$.
\end{proof}

\subsection{Halting}

\begin{lemma}\label{lem:analyticpool}
For every $N\ge wL_1$ there is a set $G$ satisfying (A1) with
$\int_{H_i}\sum_{a\in G}(1-g_{i,a})\,d\lambda<\delta$ and $\|v_{i,G}-y_i\|_2<\delta$
for $i<\ell$, and $\mathrm{cov}(G)>\bar P-3s'$.
\end{lemma}

\begin{proof}
Write $N=\sum_{t<w}\sigma_t$ with $\sigma_t\in\{\lfloor N/w\rfloor,\lceil N/w\rceil\}$
and put $\alpha_t=\sigma_t/N$; then $\sigma_t\ge L_1$ and $\alpha_t\le2/w$. Put
$\epsilon=\delta^2/(16\ell)$. For an interval $J$ of length $\Lambda\ge\sigma$ let
$J^{(\sigma)}$ be $J$ without its last $\Lambda-\sigma\lfloor\Lambda/\sigma\rfloor$
positions, and split $J^{(\sigma)}$ into $\lfloor\Lambda/\sigma\rfloor$ consecutive
\emph{blocks} of length $\sigma$. Then $\|v_{i,J^{(\sigma)}}-v_{i,J}\|_\infty\le
2\sigma/\Lambda$, and $\lfloor\Lambda/\sigma\rfloor\ge\Lambda/(2\sigma)$.

Choose indices $n_0<n_1<\cdots<n_{w-1}$ recursively. The index $n_t$ is chosen so
large that $k_{n_t}\ge k_1$, $\Lambda_{n_t}\ge\sigma_t$,
$2\sigma_t/\Lambda_{n_t}\le s'/4$, $\mathrm{cov}(J_{n_t})>\bar P-s'/4$,
$\mathrm{def}_i(J_{n_t})\le\delta/(16\ell N)$ for $i<\ell$, and
\[
\bigl|\langle v_{i,J_{n_{t'}}^{(\sigma_{t'})}}-y_i,\;v_{i,J_{n_t}^{(\sigma_t)}}-y_i\rangle\bigr|\le\epsilon
\qquad(i<\ell,\ t'<t).
\]
This is possible by $\mathrm{cov}(J_n)\to\bar P$, by \eqref{eq:deficit}, and because,
for each fixed $f\in L^2$, $\langle f,v_{i,J_n}-y_i\rangle\to0$ by weak convergence
while $\|v_{i,J_n^{(\sigma)}}-v_{i,J_n}\|_\infty\to0$.

Now let $Q_t$ be a block of $J_{n_t}^{(\sigma_t)}$ chosen uniformly at random,
independently for different $t$, and let $G=\bigcup_tQ_t$. Every such $G$ satisfies
(A1), and $v_{i,G}=\sum_t\alpha_tv_{i,Q_t}$. Let $\mathbb E$ denote expectation over
the random choice, and define the cost
\[
\Psi(G)=\sum_{i<\ell}\frac1\delta\int_{H_i}\sum_{a\in G}(1-g_{i,a})\,d\lambda
+\sum_{i<\ell}\frac{\|v_{i,G}-y_i\|_2^2}{\delta^2}
+\frac{\bar P+s'-\mathrm{cov}(G)}{4s'} .
\]
All three terms are nonnegative; the last because $\mathrm{cov}(G)<\bar P+s'$, as in
the proof of Lemma~\ref{lem:soundness}.

\emph{First term.} The expected number
$\mathbb E\int_{H_i}\sum_{a\in Q_t}(1-g_{i,a})$ is the average over the blocks, which
equals $\lfloor\Lambda/\sigma_t\rfloor^{-1}\int_{H_i}\sum_{a\in J^{(\sigma_t)}}(1-g_{i,a})
\le2\sigma_t\,\mathrm{def}_i(J_{n_t})$, with $J=J_{n_t}$ and $\Lambda=\Lambda_{n_t}$.
Summing over $t$ and $i$, the expected first term is at most
$\sum_{i<\ell}\frac1\delta\cdot2N\cdot\frac\delta{16\ell N}=\frac18$.

\emph{Second term.} Since $\mathbb Ev_{i,Q_t}=v_{i,J_{n_t}^{(\sigma_t)}}$ and the
choices are independent,
\[
\mathbb E\|v_{i,G}-y_i\|_2^2=\sum_t\alpha_t^2\,\mathbb E\|v_{i,Q_t}-y_i\|_2^2
+\sum_{t\ne t'}\alpha_t\alpha_{t'}\langle v_{i,J_{n_t}^{(\sigma_t)}}-y_i,v_{i,J_{n_{t'}}^{(\sigma_{t'})}}-y_i\rangle
\le\frac2w+\epsilon,
\]
because $\|v_{i,Q_t}-y_i\|_2\le1$ (both functions take values in $[0,1]$) and
$\sum_t\alpha_t^2\le\max_t\alpha_t\le2/w$. So the expected second term is at most
$\ell(2/w+\epsilon)/\delta^2\le\frac1{16}+\frac1{16}=\frac18$.

\emph{Third term.} $\mathbb E\,\mathrm{cov}(G)=\sum_t\alpha_t\mathrm{cov}(J_{n_t}^{(\sigma_t)})
\ge\min_t\bigl(\mathrm{cov}(J_{n_t})-2\sigma_t/\Lambda_{n_t}\bigr)>\bar P-s'/2$.
So the expected third term is below $(s'+s'/2)/(4s')=\frac38$.

Hence $\mathbb E\Psi<\frac58<1$, and some choice of the blocks gives $\Psi(G)<1$.
Since the terms are nonnegative, each is below $1$: the first gives the high-class
bound, the second gives $\|v_{i,G}-y_i\|_2<\delta$, and the third gives
$\mathrm{cov}(G)>\bar P+s'-4s'=\bar P-3s'$.
\end{proof}

\begin{lemma}\label{lem:halting}
For every $N\ge wL_1$ the program halts on input $N$.
\end{lemma}

\begin{proof}
Let $G$ be as in Lemma~\ref{lem:analyticpool}. For a fixed $Z$, $\pi_i$ reads each
position of $G$ that it reads at all at some finite time, so $v_{i,G,V}(Z)$
increases to $v_{i,G}(Z)$ as $V\to\infty$, and by dominated convergence the
quantities in (A2)--(A4) converge to their values for $v_{i,G}$. In the limit:
$\lambda\{Z\in H'_i:v_{i,G}<1\}\le\delta+\int_{H_i}\sum_{a\in G}(1-g_{i,a})<2\delta$;
$\|v_{i,G}-\psi_i\|_1\le\|v_{i,G}-y_i\|_2+\delta<2\delta$; and
$\sum_{i<D}\omega_i\int v_{i,G}\ge\mathrm{cov}(G)-2^{-D}>\bar P-3s'-s/4>\bar P-2s>\theta$.
For the first inequality note that the sets $\{H'_i: v_{i,G,V}<1\}$ decrease to
$\{H'_i:v_{i,G}<1\}$. All three limits are strict, so $(G,V)$ is accepted for some
$V$, and the search finds an accepted pair.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:winpools}]
The classes $H_i$ were fixed above. For given $\ell$, $\eta$ and $z$, the rational
$\tau$, the integer $w$ and the program were chosen above. By
Lemma~\ref{lem:halting} the program halts on every input $N\ge wL_1$, and by
Lemma~\ref{lem:soundness} its output is a good pool of size $N$ that is the union of
$w$ intervals in $w$ distinct windows.
\end{proof}

\begin{remark}[Single windows do not suffice]\label{rem:nogo}
Fix windows $W_m$ and reserve positions outside all windows. Let $\pi_0$ be the scan
rule that, in phase $m$, reads a reserve digit $\mathrm{coin}_m$ and then reads all
of $W_m$ if $\mathrm{coin}_m=0$, and otherwise reads $|W_m|$ fresh reserve
positions; the phases have deterministic lengths, so $\pi_0$ is a total scan rule.
For a nonempty $G\subseteq W_m$, $\pi_0$ reads all of $G$ on $Z$ if
$\mathrm{coin}_m(Z)=0$, and misses all of $G$ otherwise. Suppose that $H$ is a class
for $\pi_0$ and that $G\subseteq W_m$ is a good pool with error $\eta$ and some
$\tau>0$. The first inequality gives $\lambda(H\cap\{\mathrm{coin}_m\ne0\})<\eta$.
The second gives $\lambda(H^c\cap\{\mathrm{coin}_m=0\})<\eta$, because on
$\{\mathrm{coin}_m=0\}$ no position of $G$ is missed. So
$\lambda(H\triangle\{\mathrm{coin}_m=0\})<2\eta$. If good pools existed inside
single windows $W_m$ and $W_{m'}$ with $m\ne m'$ for the same $H$, then
$\lambda(\{\mathrm{coin}_m=0\}\triangle\{\mathrm{coin}_{m'}=0\})<4\eta$. The left
side equals $\frac2r(1-\frac1r)$ because the two coins are independent and
uniform, so this fails for $\eta\le\frac1{2r}(1-\frac1r)$. Hence there is no supply
of pools inside single windows with errors tending to~$0$. For a pool of $w$
intervals in $w$ distinct windows, $\pi_0$ reads all of the pool only with
probability $r^{-w}$, which is why Lemma~\ref{lem:winpools} needs $w$ to grow as
$\eta$ decreases.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:winlm}]
Let $(s_i)$ enumerate all strategies over $[b]$, with repetitions, and let $s_i^*$
be their normalizations. Lemma~\ref{lem:winpools}, applied to the windows $(W_k)$
and to the scan rules of the $s_i^*$, gives classes $(H_i)$ and, for all $n$, $\eta$
and $z$, a rational $\tau$, an integer $w$ and a pool program whose outputs are
unions of $w$ intervals in $w$ distinct windows. Let $\mathcal P_{n,w}$ be the
property of being contained in the union of at most $w$ windows; it is inherited by
subsets, so $(H_i)$ and $(\mathcal P_{n,w})$ form a pool supply. The functions
$\beta_{n,w}(L)=KwL+w(Kw+n+10)$ form a budget. Theorem~\ref{thm:stage} gives blocks
$c_n$ and integers $w_n$ with properties (a) and (b) of Theorem~\ref{thm:winlm}, and
the supports lie in $\bigcup_kW_k$ because every pool consists of window points. By
Theorem~\ref{thm:stage}(c), no strategy over $[b]$ succeeds on $\mu$-almost every
$X$, which is~(c).
\end{proof}

\section{Proof of the characterization}\label{sec:char}

\begin{proof}[Proof of Theorem~\ref{thm:indep}]
Let $b,q\ge2$ be multiplicatively independent. If some prime factor of $q$ does
not divide $b$, Theorem~\ref{thm:radical} gives a real $x$ with $\KL_b(x)$ and not
$\KL_q(x)$. Otherwise every prime factor of $q$ divides $b$, and
Theorem~\ref{thm:windows} gives such a real. Applying this to $(q,b)$, which is
also a multiplicatively independent pair, gives a real with $\KL_q$ and not
$\KL_b$, so $\KL_b$ and $\KL_q$ are incomparable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:char}]
If $q=b^k$ with $k\ge1$, then $\KL_b\subseteq\KL_q$ by
Proposition~\ref{prop:reals}(a) and Proposition~\ref{prop:dvd}. Conversely,
suppose that $\KL_b\subseteq\KL_q$. By Theorem~\ref{thm:indep}, $b$ and $q$ are
multiplicatively dependent, so by Lemma~\ref{lem:dependent} there are $r\ge2$ and
$a,c\ge1$ with $b=r^a$ and $q=r^c$. By Theorem~\ref{thm:dep-reals}, $a$ divides
$c$, so $q=b^{c/a}$. The statement for $\PKL$ follows from
Corollary~\ref{cor:partialreals}, which says that $\PKL_s$ and $\KL_s$ coincide in
every base~$s$.
\end{proof}

\begin{corollary}\label{cor:null}
If $x\in\KL_b\setminus\KL_q$, then $x$ is not ML random in any base. Consequently
the reals that are ML random lie in $\bigcap_{b\ge2}\KL_b$, and the set of reals
that witness a failure of base invariance of KL randomness is a null set.
\end{corollary}

\begin{proof}
Suppose that $x$ is ML random in some base. By Proposition~\ref{prop:reals}(c), it
is ML random in every base, and in particular in base $q$. ML randomness implies
KL randomness (Proposition~\ref{prop:reals}(d)), so $\KL_q(x)$ holds, which is a contradiction.
The second statement follows in the same way, and the third because almost every
real is ML random in base~$2$, by Proposition~\ref{prop:reals}(e).
\end{proof}

In particular, for every pair $b\ne q$ such that neither base is a power of the
other, the constructions above produce reals that are KL random but not ML random
in base~$b$. For alphabets of size $r$ alone, this is already
Theorem~\ref{thm:klnotml}.

%======================================================================
\section{Formalization}\label{sec:formal}

The development is available at~\cite{repo}; this draft refers to commit
\texttt{1cb2e35} of its main branch. It uses Lean~4.36.0 and Mathlib~v4.36.0
and extends klr~\cite{klr} at commit \texttt{4fbf830} (215 files, about 38000
lines), whose binary Liu--Meng construction and splitting lemmas it reuses and
ports to~$[r]$. The new libraries are \lean{KLBase} (33 files, about 7100 lines;
powers of two, partial strategies and the statement files), \lean{KLGen} (116
files, about 23000 lines; the dependent case, of which 99 files form the $r$-ary
Liu--Meng construction) and \lean{KLIndep} (97 files, about 33000 lines; reals
and independent bases).

\paragraph{Statements.}
The statement files contain every definition the statements use, and import
only Mathlib and one another. For the dependent case,
\lean{KLBase/StatementGeneral.lean} defines base views, strategies, $\KL_q$ and
$\ML_q$ as in Section~\ref{sec:prelim}, \lean{KLBase/StatementPartial.lean} adds
partial strategies, and \lean{KLBase/StatementCombined.lean} imports both:
{\footnotesize
\begin{verbatim}
def GeneralStatement : Prop :=
  ∀ r a c : ℕ, 2 ≤ r → 1 ≤ a → 1 ≤ c →
    ((∀ X : ℕ → Fin r, KLRandom (r ^ a) (baseView r a X) →
        KLRandom (r ^ c) (baseView r c X)) ↔ a ∣ c)
def PartialTotalStatement : Prop :=
  ∀ q : ℕ, 2 ≤ q → ∀ Y : ℕ → Fin q,
    PartialKLRandom q Y ↔ KLRandom q Y
\end{verbatim}
}
\noindent
For reals, \lean{KLBase/StatementIndependent.lean} imports only Mathlib,
restates $\KL_q$, $\PKL_q$, $\ML_q$ and base views verbatim (their agreement with
the originals is proved in \lean{KLIndep/Agreement.lean}), and defines the
expansion of Definition~\ref{def:expansion}:
{\footnotesize
\begin{verbatim}
noncomputable def expansion (b : ℕ) [NeZero b] (x : ℝ) : ℕ → Fin b :=
  fun n => ⟨⌊(b : ℝ) ^ (n + 1) * x⌋₊ % b, _⟩
def KLReal (b : ℕ) [NeZero b] (x : ℝ) : Prop := KLRandom b (expansion b x)
\end{verbatim}
}
\noindent
The statement of Theorem~\ref{thm:char} is in
\lean{KLBase/StatementIndependentBases.lean}, which imports only the previous
file:
{\footnotesize
\begin{verbatim}
def InclusionCharacterizationStatement : Prop :=
  ∀ (q b : ℕ) [NeZero q] [NeZero b], 2 ≤ q → 2 ≤ b →
    ((∀ x : ℝ, 0 ≤ x → x < 1 → KLReal b x → KLReal q x) ↔
      ∃ k, 1 ≤ k ∧ q = b ^ k)
def IndependentBasesStatement : Prop :=
  ∀ (q b : ℕ) [NeZero q] [NeZero b], 2 ≤ q → 2 ≤ b →
    (∀ m n : ℕ, 1 ≤ m → 1 ≤ n → b ^ m ≠ q ^ n) →
      ∃ x : ℝ, 0 ≤ x ∧ x < 1 ∧ KLReal b x ∧ ¬KLReal q x
\end{verbatim}
}
\noindent
(The symbol \texttt{\_} stands for the proof that the digit is less than~$b$.)
Further statement files fix the intermediate results: bases $2$ and~$3$
(\lean{StatementIndependent}), $q\in\{2,3\}$ (\lean{StatementIndependentGeneral}),
coprime bases (\lean{StatementIndependentCoprime}), $q=Pb^k$
(\lean{StatementIndependentMixed}), the radical criterion
(\lean{StatementIndependentRadical}) and bases $6$ and~$2$
(\lean{StatementIndependent62}).

\paragraph{Checks.}
The command \texttt{lake build} checks the libraries \lean{Klr}, \lean{KLBase},
\lean{KLGen} and \lean{KLIndep}. For the main theorems and their components,
\texttt{\#print axioms} reports only \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound} (scripts in \lean{scripts/}); the script for
Theorem~\ref{thm:char} also checks each statement by \texttt{rfl} against the
frozen definitions and derives from it the instances $\KL_6\not\subseteq\KL_2$,
$\KL_2\subseteq\KL_4$ and $\KL_4\not\subseteq\KL_2$. The Lean sources contain no
\texttt{sorry}, \texttt{admit}, \texttt{native\_decide},
\texttt{implemented\_by}, \texttt{extern}, \texttt{unsafe} or \texttt{axiom}
outside a deliberately incomplete template file that no result imports. The
definitions for reals are checked by proved sanity statements: computable reals
are KL random in no base, ML randomness of reals does not depend on the base, ML
randomness implies KL randomness in every base, base-$b^k$ expansions are base
views of base-$b$ expansions, partial and total strategies agree for reals, some
real in $[0,1)$ is ML random in every base, and for $b=2$ the notion agrees with
the binary notions of klr (Proposition~\ref{prop:reals} and
Corollary~\ref{cor:partialreals}). Appendix~\ref{app:lean} lists the Lean
declarations of the results.

Two further files, \lean{audit/SanityChecks.lean} and \lean{audit/MMNRSEmbedding.lean},
prove among other things that undefined partial strategies never succeed, that
computable sequences and their views are not KL random, and that the strategies
of~\cite{MMNRS2006} embed into ours (Section~\ref{sec:partial}).

\paragraph{Departures from the written proofs.}
The formal proofs follow the paper, with the following differences. Capital processes
are real-valued with uniform rational approximations throughout. Following
klr, the weak limits behind the pools are obtained by Hilbert-space compactness,
and boundedness of the capital uses the factorization of
Lemma~\ref{lem:capital} instead of the $L^2$ martingale argument
of~\cite{LiuMeng2026}. The candidate wager estimate is proved in expectation
under laws that read the pool fairly (item~(4) of Section~\ref{sec:lm}). The
attack argument is formalized separately for each family of towers, not in the
abstract form of Theorem~\ref{thm:attack}, and the formal proofs for independent
bases use different constants: for instance, the formal proof uses a slightly
different near-boundary event, whose union over the $2q-1$ shifts at one window
point has probability at most $12(2q-1)b^{-g}$, where Lemma~\ref{lem:wincarry} gives
$27(2q-1)b^{-g}$; and the formal version of Proposition~\ref{prop:wintower} bounds
the carry fractions of positive shifts by $\frac34$, where the proof above gives
$\frac12$. The dependent half of Theorem~\ref{thm:char} is
derived through Corollary~\ref{cor:free}. The general stage construction
(Theorem~\ref{thm:stage}) is formalized as separate instances with the respective
pool supplies and budgets.

%======================================================================
\section{Open questions}\label{sec:open}

\begin{enumerate}[1.,nosep]
\item Theorem~\ref{thm:split} is the even/odd case. Over $q>2$ letters, does
every split along a computable infinite and coinfinite set have an ML random half,
as for binary sequences~\cite[Theorem~12]{MMNRS2006}? We expect the proof of
Section~\ref{sec:split} to extend, but we have only checked the even/odd case.
\item Kjos-Hanssen finds a binary sequence that is KL random, is not ML random,
and is computable in $\emptyset^{(5)}$~\cite[Theorem~1.4]{KjosHanssen2026}. How
complex must a real be that is KL random in base $b$ but not in base~$q$?
\item Which randomness notions between KL randomness and computable randomness
are base invariant? Computable randomness is~\cite{BMN2016}, and so is
permutation randomness with total martingales, which coincides with it for
binary sequences~\cite{BHKM2009}. We do not know the answer for injection
randomness or for partial computable randomness.
\item Theorem~\ref{thm:char} compares $\KL_b$ and $\KL_q$ for two bases. For a
set $S$ of bases closed under taking powers, is there a real that is KL random in
exactly the bases in~$S$? For normality, Schmidt's corresponding theorem holds
for every set closed under multiplicative dependence~\cite{Schmidt1962}.
\end{enumerate}

\subsection*{Acknowledgments}
Proofs were found and drafts were written with the assistance of Claude Opus~5.5.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

%======================================================================
\appendix
\section{Lean declarations}\label{app:lean}

Table~\ref{tab:lean} lists the Lean declarations of the results, in the order in
which the results appear; the first four rows are the main theorems. Results of
Sections~\ref{sec:blind} to~\ref{sec:winpools} that are not listed are proved in the
files of the corresponding namespaces of \lean{KLIndep}. The last two rows are in the
files \texttt{audit/MMNRSEmbedding.lean} and \texttt{audit/SanityChecks.lean}, which
are checked with \texttt{lake env lean}. The statements of the earlier
powers-of-two development are proved as well, in the namespace \lean{KLBase}:
\begin{itemize}[nosep]
\item \lean{mainStatement}: Theorem~\ref{thm:main} for $r=2$, stated for binary
sequences;
\item \lean{milestoneStatement}: bases $4$ and $8$ are incomparable;
\item \lean{mainStatementPartial}: Theorem~\ref{thm:combined} for $r=2$;
\item \lean{binaryPartialTotalStatement}: Theorem~\ref{thm:partial} for $q=2$,
Merkle's binary theorem.
\end{itemize}

{\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.72\textwidth}@{}}
\caption{Results and their Lean declarations. Prefixes: \texttt{G} = \texttt{KLGen},
\texttt{B} = \texttt{KLBase}, \texttt{I} = \texttt{KLBase.Independent},
\texttt{K} = \texttt{KLIndep}.}\label{tab:lean}\\
\toprule
Result & Lean declaration\\
\midrule
\endfirsthead
\toprule
Result & Lean declaration\\
\midrule
\endhead
\bottomrule
\endlastfoot
\multicolumn{2}{@{}l}{\emph{Main theorems}}\\
Theorem~\ref{thm:char} & \lean{I.inclusionCharacterizationStatement}, \lean{I.inclusionCharacterizationStatementPartial}\\
Theorem~\ref{thm:dep-reals} & \lean{I.freeCorollaryStatement}, \lean{I.klReal_pow_of_klReal}\\
Theorem~\ref{thm:indep} & \lean{I.independentBasesStatement}, \lean{I.independentBasesStatementPartial}, \lean{I.incomparableIndependentStatement}\\
Theorem~\ref{thm:partial} & \lean{B.partialTotalStatement}, \lean{B.partialKLRandom_iff_klRandom}\\
\midrule
\multicolumn{2}{@{}l}{\emph{Section~\ref{sec:prelim} to Section~\ref{sec:dep}}}\\
Lemma~\ref{lem:ville} & \lean{B.PartialScanRule.measure_exceeds_pow_le}\\
Proposition~\ref{prop:sanity} & \lean{B.not_klRandom_of_computable}, \lean{B.not_partialKLRandom_of_computable}, \lean{B.exists_mlRandom}, \lean{B.MLRandom.klRandom_of_neZero}, \lean{B.MLRandom.partialKLRandom}\\
Proposition~\ref{prop:mlbase} & \lean{G.mlRandom_baseView_iff}\\
Lemma~\ref{lem:selection} & \lean{G.Selection.not_mlRandom_of_comp}\\
Proposition~\ref{prop:reals} & \lean{I.expansionBaseViewStatement}, \lean{I.computableNotKLStatement}, \lean{I.mlBaseInvariantStatement}, \lean{I.mlImpliesKLStatement}, \lean{I.mlRealExistsStatement}\\
Theorem~\ref{thm:totalize} & \lean{B.Totalize.exists_strategy_succeeds}\\
Claim~\ref{claim:Tb} & \lean{B.Totalize.strategy}\\
Lemma~\ref{lem:gain} & \lean{B.Totalize.ratio_le_gain}\\
Lemma~\ref{lem:reaches} & \lean{B.Totalize.reaches}\\
Corollary~\ref{cor:partialreals} & \lean{I.partialTotalRealStatement}\\
Total strategies are partial & \lean{B.Strategy.toPartial_succeeds_iff}, \lean{B.PartialKLRandom.klRandom}\\
Theorem~\ref{thm:bridge} & \lean{G.klRandom_baseView_iff}\\
Proposition~\ref{prop:dvd} & \lean{G.BlockRespecting.of_dvd}, \lean{G.klRandom_baseView_of_dvd}\\
Theorem~\ref{thm:split} & \lean{G.klRandom_even_or_odd}\\
Theorem~\ref{thm:blocksplit} & \lean{G.BlockSplitting.blockRespectingRandom_even_or_odd}\\
Lemma~\ref{lem:scheduler} & \lean{G.BlockScheduler.not_blockRespectingRandom_of_bets}\\
Lemma~\ref{lem:fairforced} & \lean{G.AffineAnswer.mass_next_digit_class}, \lean{G.AffineAnswer.mass_next_digit_of_no_rank_drop}, \lean{G.AffineAnswer.mass_next_digit_of_rank_drop}, \lean{G.AffineAnswer.mass_next_digit_of_free}\\
Lemma~\ref{lem:capital} & \lean{G.FairForced.ae_bounded_capital}\\
Lemma~\ref{lem:normalize} & \lean{B.Strategy.normalize}, \lean{B.Strategy.normalize_scan}, \lean{B.Strategy.normalize_preserves_success}, \lean{B.Strategy.wagerQ_le_half}, \lean{B.Strategy.wager_sq_le}, \lean{G.ReservedRationalCapital.normalizedFraction_abs_le_half}, \lean{G.ReservedRationalCapital.normalizedFraction_sum}, \lean{G.ReservedRationalCapital.normalizedValue_positive}, \lean{G.ReservedRationalCapital.pathFraction_sq_sum_le}\\
Lemma~\ref{lem:lmpools} & \lean{G.PoolConstruction.exists_fixed_partitions_computable_pools}\\
Lemma~\ref{lem:setpools} & the declarations in \lean{KLIndep/SetPools.lean}\\
Lemma~\ref{lem:pools} & \lean{G.ResiduePools.exists_fixed_partitions_shifted_pools}, \lean{G.BlockRespecting.reads_iff}\\
Lemma~\ref{lem:projected} & \lean{G.ResidueDescription.not_mlRandom_sel_of_blocks}\\
Theorem~\ref{thm:stage} & \lean{G.ConfinedStageConstruction.exists_sequence}, \lean{G.StageEstimates.ae_summable_forcedWager}, \lean{G.BlockRandomness.ae_not_succeeds}, \lean{G.BlockProduct.ae_all_blocks}\\
Theorem~\ref{thm:construction} & \lean{G.ResidueConstruction.exists_blockRespectingRandom_residues_not_mlRandom}\\
Theorem~\ref{thm:klnotml} & \lean{G.exists_klRandom_not_mlRandom}\\
Theorem~\ref{thm:lmset} & \lean{G.ConfinedStageConstruction.exists_sequenceK}, with the pools of \lean{K/SetPools.lean}\\
Theorem~\ref{thm:main} & \lean{B.General.generalStatement}\\
Lemma~\ref{lem:coord} & \lean{B.sharesBlock_of_not_dvd}\\
Theorem~\ref{thm:separation} & \lean{G.exists_separation_of_not_dvd}\\
Corollary~\ref{cor:milestones} & \lean{B.General.milestoneStatement}\\
Theorem~\ref{thm:combined} & \lean{B.combinedStatement}\\
Corollary~\ref{cor:free} & \lean{I.freeCorollaryStatement}, \lean{I.freeCorollaryFourTwoStatement}\\
\midrule
\multicolumn{2}{@{}l}{\emph{Section~\ref{sec:blind} to Section~\ref{sec:winpools}}}\\
Lemma~\ref{lem:carry} & \lean{K.shifted_digit}, \lean{K.carry_coupling}\\
Lemma~\ref{lem:rank} & \lean{K.RankBound.rank_bound}\\
Theorem~\ref{thm:attack}, Step~3, for bases $2$ and $3$ & \lean{K.Prob23.law_misled_le}, \lean{K.Prob23.ae_eventually_not_misled}\\
Lemma~\ref{lem:arith23} & \lean{K.Tower.frac_bounds}, \lean{K.Tower.frac_bounds32}\\
Theorem~\ref{thm:23} & \lean{I.independentStatement}, \lean{I.independentStatementPartial}, \lean{K.Separation23.exists_real_kl2_not_kl3}, \lean{K.Separation32.exists_real_kl3_not_kl2}\\
Lemma~\ref{lem:dlog} & \lean{K.Gen4.dlog_exists}\\
Lemma~\ref{lem:basecase} & \lean{K.Gen2.base_of_coprime}\\
Theorem~\ref{thm:radical} & \lean{I.independentRadicalStatement}, \lean{I.inclusionRadicalStatement}, \lean{I.incomparableRadicalStatement}; special cases \lean{I.independentGeneralStatement}, \lean{I.independentCoprimeStatement}, \lean{I.independentMixedStatement}\\
Theorem~\ref{thm:windows} & \lean{K.WG.exists_real_klb_not_klq}; for $(6,2)$: \lean{I.kl6NotKL2Statement}, \lean{I.incomparable26Statement}, \lean{I.radicalNotSufficientStatement}\\
Proposition~\ref{prop:wintower} & \lean{K.WG.goodG_of}\\
Lemma~\ref{lem:winpools} & \lean{K.Windows.exists_fixed_partitions_window_pools}\\
\midrule
\multicolumn{2}{@{}l}{\emph{Further checks}}\\
Embedding of~\cite{MMNRS2006} & \lean{AuditRepair.MStrategy.toPartial_succeeds}, \lean{AuditRepair.mmnrs_of_partialKLRandom}, \lean{AuditRepair.repairScan_transcript}\\
Sanity checks & \lean{AuditSanity.klRandom_of_partialKLRandom}, \lean{AuditSanity.computable_view_not_random}, \lean{AuditSanity.mlRandom_view_iff}, \lean{AuditSanity.nondegenerate_views}\\
\end{longtable}
}


\begin{thebibliography}{10}

\bibitem{Bienvenu2008}
Laurent Bienvenu, \emph{Caract{\'e}risations de l'al{\'e}atoire par les jeux:
  impr{\'e}dictibilit{\'e} et stochasticit{\'e}}, Ph.D. thesis, Universit{\'e}
  de Provence, 2008.

\bibitem{BHKM2009}
Laurent Bienvenu, Rupert H{\"o}lzl, Thorsten Kr{\"a}ling, and Wolfgang Merkle,
  \emph{Separations of non-monotonic randomness notions}, arXiv:0907.2324,
  2009.

\bibitem{BMN2016}
Vasco Brattka, Joseph~S. Miller, and Andr{\'e} Nies, \emph{Randomness and
  differentiability}, Transactions of the American Mathematical Society
  \textbf{368} (2016), no.~1, 581--605.

\bibitem{Lean4}
Leonardo de~Moura and Sebastian Ullrich, \emph{The {Lean}~4 theorem prover and
  programming language}, Automated Deduction -- {CADE} 28, Lecture Notes in
  Computer Science, vol. 12699, Springer, 2021, pp.~625--635.

\bibitem{DowneyHirschfeldt2010}
Rodney~G. Downey and Denis~R. Hirschfeldt, \emph{Algorithmic randomness and
  complexity}, Theory and Applications of Computability, Springer, New York,
  2010.

\bibitem{KjosHanssen2026}
Bj{\o}rn Kjos-Hanssen, \emph{Base dependence and lowness for
  {Kolmogorov--Loveland} randomness}, arXiv:2611.39150, 2026, Version~1,
  28~November 2026.

\bibitem{klr}
\bysame, \emph{klr: a {Lean} formalization of {Kolmogorov--Loveland} versus
  {Martin-L{\"o}f} randomness, base-four non-invariance, and effective degree
  bounds}, \url{https://github.com/bjoernkjoshanssen/klr}, 2026, Commit
  \texttt{4fbf830}, 28~November 2026.

\bibitem{repo}
\emph{Formalization accompanying this paper},
  \url{https://github.com/jadentorres52/klr-pow2-bases}, 2026, Commit
  \texttt{1cb2e35}.

\bibitem{LiuMeng2026}
Chenghua Liu and Boning Meng, \emph{Separating {Kolmogorov--Loveland}
  randomness from {Martin-L{\"o}f} randomness}, arXiv:2611.31004, 2026,
  Version~1, 23~November 2026.

\bibitem{MartinLof1966}
Per Martin-L{\"o}f, \emph{The definition of random sequences}, Information and
  Control \textbf{9} (1966), 602--619.

\bibitem{Merkle2003ccc}
Wolfgang Merkle, \emph{The complexity of stochastic sequences}, Proceedings of
  the 18th Annual {IEEE} Conference on Computational Complexity ({CCC} 2003),
  IEEE Computer Society, 2003, pp.~230--235.

\bibitem{Merkle2003jsl}
\bysame, \emph{The {Kolmogorov--Loveland} stochastic sequences are not closed
  under selecting subsequences}, Journal of Symbolic Logic \textbf{68} (2003),
  no.~4, 1362--1376.

\bibitem{MMNRS2006}
Wolfgang Merkle, Joseph~S. Miller, Andr{\'e} Nies, Jan Reimann, and Frank
  Stephan, \emph{{Kolmogorov--Loveland} randomness and stochasticity}, Annals
  of Pure and Applied Logic \textbf{138} (2006), no.~1--3, 183--210.

\bibitem{MillerNies2006}
Joseph~S. Miller and Andr{\'e} Nies, \emph{Randomness and computability: open
  questions}, Bulletin of Symbolic Logic \textbf{12} (2006), no.~3, 390--410.

\bibitem{MSU1998}
Andrei~A. Muchnik, Alexei~L. Semenov, and Vladimir~A. Uspensky,
  \emph{Mathematical metaphysics of randomness}, Theoretical Computer Science
  \textbf{207} (1998), no.~2, 263--317.

\bibitem{Rute2016}
Jason Rute, \emph{Computable randomness and betting for computable probability
  spaces}, Mathematical Logic Quarterly \textbf{62} (2016), no.~4--5, 335--366,
  Section numbers as in arXiv:1203.5535v4.

\bibitem{Schmidt1960}
Wolfgang~M. Schmidt, \emph{On normal numbers}, Pacific Journal of Mathematics
  \textbf{10} (1960), no.~2, 661--672.

\bibitem{Schmidt1962}
\bysame, \emph{{\"U}ber die {N}ormalit{\"a}t von {Z}ahlen zu verschiedenen
  {B}asen}, Acta Arithmetica \textbf{7} (1961/62), 299--309.

\bibitem{Mathlib}
{The mathlib Community}, \emph{The {Lean} mathematical library}, Proceedings of
  the 9th {ACM SIGPLAN} International Conference on Certified Programs and
  Proofs ({CPP} 2020), ACM, 2020, pp.~367--381.

\end{thebibliography}
\end{document}